\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{normalfont}
\usepackage{mathtools,amssymb,enumitem,needspace}
\usepackage[mathscr]{eucal}
\usepackage[pdftex,pagebackref,bookmarksnumbered,bookmarksopen,colorlinks,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newlist{theoremitems}{enumerate}{1}
\setlist[theoremitems]{label=\textup{(\roman*)},ref=(\roman*),leftmargin=2.3em,topsep=.3em,itemsep=.4em,parsep=0pt}

\hypersetup{
  bookmarksdepth=2,bookmarksopenlevel=1,
  pdftitle={The endpoint for the discrete spherical maximal function in four dimensions},
  pdfauthor={Xudong Lai and Siyu Liu},
  pdfsubject={Discrete spherical averages and endpoint maximal inequalities},
  pdfkeywords={Discrete spherical averages, maximal functions, endpoint weak type estimates, circle method, lattice points}
}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\stsum}{\sideset{}{^*}\sum}
\newcommand{\dd}{\mathrm d}
\begin{document}

\author{Xudong Lai and Siyu Liu}

\address{Xudong Lai:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China;
Zhengzhou Advanced Research Institute\\
Harbin Institute of Technology\\
Zhengzhou
450000\\
China}
\email{xudonglai@hit.edu.cn\ xudonglai@mail.bnu.edu.cn}

\address{Siyu Liu:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China}
\email{syliu@stu.hit.edu.cn\ siyulliu@icloud.com}

\title[The discrete spherical maximal function in four dimensions]
  {The endpoint for the discrete spherical maximal function in four dimensions}
\date{}

\begin{abstract}
On~$\Z^4$ we consider probability averages over spheres whose squared radii are positive integers
not divisible by four.
We prove that the associated maximal function is of weak type~$(2,2)$.
In particular, the maximal function over odd squared radii is bounded on~$\ell^p$ for every~$p>2$,
as conjectured by Hughes.
Our main result is a strong~$\ell^2$ estimate for the maximal function obtained by removing one
largest summand from each average of a nonnegative function.
The proof uses congruences between the squared radii chosen at different centres.
These congruences either yield orthogonality on hyperplanes over finite fields or force the chosen
squared radii to agree with a quadratic polynomial on a large set of centres.
For a nonconstant polynomial~$P$, we bound the norm of a finite field operator applied to~$f$ in
terms of the~$\ell^2$ mass of~$f$ on the level sets of~$P$.
For a constant polynomial, we use a fourth moment estimate for Kloosterman sums.
We also determine, up to constant factors, the norms of maximal functions with weights depending on
the power of two dividing the squared radius.
\end{abstract}

\maketitle
\tableofcontents
\clearpage

\section{Introduction}\label{sec:problem}

Let~$\N=\{1,2,\ldots\}$.
For~$n\in\N$ we denote by~$S_n$ the sphere of squared radius~$n$ in~$\Z^4$ and by~$r_4(n)$ its
cardinality.
Thus
\begin{equation*}
 Q(v)=|v|^2=\sum_{i=1}^4 v_i^2\quad(v\in\R^4),\qquad
 S_n=\{v\in\Z^4:Q(v)=n\},\qquad r_4(n)=|S_n|.
\end{equation*}
We use counting measure on~$\Z^4$ and write~$\ind_E$ for the indicator of a set~$E$.
By Jacobi's four-square formula~\cite{Hirschhorn}, also recorded in~\cite[(1.2)]{HY},
\begin{equation*}
 r_4(n)=8\sum_{\substack{a\mid n\\4\nmid a}}a.
\end{equation*}
In particular, $r_4(4^j)=24$ for every~$j\in\N$.
If~$\delta_0=\ind_{\{0\}}$, its average over~$x-S_{4^j}$ equals~$1/24$ at each~$x\in S_{4^j}$.
These spheres are pairwise disjoint.
The maximal function over all squared radii therefore fails to be of weak type~$(p,p)$ for every
finite~$p\ge1$.

Consider instead the set~$\mathcal N=\{n\in\N:4\nmid n\}$.
For~$n\in\mathcal N$ every divisor of~$n$ occurs in Jacobi's formula.
Writing~$h=n/a$ gives
\begin{equation}\label{eq:jacobi}
 r_4(n)=8n\rho(n)\quad(n\in\mathcal N),\qquad
 \rho(n)=\sum_{h\mid n}\frac1h\quad(n\in\N).
\end{equation}
Thus~$r_4(n)\ge8n$ on~$\mathcal N$.
We shall also need the factor~$\rho(n)$ to sum the contributions of a given rational frequency in
the circle method.
This factor is unbounded even for odd~$n$: if~$n$ is the least common multiple of the odd integers
up to~$N\in\N$, then~$\rho(n)\ge\sum_{h\le N,\,h\ \mathrm{odd}}1/h$.

For~$f:\Z^4\to\C$ and~$x\in\Z^4$, we define the averages~$A_nf:\Z^4\to\C$ and the maximal
functions~$M_{\rm odd}f,M_{\mathcal N}f:\Z^4\to[0,\infty]$ by
\begin{align*}
 A_nf(x)&=\frac{1}{r_4(n)}\sum_{y\in x-S_n}f(y) \qquad(n\in\N),\\
 M_{\rm odd}f(x)&=\sup_{n\in2\N-1}|A_nf(x)|,\qquad
 M_{\mathcal N}f(x)=\sup_{n\in\mathcal N}|A_nf(x)|.
\end{align*}
Here~$n$ always denotes the squared radius; the radius~$\sqrt n$ need not be integral.
Both maximal functions are of weak type~$(2,2)$ and fail to be bounded on~$\ell^2(\Z^4)$.
We show that removing a single summand from each average of~$|f|$ restores the strong~$\ell^2$
bound.

\subsection{Removing one summand}
For a nonnegative function~$F:\Z^4\to[0,\infty)$ and~$n\in\N$, define~$B_nF:\Z^4\to[0,\infty)$ by
\begin{equation}\label{eq:trim}
 B_n F(x)=\frac{1}{r_4(n)}
  \left(\sum_{y\in x-S_n} F(y)-\max_{y\in x-S_n}F(y)\right).
\end{equation}
We remove just one occurrence of the maximum, even in the case of ties, and keep the original
denominator.
For every~$z\in\Z^4$ this gives
\begin{equation}\label{eq:removeany}
 0\le B_n F(x)\le A_n(F\ind_{\Z^4\setminus\{z\}})(x)\le A_nF(x).
\end{equation}
The estimate~\eqref{eq:removeany} is useful when many of the spheres pass through a common
point~$z$.
We may omit~$F(z)$ from each sum even if the maximum occurs elsewhere.

\begin{theorem}\label{thm:main}
There is an absolute constant~$C$ such that, for every nonnegative~$F\in\ell^2(\Z^4)$,
\begin{equation}\label{eq:main}
 \left\|\sup_{n\in\mathcal N}B_n F\right\|_2\le C\|F\|_2.
\end{equation}
\end{theorem}

A count of lattice points in balls gives a weak type~$(2,2)$ bound for the maximal function of the
removed summands.

\begin{cor}\label{cor:weak}
There is an absolute constant~$C$ such that, for all~$f\in\ell^2(\Z^4)$ and~$\lambda>0$,
\begin{equation}\label{eq:W}
 \#\{x\in\Z^4:M_{\rm odd}f(x)>\lambda\}
 \le\#\{x\in\Z^4:M_{\mathcal N}f(x)>\lambda\}
 \le C\lambda^{-2}\|f\|_2^2.
\end{equation}
For each real~$p$ with~$2<p<\infty$, there is a constant~$C_p$ such that
\begin{equation*}
 \|M_{\rm odd}f\|_p\le\|M_{\mathcal N}f\|_p\le C_p\|f\|_p
 \qquad(f\in\ell^p(\Z^4)).
\end{equation*}
\end{cor}

\begin{proof}[Proof of Corollary~\ref{cor:weak} assuming Theorem~\ref{thm:main}]
We first prove~\eqref{eq:W}.
Let~$f\in\ell^2(\Z^4)$ and set~$F=|f|$.
For each~$n\in\mathcal N$, the term removed in~\eqref{eq:trim} is bounded by
\begin{equation*}
 \frac{\max_{y\in x-S_n}F(y)}{r_4(n)}
 \le \max_{y\in x-S_n}\frac{F(y)}{8|x-y|^2},
\end{equation*}
since~$r_4(n)\ge8n$ by~\eqref{eq:jacobi} and~$|x-y|^2=n$ on this sphere.
Taking the supremum in~$|A_nf(x)|\le A_nF(x)$, we obtain
\begin{equation}\label{eq:splitatom}
 M_{\rm odd}f(x)\le M_{\mathcal N}f(x)\le\sup_{n\in\mathcal N} B_nF(x)+
 \sup_{y\in\Z^4,\ y\ne x}\frac{F(y)}{8|x-y|^2}.
\end{equation}
Fix~$\lambda>0$.
By~\eqref{eq:main} of Theorem~\ref{thm:main} and Chebyshev's inequality,
\[
 \#\Big\{x:\sup_{n\in\mathcal N}B_nF(x)>\lambda/2\Big\}
 \le C \lambda^{-2}\|F\|_2^2.
\]
If the last supremum in~\eqref{eq:splitatom} exceeds~$\lambda/2$, there is a~$y\in\Z^4$ with
\[
 1\le |x-y|<\big(F(y)/(4\lambda)\big)^{1/2}.
\]
For fixed~$y$ with~$F(y)>4\lambda$, there are at most~$C(F(y)/\lambda)^2$ such points~$x$,
as we see by enclosing the ball centred at~$y$ in a cube.
Summing over~$y$ gives a bound of~$C\lambda^{-2}\|F\|_2^2$ for the second level set.
Together with~\eqref{eq:splitatom} this proves~\eqref{eq:W}.

Now let~$2<p<\infty$ and~$f\in\ell^p(\Z^4)$.
For each~$\lambda>0$ the part of~$f$ where~$|f|\le\lambda/2$ contributes at most~$\lambda/2$
to every average. The set~$\{|f|>\lambda/2\}$ is finite, so we can apply~\eqref{eq:W} to
the restriction of~$f$ to this set. Thus
\begin{align*}
 \#\{M_{\mathcal N}f>\lambda\}
 &\le\#\big\{M_{\mathcal N}(f\ind_{\{|f|>\lambda/2\}})>\lambda/2\big\}\\
 &\le C\lambda^{-2}\sum_{y:\,2|f(y)|>\lambda}|f(y)|^2.
\end{align*}
For fixed~$y$ the sum includes~$|f(y)|^2$ precisely for~$0<\lambda<2|f(y)|$.
Integrating the distribution function and using Tonelli's theorem, we obtain
\begin{align*}
 \|M_{\mathcal N}f\|_p^p
 &=p\int_0^\infty\lambda^{p-1}\#\{M_{\mathcal N}f>\lambda\}\,\dd\lambda\\
 &\le C p\sum_y |f(y)|^2\int_0^{2|f(y)|}\lambda^{p-3}\,\dd\lambda
 \le C_p\|f\|_p^p.
\end{align*}
For~$|f(y)|>0$, the last integral is~$(2|f(y)|)^{p-2}/(p-2)$.
\end{proof}

\subsection{The endpoint and a point mass}
We use~$U\lesssim V$ for~$U\le CV$ with an absolute constant~$C$, and~$U\asymp V$ when
both~$U\lesssim V$ and~$V\lesssim U$ hold.
Subscripts record additional dependence.
Let~$\D=\{2^j:j\in\Z_{\ge0}\}$ and partition~$\mathcal N$ according to geometric radius by setting
\begin{equation*}
 \mathcal N_R=\{n\in\mathcal N:R^2\le n<4R^2\}\qquad(R\in\D).
\end{equation*}
For the point mass~$\delta_0$, $A_n\delta_0=\ind_{S_n}/r_4(n)$.
By disjointness of the spheres and the Cauchy--Schwarz inequality, even the odd squared radii give
\begin{equation*}
 \left\|\max_{n\in\mathcal N_R\cap(2\N-1)}|A_n\delta_0|\right\|_2^2
 =\sum_{n\in\mathcal N_R\cap(2\N-1)}\frac1{r_4(n)}
 \ge\frac{|\mathcal N_R\cap(2\N-1)|^2}{\sum_{n\in\mathcal N_R}r_4(n)}
 \gtrsim1.
\end{equation*}
Indeed,~$\mathcal N_R$ contains at least a constant times~$R^2$ odd integers, and all of the spheres
in the denominator are disjoint subsets of~$[-2R,2R]^4$.
The annuli for distinct~$R\in\D$ are disjoint as well.
Consequently~$M_{\rm odd}\delta_0\notin\ell^2(\Z^4)$.
The function~$B_n\delta_0$ vanishes identically for every~$n$.

The same count rules out weak type~$(p,p)$ for~$1\le p<2$.
At least half of the odd integers in~$\mathcal N_R$ have~$r_4(n)\le C_0R^2$ for an absolute~$C_0$,
by the bound for the sum of~$r_4(n)$ above.
Since~$r_4(n)\ge8R^2$, the union of their spheres contains at least a constant times~$R^4$ points.
At height~$\lambda=(2C_0R^2)^{-1}$ this gives
\begin{equation*}
 \lambda^p\#\{M_{\rm odd}\delta_0>\lambda\}\gtrsim_p R^{4-2p}.
\end{equation*}

One can also quantify the failure of strong type at~$p=2$.
If~$\mathcal J\subseteq\D$ is finite and nonempty, then
\begin{equation*}
 \sup_{\|f\|_2=1}\left\|\max_{R\in\mathcal J}\max_{n\in\mathcal N_R}|A_nf|\right\|_2
 \asymp |\mathcal J|^{1/2}.
\end{equation*}
We have just proved the lower bound.
For the upper bound take~$F=|f|$.
At one scale, the discarded summands satisfy
\begin{align*}
 \sum_x\left(\max_{n\in\mathcal N_R}
       \frac{\max_{y\in x-S_n} F(y)}{r_4(n)}\right)^2
 &\le \frac{1}{64R^4}\sum_x\sum_{y:|y-x|<2R} F(y)^2
 \lesssim\|f\|_2^2.
\end{align*}
Here each~$y$ occurs for at most~$(4R+1)^4$ values of~$x$. We can now bound the maximum
of the squared contributions over~$R\in\mathcal J$ by their sum.
By Theorem~\ref{thm:main} and the triangle inequality,
\[
 \left\|\max_{R\in\mathcal J}\max_{n\in\mathcal N_R}|A_nf|\right\|_2
 \le \left\|\sup_{n\in\mathcal N}B_n F\right\|_2
        + C|\mathcal J|^{1/2}\|f\|_2
 \lesssim |\mathcal J|^{1/2}\|f\|_2.
\]

\subsection{Relation to earlier work}
For the maximal function over all positive integral squared radii in dimension~$d\ge5$, Magyar,
Stein and Wainger~\cite{MSW} proved boundedness on~$\ell^p$ for~$p>d/(d-2)$.
At the critical exponent~$d/(d-2)$, Ionescu~\cite{Ionescu} proved a restricted weak type inequality.
The two authors~\cite[Theorem~1.1]{LL} proved the weak type inequality for general functions at this
exponent.

In four dimensions Hughes~\cite[Conjecture~1.9]{Hughes} conjectured that~$M_{\rm odd}$ is bounded
on~$\ell^p$ for every~$p>2$.
See also the discussion of Hormozi, Niksiński and Wróbel~\cite[\S1.4]{HNW}.
Hughes proved that~$M_{\rm odd}$ maps~$\ell^p$ to~$\ell^q$ for~$q>2$ and~$1\le p<q$, using
an~$\ell^2$ estimate with a logarithmic loss on a dyadic interval of squared
radii~\cite[Theorems~1.10 and~6.2]{Hughes}.
Corollary~\ref{cor:weak} proves the conjecture and includes the endpoint in weak form.

The range of exponents can change considerably if the squared radii are sparse.
For example, Anderson and Madrid~\cite[Theorem~1.2]{AM} give an~$\ell^p$ bound for~$p>5/3$ along
sequences~$n_j\in\mathcal N$ with~$n_{j+1}>2n_j$.
For a single~$n\in\mathcal N$, Han and Yang~\cite[Theorem~1.1]{HY} obtain
\begin{equation*}
 \|A_nf\|_{p'}\lesssim_{p,\varepsilon}
 (\sqrt n)^{-4(2/p-1)+\varepsilon}\|f\|_p
 \qquad(3/2\le p\le2,\ 1/p+1/p'=1,\ \varepsilon>0).
\end{equation*}
At scale~$R$ the supremum defining~$M_{\mathcal N}$ involves~$\asymp R^2$ choices of~$n$.
A different choice can be made at each centre.

The weak type bound in~\eqref{eq:W} for~$M_{\mathcal N}$ has the following equivalent form.
For every nonempty finite~$E\subset\Z^4$ and every choice of~$n_x\in\mathcal N$ for~$x\in E$, one
has
\begin{equation*}
 \|K_E\|_2\lesssim |E|^{1/2},\qquad
 K_E(y)=\sum_{x\in E}\frac{\ind_{\{Q(x-y)=n_x\}}}{r_4(n_x)}
 \quad(y\in\Z^4).
\end{equation*}
Indeed, let~$g\in\ell^2(\Z^4)$ be nonnegative with~$\|g\|_2=1$. At every height~$\lambda>0$,
the set of~$x\in E$ with~$A_{n_x}g(x)>\lambda$ has cardinality at most~$|E|$ and, by
inclusion in~$\{M_{\mathcal N}g>\lambda\}$ and~\eqref{eq:W}, at most~$C\lambda^{-2}$.
Integrating the smaller bound, with the changeover at~$\lambda=\sqrt{C/|E|}$, gives
\begin{equation*}
 \sum_y K_E(y)g(y)=\sum_{x\in E}A_{n_x}g(x)
 \le\int_0^\infty\min\{|E|,C\lambda^{-2}\}\,\dd\lambda=2\sqrt{C|E|}.
\end{equation*}
Since~$K_E$ is nonzero and finitely supported, we can take~$g=K_E/\|K_E\|_2$.
Conversely, take any finite subset~$E$ of~$\{M_{\mathcal N}f>\lambda\}$ and choose~$n_x$ so
that~$|A_{n_x}f(x)|>\lambda$ on~$E$.
For~$E\ne\varnothing$ we obtain
\begin{equation*}
 \lambda|E|\le\sum_{x\in E} A_{n_x}|f|(x)
 =\sum_y K_E(y)|f(y)|\le\|K_E\|_2\|f\|_2
 \lesssim |E|^{1/2}\|f\|_2.
\end{equation*}
Dividing by~$|E|^{1/2}$ and squaring gives~$|E|\lesssim\lambda^{-2}\|f\|_2^2$.
Taking the supremum over finite subsets proves~\eqref{eq:W}.
The same equivalence holds with~$\mathcal N$ replaced throughout by the positive odd integers.

\subsection{Outline of the proof}
The example~$n_x=Q(x-z)$, with a fixed lattice point~$z$ and~$Q(x-z)\in\mathcal N$, suggests why
removing one summand might suffice.
Every chosen sphere contains~$z$.
A second point~$y\ne z$ can belong to the chosen sphere at~$x$ only if
\begin{equation*}
 2x\cdot(y-z)=Q(y)-Q(z).
\end{equation*}
Thus all centres whose spheres also contain~$y$ lie in a hyperplane.
To exploit this observation for an arbitrary assignment~$x\mapsto n_x$, we first look for
congruences between the values at different centres.

\emph{Summation over denominators.}
At geometric scale~$R$ we expand the indicator of~$Q(x-y)=n_x$ by the circle method.
For each denominator~$q$ the maximal operator has~$\ell^2$ norm~$O(q^{-1})$.
Summing these bounds up to~$2R$ loses a factor of order~$\log R$.
In dimension~$d\ge5$, the two authors~\cite[Proposition~2.3]{LL} approximate the averages normalised
by~$r^{2-d}$ at radii~$R\le r<2R$, using denominators up to~$R^{2/3}$.
The dyadic maximal error has~$\ell^2$ operator norm at most~$C_dR^{-(d-4)/3}$.
The exponent vanishes at~$d=4$.
We split the sum over~$q$ at~$R/(1+\log_2 R)^2$.

For the smaller denominators, a spatial Fourier frequency~$\gamma\in\Q^4/\Z^4$ can occur at every
multiple of its order~$s=\min\{m\in\N:m\gamma=0\}$.
Collecting these occurrences leads to the sum~$\sum_{h\mid n_x}h^{-1}$.
The factor~$\rho(n_x)$ in~\eqref{eq:jacobi} absorbs it.
A square sum over the frequencies of each order, followed by a maximal estimate on the
sublattice~$s\Z^4$, gives the required bound over all scales.
This is Proposition~\ref{prop:low}.

\emph{Congruences between centres.}
For the larger denominators, the problem can be transferred to finite groups with losses bounded by
powers of~$1+\log R$.
Consider~$q=pL$ with~$p$ prime and~$p\nmid L$.
Keeping track of both the centre and the squared radius modulo~$L$ brings together exactly the
pairs~$x,z$ for which
\begin{equation*}
 z=x+Lu\quad\text{with }u\in\Z^4,\qquad L\mid n_z-n_x.
\end{equation*}
When~$L$ is large and~$x,z$ are in the same box of side~$R$, there are few possibilities for~$u$.
We ask whether the directions~$u$ occurring for many different steps~$L$ span~$\R^4$.

If these directions fail to span~$\R^4$, we remove~$x$ and repeat the test on the remaining centres.
For each~$x$ we exclude a set of denominators with small reciprocal sum.
Fix a denominator~$q=pL$ and group the removed centres that retained~$q$ by their common
residues~$(x,n_x)\bmod L$.
In each group the first centre removed determines a hyperplane containing the entire group.
Restriction to this hyperplane modulo~$p$ saves a factor of order~$p^{-1/2}$.
In this way we can estimate the contribution of all the removed centres at once.

Suppose instead that four independent directions are available at every point of a nonempty
remainder.
We first find many centres with the same four directions.
On a progression of step~$u$ in one of these directions, the selected pairs of indices
satisfy~$j-i\mid n_j-n_i$.
We find three nearby indices~$j_1<j_2<j_3$ such that many indices~$i<j_1$ satisfy all three
divisibility conditions.
We call~$j_1,j_2,j_3$ common right neighbours of these~$i$.
The three slopes from a left point to its neighbours are integers.
For a quadratic graph these slopes vary affinely with the right endpoint.
An integer~$K_s$ measures the failure of this relation, where~$s=j_1-i$.
With~$H=H_R=R^{o(1)}$ as in~\eqref{eq:HR}, the bounds on the squared radii give
\begin{equation*}
 K_s s^2=As+B+O(RH^{O(1)}),
\end{equation*}
with~$A,B$ fixed by the three neighbours.
A count of repeated values and of short differences shows that~$K_s=0$ with at
most~$R^{3/4}H^{O(1)}$ exceptions.
Every point with~$K_s=0$ lies on the unique quadratic graph through the three neighbours.
Repeating the selection covers the required points on each progression up to a small exceptional
set.

On a further large subset, one such polynomial per progression suffices.
Interpolation on grids in the four directions then gives a single polynomial~$P$ agreeing with the
choices at many centres.
A grid of widely separated nodes makes the coefficients of degree at least three small, by the
bound~$|n_x|\le4R^2$.
A grid in a small box bounds their common denominator.
Comparing these bounds forces the \emph{total} degree to be at most two.
Iterating the argument gives Proposition~\ref{prop:classification}.

\emph{Polynomial choices of the squared radius.}
After translation we have~$n_x=P(x)=x^{\mathsf T}Ax+\ell\cdot x+c$ on a set of centres in~$[0,R)^4$.
Here~$A$ is symmetric and the coefficients are rational with a small common denominator.
When~$P$ is nonconstant, we split~$F$ at a height determined by the number of positive eigenvalues
of~$A$.

For the small values, consider a large prime~$p$ for which~$P$ has a well-defined nonconstant
reduction.
For~$g:(\Z/p\Z)^4\to\C$ put~$Vg(x)=\mathcal V_p g(x,P(x))$, where~$\mathcal V_p$ is defined
in~\eqref{eq:finiteV}.
If~$\|Vg\|_2$ is comparable to~$\|g\|_2$, then~$g$ must have a substantial part of its squared mass
on one level set of~$P$ modulo~$p$.
To see why, we expand~$(V^*V)^{81}$ in products of unitary operators.
In Section~\ref{sec:conj} we show that composing these products on the right with all the
modulations~$g\mapsto\exp(2\pi i tP/p)g$, $t\in\Z/p\Z$, increases their number by at most a constant
factor when we identify products that differ by a scalar phase.
Averaging over~$t$ separates the level sets by orthogonality.
We carry out this averaging at several primes simultaneously and return to the integer level sets
of~$P$.
The truncation height can be chosen so that none of these sets carries much squared mass.

For the large values, we fix~$y\in\Z^4$ and count solutions in~$x$ of
\begin{equation*}
 x^{\mathsf T}(I-A)x-(2y+\ell)\cdot x+Q(y)-c=0.
\end{equation*}
The quadratic parts of the two equations have matrices~$A$ and~$I-A$.
If~$A$ has fewer than two positive eigenvalues, we need a lower truncation height to control the
small values.
In that case~$I-A$ has at least three positive eigenvalues, so the count of centres is particularly
effective.
The only way the displayed equation can be an identity in~$x$ is for~$A=I$,~$y=-\ell/2$
and~$Q(y)=c$.
Here~\eqref{eq:removeany} allows us to discard that one point.
For a constant~$P$ a fourth moment of Kloosterman sums suffices.

\Needspace{9\baselineskip}
Section~\ref{sec:assembly} states the three propositions and combines them
in~\S\ref{sec:assemblyproof} to prove Theorem~\ref{thm:main}.
Their proofs occupy the following sections.
\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llc@{}}
\hline
\emph{Estimate} & \emph{Main ingredients} & \emph{Sections}\\
\hline
Proposition~\ref{prop:low} & Gauss sums, Poisson summation and maximal estimates
 & \ref{sec:arith}--\ref{sec:low}\\
Proposition~\ref{prop:classification} & Hyperplane restrictions, congruences and interpolation
 & \ref{sec:factor}--\ref{sec:interpolation}\\
Proposition~\ref{prop:polynorm} & Finite field estimates and lattice point counts
 & \ref{sec:conj}--\ref{sec:geometry}\\
\hline
\end{tabular*}
\end{center}
\smallskip
In Section~\ref{sec:valuation} we allow all squared radii, with a weight depending on the power of
two dividing~$n$.
Theorem~\ref{thm:weights} determines exactly which sequences of weights give the endpoint estimate.

\emph{Notation.}
We write~$|v|_\infty=\max_i|v_i|$ for the maximum norm of a real vector~$v$,
and~$e(t)=\exp(2\pi it)$ for~$t\in\R$.
We use~$\log$ for the natural logarithm.
All finite groups and lattices carry counting measure unless specified otherwise.
We use~$\|\cdot\|_p$ on the space indicated by the argument, with a subscript~$\ell^p(E)$ when the
summation is restricted to a set~$E$.

\section{Three estimates for a choice of spheres}\label{sec:assembly}

Let~$F\in\ell^2(\Z^4)$ be nonnegative.
Take any finite set~$X\subseteq\Z^4$ and any choice~$n_x\in\mathcal N$ for~$x\in X$.
To prove~\eqref{eq:main} of Section~\ref{sec:problem}, we will establish the uniform estimate
\begin{equation}\label{eq:linear}
 \sum_{x\in X} B_{n_x}F(x)^2\lesssim\|F\|_2^2.
\end{equation}
The implied constant must be independent of~$X$ and of the map~$x\mapsto n_x$, which may depend
on~$F$.
At each scale~$R$ we first isolate the part of~$A_n$ for which we can take the maximum over
all~$n\in\mathcal N_R$.
For the rest of~$A_{n_x}$ we use the joint residues of~$x$ and~$n_x$.

\subsection{An exact decomposition by denominator}

Fix~$R\in\D$,~$R\ge4$.
We express~$\ind_{\{Q(x-y)=n\}}$ as a sum of characters of bounded denominator, each multiplied by a
smooth function of~$(Q(x-y)-n)/R^2$.
We use the smooth~$\delta$-method of Heath-Brown~\cite{HB}.
We include the identity since the dependence of the smooth factor on the denominator will be
important.

For a positive integer~$q$ put~$\Z_q=\Z/q\Z$, let~$\Z_q^\times$ be its group of units, and
write~$e_q(m)=e(m/q)$ for~$m\in\Z$ or its residue class in~$\Z_q$.
A star on a sum restricts the summation to units.
The Ramanujan sum is
\begin{equation*}
 \mathcal R_q(m)=\stsum_{a\in\Z_q}e_q(am).
\end{equation*}
We regard the unique class modulo~$1$ as a unit, so~$\mathcal R_1(m)=1$.

Choose a nonnegative function~$\psi\in C^\infty_c((1/2,1))$ with~$\psi(3/4)>0$, and a real
function~$\phi\in C^\infty_c((-1,1))$ equal to~$1$ in a neighbourhood of~$0$.
Extend both functions by zero.
For real~$s>0$, define~$h_s:\R\to\R$ and the constant~$\kappa_R$ by
\begin{align}
 h_s(v)&=\frac{\phi(v)}s\sum_{l\ge1}\frac1l
 \left(\psi(sl)-\psi\left(\frac{|v|}{sl}\right)\right),\label{eq:hs}\\
 \kappa_R&=R\left(\sum_{d\ge1}\psi(d/R)\right)^{-1}.\notag
\end{align}
Constants may depend on these two fixed functions.
The denominator defining~$\kappa_R$ is positive since~$3R/4$ is an integer.
Division by~$R$ gives a Riemann sum tending to~$\int\psi>0$, whence~$\kappa_R\asymp1$.

For every~$m\in\Z$ we have
\begin{equation}\label{eq:dsymbol}
 \ind_{\{m=0\}}=\frac{\kappa_R}{R^2}
 \sum_{1\le q\le2R}\mathcal R_q(m)h_{q/R}(m/R^2).
\end{equation}
To see the cancellation when~$m\ne0$, consider the sum
\begin{equation*}
 \sum_{d\ge1}\ind_{\{d\mid m\}}
   \left(\psi(d/R)-\psi\left(\frac{|m|}{dR}\right)\right).
\end{equation*}
Pairing~$d$ with~$|m|/d$ gives zero.
For~$m=0$ every positive integer divides~$m$, and the sum equals~$R/\kappa_R$.
Thus multiplying the sum by~$\phi(m/R^2)\kappa_R/R$ gives~$\ind_{\{m=0\}}$.
To collect terms with the same reduced denominator, we use
\begin{equation*}
 \ind_{\{d\mid m\}}=\frac1d\sum_{a\in\Z_d} e_d(am)
 =\frac1d\sum_{q\mid d}\mathcal R_q(m).
\end{equation*}
The last equality groups the fractions~$a/d$ by their reduced denominators.
On the support of~$\phi(m/R^2)$ we have~$|m|<R^2$.
Both terms involving~$\psi$ then vanish for~$d\ge2R$.
For fixed~$q$ write~$d=ql$. The coefficient of~$\mathcal R_q(m)$ is then
\begin{equation*}
 \frac{\kappa_R\phi(m/R^2)}{R q}
 \sum_{l\ge1}\frac1l\left(\psi(ql/R)-\psi\left(\frac{|m|}{qlR}\right)\right)
 =\frac{\kappa_R}{R^2}h_{q/R}(m/R^2)
\end{equation*}
by~\eqref{eq:hs}. This proves~\eqref{eq:dsymbol}.

To apply Poisson summation we multiply by~$\exp(-\pi Q(x-y)/R^2)$.
On~$x-S_n$ this factor equals~$\exp(-\pi n/R^2)$.
We compensate for it in the normalisation by setting
\[
 c_{R,n}=\frac{R^2}{8n}\exp(\pi n/R^2)\qquad(n\in\mathcal N_R).
\]
Since~$1\le n/R^2<4$, the numbers~$c_{R,n}$ are uniformly bounded.
For each integer~$1\le q\le2R$ and each~$f:\Z^4\to\C$, define~$\mathcal D_{R,q,n}f:\Z^4\to\C$ by
\begin{align}
 \mathcal D_{R,q,n} f(x)
 &=\frac{c_{R,n}}{R^4\rho(n)}
 \sum_{y\in\Z^4} e^{-\pi Q(x-y)/R^2}
 h_{q/R}\left(\frac{Q(x-y)-n}{R^2}\right)\notag\\
 &\hspace{38mm}\cdot\mathcal R_q(Q(x-y)-n) f(y).\label{eq:Dkernel}
\end{align}
The factor~$\phi$ in~\eqref{eq:hs} restricts the sum to~$|Q(x-y)-n|<R^2$.
Since~$n<4R^2$, only terms with~$|x-y|<\sqrt5 R$ occur.
Summing~\eqref{eq:Dkernel} in~$q$ with the factor~$\kappa_R$, we obtain by~\eqref{eq:dsymbol} the
kernel
\begin{equation*}
 \frac{c_{R,n}}{R^2\rho(n)} e^{-\pi Q(x-y)/R^2}\ind_{\{Q(x-y)=n\}}
 =\frac{\ind_{\{Q(x-y)=n\}}}{r_4(n)}.
\end{equation*}
We divide the denominators at~$Q_R=R/J_R^2$, where~$J_R=1+\log_2 R$. Thus
\begin{equation}\label{eq:Dsplit}
 \begin{aligned}
 A_n f&=L_{R,n}f+T_{R,n}f,\\
 L_{R,n}&=\kappa_R\sum_{q\le Q_R}\mathcal D_{R,q,n},\qquad
 T_{R,n}=\kappa_R\sum_{Q_R<q\le2R}\mathcal D_{R,q,n},
 \end{aligned}
\end{equation}
where an empty sum is zero.
For the small denominators, the error at scale~$R$ will have norm~$O((Q_R/R)^{1/2})=O(J_R^{-1})$.
Its square is summable over~$R\in\D$.
For the large denominators we have~$R/q\le J_R^2$.

\subsection{The small denominators}

The small denominator estimates must apply to~$F$ itself and to truncations that depend on the scale
and the position of a box.
For~$R\in\D$ and~$j\in\Z^4$ let
\begin{equation*}
 b=Rj,\qquad B=B_{R,j}=(b+[0,R)^4)\cap\Z^4.
\end{equation*}
Write
\begin{equation*}
 B^*=(B+[-3R,3R]^4)\cap\Z^4,\qquad
 G_B=F\ind_{B^*},\qquad M_B=\|G_B\|_2.
\end{equation*}
If~$x\in B$ and~$R\ge4$, all the terms in~\eqref{eq:Dsplit} at~$x$ are unchanged upon replacing~$F$
by~$G_B$.
Each lattice point lies in at most~$7^4$ of the enlarged boxes at a given scale.
In particular,
\begin{equation}\label{eq:overlap}
 \sum_{j\in\Z^4}M_{B_{R,j}}^2\lesssim\|F\|_2^2.
\end{equation}
The quantity~$M_B R^{-2}$ equals~$49$ times the root mean square of~$F$ on~$B^*$,
since~$|B^*|=(7R)^4$.
We shall truncate at one of two multiples of this quantity.
For~$\alpha\in\{1/4,9/10\}$ put
\begin{equation}\label{eq:heightinput}
 G_{B,\alpha}^>=G_B\ind_{\{G_B>M_B R^{-2+\alpha}\}},\qquad
 G_{B,\alpha}^{\le}=G_B-G_{B,\alpha}^>.
\end{equation}
The number of positive eigenvalues of a quadratic form will determine which of these two heights we
use in each part of the box.

\begin{prop}\label{prop:low}
For~$R\in\D$,~$R\ge4$, and~$f\in\ell^2(\Z^4)$ we have
\begin{align}
 \Big\|\max_{n\in\mathcal N_R}|\mathcal D_{R,q,n} f|\Big\|_2
 &\lesssim q^{-1}\|f\|_2 \qquad(1\le q\le 2R),\label{eq:Done}\\
 \left\|\sup_{\substack{R\in\D\\R\ge4}}\max_{n\in\mathcal N_R}|L_{R,n} f|\right\|_2
 &\lesssim \|f\|_2.\label{eq:Lall}
\end{align}
For each box~$B=B_{R,j}$ at such a scale, each nonnegative~$F\in\ell^2(\Z^4)$ and
each~$\alpha\in\{1/4,9/10\}$,
\begin{equation}\label{eq:Lhi}
 \Big\|\max_{n\in\mathcal N_R}|L_{R,n} G_{B,\alpha}^>|\Big\|_2
 \lesssim J_R^{-1} M_B.
\end{equation}
\end{prop}

We prove Proposition~\ref{prop:low} in Sections~\ref{sec:arith}--\ref{sec:low}.
In~\eqref{eq:Lall} we keep~$f$ fixed as~$R$ varies.
The functions~$G_{B,\alpha}^>$ in~\eqref{eq:Lhi} depend on both~$R$ and~$j$.
The factor~$J_R^{-1}$ in~\eqref{eq:Lhi} lets us sum the squared estimates over~$R$ after
applying~\eqref{eq:overlap} at each scale.

\subsection{The centres at large denominators}

By~\eqref{eq:Done} we can control the contribution of any set of denominators with small reciprocal
sum.
For the other denominators we examine congruences between pairs~$(x,n_x)$ and~$(z,n_z)$.
This gives a criterion for removing one centre at a time and estimating all centres thus removed
together.
If the criterion fails at every remaining centre, we find a large subset on which the squared radii
agree with a quadratic polynomial.
Throughout the paper, a quadratic polynomial may have degree less than two.

To quantify the size of this subset, put
\begin{equation}\label{eq:HR}
 H=H_R=J_R^2\exp(J_R^{3/4}).
\end{equation}
Since~$\log H=o(\log R)$, each fixed power of~$H$ is~$R^{o(1)}$.
The inequality~$U\le R^{a+o(1)}$ means that for each~$\varepsilon>0$ there is a
constant~$C_\varepsilon$ such that~$U\le C_\varepsilon R^{a+\varepsilon}$ uniformly in the
functions, centres, scales, boxes and choices of squared radii.
For positive~$U$, the inequality~$U\ge R^{a-o(1)}$ means~$U^{-1}\le R^{-a+o(1)}$.

\Needspace{10\baselineskip}
\begin{prop}\label{prop:classification}
There are absolute constants~$R_0,C$ with the following property.
Take any family of sets~$X_{R,j}\subseteq B_{R,j}$ indexed by~$R\in\D$,~$R\ge R_0$, and~$j\in\Z^4$.
Assign to each~$x\in X_{R,j}$ a value~$n_{R,x}\in\mathcal N_R$, abbreviated to~$n_x$ within the box.
Then all the sets admit simultaneous disjoint decompositions
\begin{equation}\label{eq:decompose}
 X_{R,j}=X_{R,j}^{(0)}\ \dot\cup\ E_1\ \dot\cup\cdots\dot\cup\ E_m,
 \qquad 0\le m=m(R,j)\le H^C,
\end{equation}
with the following two properties.
\begin{theoremitems}
\item For every~$f\in\ell^2(\Z^4)$,
\begin{equation}\label{eq:zerotype}
  \sum_{\substack{R\in\D\\R\ge R_0}}\sum_{j\in\Z^4}
  \sum_{x\in X_{R,j}^{(0)}}|T_{R,n_x} f(x)|^2\lesssim\|f\|_2^2.
 \end{equation}
\item For each~$E_i$ we have~$|E_i|\ge R^4 H^{-C}$, and there is a polynomial~$P:\R^4\to\R$ such
that
\begin{equation}\label{eq:polynomial}
 n_x=P(x-b)\quad(x\in E_i),\qquad
 P(v)=v^{\mathsf T}A v+\ell\cdot v+c\quad(v\in\R^4).
 \end{equation}
Here~$A\in\Q^{4\times4}$ is symmetric,~$\ell\in\Q^4$ and~$c\in\Q$.
There is an integer~$1\le d_0\le H^C$ such that~$d_0 A,d_0 \ell,d_0 c$ have integral entries.
Moreover,
\begin{equation}\label{eq:height}
  \max_{1\le k,h\le4}|A_{kh}|\le H^C,\qquad |\ell|_\infty\le R H^C,\qquad |c|\le R^2 H^C.
 \end{equation}
\end{theoremitems}
\end{prop}

The decompositions are independent of~$f$.
In this proposition a centre may appear at several scales, with a separate choice at each scale.
Using~$x-b$ in~\eqref{eq:polynomial} makes the coefficient bounds independent of the position of the
box.
In Section~\ref{sec:factor} we use finite group operators to prove~\eqref{eq:directionbound}
for a sequence of centres removed one at a time.
Section~\ref{sec:interpolation} recovers the polynomial on each~$E_i$ by combining
the one-dimensional result of~\S\ref{sec:integercurves} with interpolation in four
directions. At the end of that section we apply~\eqref{eq:directionbound} to the full
sequence of individually removed centres to obtain~\eqref{eq:zerotype}.

\subsection{Spheres with polynomial squared radii}\label{sec:polynomialchoices}

A single box can contain up to~$H_R^C$ sets~$E_i$.
This bound grows faster than any fixed power of~$J_R$, so we must estimate the small denominators
before we sum over~$i$.
For~$t\in\R$ write~$t_+=\max(t,0)$.
For~$R\in\D$, $R\ge4$, define~$D_BF,W_{B,n}F:B\to[0,\infty)$ on~$B=B_{R,j}$ by
\begin{align}
 D_B F(x)&=\max_{n\in\mathcal N_R}|L_{R,n}F(x)|
 +\sum_{\alpha\in\{1/4,9/10\}}\max_{n\in\mathcal N_R}
                   |L_{R,n}G_{B,\alpha}^>(x)|,\label{eq:db}\\
 W_{B,n}F(x)&=\big(B_nF(x)-D_B F(x)\big)_+
 \qquad(x\in B,\ n\in\mathcal N_R).\label{eq:wb}
\end{align}
The three maxima in~\eqref{eq:db} allow us to control both truncations. Indeed, for
either choice of~$\alpha$, every~$x\in B$ and every~$n\in\mathcal N_R$,
\begin{equation*}
 |L_{R,n}G_{B,\alpha}^{\le}(x)|
 =|L_{R,n}F(x)-L_{R,n}G_{B,\alpha}^>(x)|\le D_BF(x).
\end{equation*}
Here we used the support of the kernel to replace~$G_B$ by~$F$ at~$x$.
We can therefore estimate~$D_BF$ once on~$X_{R,j}$ and then choose~$\alpha$ separately on
each~$E_i$.

\Needspace{12\baselineskip}
\begin{prop}\label{prop:polynorm}
Let~$R\in\D$ be sufficiently large,~$B=B_{R,j}$ and~$E\subseteq B$.
Suppose~$n_x\in\mathcal N_R$ on~$E$ is given by~\eqref{eq:polynomial} with~$E_i$ replaced by~$E$,
and that~$P$ satisfies~\eqref{eq:height} and the common denominator condition of
Proposition~\ref{prop:classification} with the same constant~$C$.
The polynomial may be constant.
If~$F\in\ell^2(\Z^4)$ is nonnegative and
\begin{equation}\label{eq:outsmall}
 A_{n_x}F(x)\le R^{-2+1/10} M_B\qquad(x\in E),
\end{equation}
then
\begin{equation}\label{eq:polyL2}
 \sum_{x\in E}|W_{B,n_x}F(x)|^2
 \lesssim R^{-1/3000} M_B^2.
\end{equation}
\end{prop}

Proposition~\ref{prop:polynorm} applies to sets~$E$ of any size.
To see how the two truncations enter the proof, suppose for the moment that~$P$
is nonconstant and translate the box so that~$b=0$.
For either choice of~$\alpha$ in~\eqref{eq:heightinput} write
$G_{\le}=G_{B,\alpha}^{\le}$ and~$G_>=G_{B,\alpha}^>$.
Let~$G_>'$ agree with~$G_>$ except that we set~$G_>'(y)=0$ if~$A=I$ and~$2y+\ell=0$.
This removes at most one summand, as allowed by~\eqref{eq:removeany}.
Since~$D_BF(x)$ already bounds~$|L_{R,n_x}G_{\le}(x)|$ on~$E$, we obtain
the following inequality (see~\eqref{eq:twoinputs} in~\S\ref{sec:high}):
\begin{equation*}
 W_{B,n_x}F(x)\le |T_{R,n_x}G_{\le}(x)|+A_{n_x}G_>'(x)\qquad(x\in E).
\end{equation*}
Sections~\ref{sec:conj}--\ref{sec:product} reduce the estimate for the first term
to bounding the squared mass of~$G_{\le}$ on each level set of~$P$.
We do this by counting lattice points on that level set. For the second term
we count the chosen spheres through each point of the support of~$G_>'$
in~\S\ref{sec:incidences} and then use~\eqref{eq:outsmall} to pass from
a first moment to a second moment.
The two counts involve the matrices~$A$ and~$I-A$, respectively. In
Section~\ref{sec:geometry} we choose~$\alpha$ according to the number of
positive eigenvalues of~$A$. For constant~$P$ the estimate for a fixed
radius in~\S\ref{sec:constant} suffices.

We now show how the three propositions imply Theorem~\ref{thm:main}.
In particular, we explain why~\eqref{eq:zerotype} suffices at all centres
where~\eqref{eq:outsmall} fails.

\Needspace{6\baselineskip}
\subsection{Summation over boxes and scales}\label{sec:assemblyproof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume Propositions~\ref{prop:low}--\ref{prop:polynorm}.
Our goal is the uniform estimate~\eqref{eq:linear}.
We first bound~$D_BF$ on each box and then use Proposition~\ref{prop:classification} to
control~$W_{B,n_x}F$.
Partition~$X$ by the scale of~$n_x$ and the box containing~$x$:
\begin{equation*}
 X=\mathop{\dot\bigcup}_{R\in\D}\ \mathop{\dot\bigcup}_{j\in\Z^4} X_{R,j},\qquad
 X_{R,j}=\{x\in X\cap B_{R,j}:n_x\in\mathcal N_R\}.
\end{equation*}
Increase~$R_0$ so that all three propositions and the finitely many comparisons below hold
for~$R\ge R_0$.
The contribution of~$R<R_0$ is at most
\begin{equation*}
 \sum_{n\in\mathcal N,\,n<4R_0^2}\|A_nF\|_2^2\le 4R_0^2\|F\|_2^2,
\end{equation*}
since~$B_nF\le A_nF$ and each~$A_n$ is an average of translations.

For the remaining scales use~\eqref{eq:wb} to write, at~$x\in X_{R,j}$,
\begin{equation*}
 B_{n_x}F(x)^2\le 2D_B F(x)^2+2W_{B,n_x}F(x)^2,\qquad B=B_{R,j}.
\end{equation*}
For the first maximum in~\eqref{eq:db} the input~$F$ is common to all boxes
and scales. Since the~$X_{R,j}$ are pairwise disjoint even across scales,
\begin{equation*}
 \sum_{R\ge R_0}\sum_j\sum_{x\in X_{R,j}}
      \max_{n\in\mathcal N_R}|L_{R,n}F(x)|^2
 \le\sum_{x\in\Z^4}\sup_{R\ge R_0}
      \max_{n\in\mathcal N_R}|L_{R,n}F(x)|^2
 \lesssim\|F\|_2^2
\end{equation*}
by~\eqref{eq:Lall}. For each of the other two maxima the input~$G_{B,\alpha}^>$
varies with~$B$, so we estimate the sum on each box by~\eqref{eq:Lhi}.
Cauchy--Schwarz for the three maxima in~\eqref{eq:db} lets us square the gain
$J_R^{-1}$ in~\eqref{eq:Lhi} before summing over scales. Using~\eqref{eq:overlap}
at each scale, we obtain
\begin{align}
 \sum_{R\ge R_0}\sum_j\sum_{x\in X_{R,j}} D_B F(x)^2
 &\lesssim \Big\|\sup_{R\ge R_0}\max_{n\in\mathcal N_R}|L_{R,n}F|\Big\|_2^2
     +\sum_{R\ge R_0}J_R^{-2}\sum_j M_{B_{R,j}}^2\notag\\
 &\lesssim\|F\|_2^2.\label{eq:dbglobal}
\end{align}
Here and below~$R$ runs over~$\D$, so~$\sum_R J_R^{-2}=\sum_{k\ge0}(1+k)^{-2}$.

It remains to estimate~$W_{B,n_x}F$. Split the centres into
\begin{equation*}
 X_{R,j}^+=\{x\in X_{R,j}: A_{n_x}F(x)> R^{-2+1/10}M_B\},
 \qquad X_{R,j}^-=X_{R,j}\setminus X_{R,j}^+.
\end{equation*}
We apply Proposition~\ref{prop:classification} separately to the families~$(X_{R,j}^+)_{R,j}$
and~$(X_{R,j}^-)_{R,j}$.
Although this split depends on~$F$, the two families are fixed once~$F$ is given.
For each family the decomposition satisfies~\eqref{eq:zerotype} for every input
in~$\ell^2(\Z^4)$, so in particular we may use it with~$F$.
In the first application there can be no polynomial pieces.
Indeed,~$X_{R,j}^+$ is empty if~$M_B=0$.
Otherwise the defining inequality, the support of the kernels and~\eqref{eq:Dsplit} give
\begin{align*}
 R^{-2+1/10} M_B |X_{R,j}^+|^{1/2}
 &\le \Big\|\max_{n\in\mathcal N_R} A_n G_B\Big\|_2\\
 &\le\kappa_R\sum_{q\le2R}
       \Big\|\max_{n\in\mathcal N_R}|\mathcal D_{R,q,n}G_B|\Big\|_2
 \lesssim J_R M_B.
\end{align*}
The last bound follows by summing~\eqref{eq:Done} over~$q\le2R$.
Cancelling~$M_B$ and squaring, we find
\begin{equation*}
 |X_{R,j}^+|\le C_0 R^{4-1/5}J_R^2<R^4H^{-C}
\end{equation*}
for all sufficiently large~$R$, since~$J_R^2 H^C=R^{o(1)}$.
By Proposition~\ref{prop:classification}\textup{(ii)}, each~$E_i$ in~\eqref{eq:decompose} would have at least~$R^4H^{-C}$ elements.
This explains why we split~$X_{R,j}$ before applying the proposition: an intersection of~$X_{R,j}^+$
with a set~$E_i$ found in the full box could be arbitrarily small.

Consider the sets~$X_{R,j}^{(0)}$ obtained in the two applications of
Proposition~\ref{prop:classification}. For~$x$ in either set we have
\begin{align*}
 B_{n_x}F(x)&\le A_{n_x}F(x)
 \le |L_{R,n_x}F(x)|+|T_{R,n_x}F(x)|\\
 &\le D_BF(x)+|T_{R,n_x}F(x)|
\end{align*}
by~\eqref{eq:Dsplit} and~\eqref{eq:db}. Hence~$W_{B,n_x}F(x)\le |T_{R,n_x}F(x)|$
by~\eqref{eq:wb}. In both applications the function acted on
by~$T_{R,n_x}$ is the same~$F$ at every scale. Thus~\eqref{eq:zerotype} bounds the
sum of~$W_{B,n_x}F(x)^2$ over the two families by~$C'\|F\|_2^2$.

\Needspace{6\baselineskip}
Every remaining piece~$E_i$ is contained in~$X_{R,j}^-$.
We can therefore apply~\eqref{eq:polyL2} to each piece and add the resulting estimates.
The sum of the squares over all these pieces is at most
\begin{equation}\label{eq:globalpieces}
 C'\sum_{R\ge R_0} H_R^C R^{-1/3000}\sum_j M_{B_{R,j}}^2
 \lesssim\sum_{R\ge R_0}R^{-1/6000}\|F\|_2^2
 \lesssim\|F\|_2^2.
\end{equation}
Here we used~$H_R^C\le R^{1/6000}$ for large~$R$ and the overlap estimate~\eqref{eq:overlap}.
Only~\eqref{eq:globalpieces} incurs the factor~$H_R^C$, since~\eqref{eq:dbglobal} estimates~$D_BF$
on the entire set~$X_{R,j}$.

Combining~\eqref{eq:dbglobal}, the two applications of~\eqref{eq:zerotype},~\eqref{eq:globalpieces}
and the estimate for~$R<R_0$ proves~\eqref{eq:linear}, uniformly in~$X$ and all the values~$n_x$.
For each positive integer~$N$, take~$X=[-N,N]^4\cap\Z^4$ and at each~$x\in X$ maximise~$B_nF(x)$
over~$n\in\mathcal N\cap[1,N]$.
The functions
\begin{equation*}
 x\longmapsto\ind_{[-N,N]^4}(x)\max_{n\in\mathcal N\cap[1,N]}B_nF(x)^2
\end{equation*}
increase pointwise to~$(\sup_{n\in\mathcal N}B_nF(x))^2$.
Monotone convergence gives~\eqref{eq:main}.
\end{proof}

\section{Fourier expansion at rational frequencies}\label{sec:arith}

We begin the proof of Proposition~\ref{prop:low} by grouping the terms in the Fourier expansions
of~\eqref{eq:Dkernel} according to the least denominator of the spatial frequency, as
in~\cite[\S2.1]{LL}.
A frequency of order~$s$ occurs for every denominator divisible by~$s$.
In dimension four, summing its coefficients gives a divisor sum bounded by the normalising
factor~$\rho(n)$ in~\eqref{eq:jacobi}.
To use this sum we must give all occurrences of a frequency the same convolution
factor. We first estimate the coefficients. We then use Poisson summation to
identify the common factor, up to an error whose maximal norms are
square-summable over the dyadic scales.

Write~$\T=\R/\Z$, and equip~$\T^4$ with Haar probability measure.
For~$\gamma\in\Q^4/\Z^4$ and~$s\in\N$ set
\begin{equation*}
 \ord(\gamma)=\min\{s\in\N:s\gamma=0\text{ in }\T^4\},\qquad
 \Gamma_s=\{\gamma\in\Q^4/\Z^4:\ord(\gamma)=s\}.
\end{equation*}
Let~$q\in\N$ and~$q\gamma=0$. For~$a\in\Z_q^\times$ and~$n\in\Z$ put
\begin{align}
 G_q(a,\gamma)&=q^{-4}\sum_{z\in\Z_q^4} e_q(aQ(z))e(-\gamma\cdot z),\label{eq:G}\\
 C_q(n,\gamma)&=\stsum_{a\in\Z_q}e_q(-an)G_q(a,\gamma).\label{eq:C}
\end{align}
Here we evaluate~$Q$ by the same polynomial over~$\Z_q$.
The character~$e(-\gamma\cdot z)$ is independent of the representative of~$z$ because~$q\gamma=0$.
At~$q=1$ both coefficients are~$1$.

To see where the coefficients enter, expand the Ramanujan sum in~\eqref{eq:Dkernel}
as a Fourier series in the lattice difference~$z=x-y$ modulo~$q$:
\begin{equation*}
 \mathcal R_q(Q(z)-n)=\sum_{q\gamma=0}C_q(n,\gamma)e(\gamma\cdot z).
\end{equation*}
Indeed the coefficient at~$\gamma$ is the average over~$z\in\Z_q^4$ of the left side
times~$e(-\gamma\cdot z)$. Summing first in~$z$ gives~\eqref{eq:G} and then~\eqref{eq:C}.
For~$\gamma\in\Gamma_s$, the condition~$q\gamma=0$ is equivalent to~$s\mid q$.
Thus even the frequency~$\gamma=0$ occurs at every denominator.

If~$q=uw$ and~$(u,w)=1$, there is a unique decomposition~$\gamma=\gamma_u+\gamma_w$
with~$u\gamma_u=w\gamma_w=0$ in~$\T^4$.
Here~$(u,w)$ denotes the greatest common divisor. Indeed, if~$hu+kw=1$ with~$h,k\in\Z$,
take~$\gamma_u=kw\gamma$ and~$\gamma_w=hu\gamma$. The decomposition is unique since a
point annihilated by both~$u$ and~$w$ is zero.
Likewise write~$a/q=a_u/u+a_w/w\bmod1$.
As~$a$ ranges over~$\Z_q^\times$, the pair~$(a_u,a_w)$ runs over~$\Z_u^\times\times\Z_w^\times$
exactly once, since~$a\equiv wa_u+ua_w\pmod{uw}$.
Summing independently over the two projections of~$z$, we obtain
\begin{equation}\label{eq:crt}
 C_{uw}(n,\gamma)=C_u(n,\gamma_u)C_w(n,\gamma_w).
\end{equation}

\subsection{Quadratic Gauss sums in four variables}
For~$a\in\Z_q^\times$ and~$b\in\Z_q$ put~$g_q(a,b)=\sum_{z\in\Z_q}e_q(az^2-bz)$.
Expanding the square using the variables~$z+h$ and~$z$, we find
\begin{equation*}
 |g_q(a,b)|^2=\sum_{h\in\Z_q}e_q(ah^2-bh)\sum_{z\in\Z_q}e_q(2ahz)\le 2q.
\end{equation*}
Indeed, the inner sum vanishes unless~$q\mid 2h$, which leaves at most two choices for~$h$.
Taking the product of the four one-dimensional bounds, and then applying orthogonality in~$r$, gives
\begin{equation}\label{eq:Gbound}
 |G_q(a,\gamma)|\le 4q^{-2},\qquad
 \sum_{r\in\Z_q}|C_q(r,\gamma)|^2=q\stsum_{a\in\Z_q}|G_q(a,\gamma)|^2\le16q^{-2}.
\end{equation}
For odd~$q$ we will also need the phase. We claim that
\begin{equation}\label{eq:oddG}
 G_q(a,b/q)=q^{-2}e_q\big(-\overline{4a}\,Q(b)\big),\qquad b\in\Z_q^4,
\end{equation}
where~$\overline{4a}$ is the multiplicative inverse of~$4a$ in the indicated residue class ring.
Indeed, for each coordinate~$i$, completing the square gives
\begin{equation*}
 az_i^2-b_i z_i=a(z_i-\overline{2a}\,b_i)^2-\overline{4a}\,b_i^2
 \quad\text{in }\Z_q.
\end{equation*}
Translation by~$\overline{2a}\,b_i$ permutes the residues. Multiplying the four sums, we
obtain the phase in~\eqref{eq:oddG} times~$q^{-4}g_q(a,0)^4$. It remains to show
that~$g_q(a,0)^4=q^2$.

For an odd prime~$p$ the square expansion gives~$|g_p(a,0)|^2=p$.
Let~$\chi_p:\Z_p\to\{0,1,-1\}$ be the quadratic character, extended by~$\chi_p(0)=0$.
Counting the~$1+\chi_p(y)$ roots of~$z^2=y$ and using~$\sum_y e_p(ay)=0$ gives
\begin{equation*}
 g_p(a,0)=\sum_{y\in\Z_p}\chi_p(y)e_p(ay),\qquad
 \overline{g_p(a,0)}=\chi_p(-1)g_p(a,0).
\end{equation*}
It follows that~$g_p(a,0)^2=\chi_p(-1)p$, as required.
For~$\nu\ge2$, take~$a$ prime to~$p$ and write~$z=z_0+p^{\nu-1}l$, with~$z_0$ running through
representatives modulo~$p^{\nu-1}$ and~$0\le l<p$.
Summation in~$l$ gives
\begin{equation*}
 g_{p^\nu}(a,0)=\sum_{z_0\bmod p^{\nu-1}} e_{p^\nu}(az_0^2)
                \sum_{l\bmod p} e_p(2a z_0l)
             =p\,g_{p^{\nu-2}}(a,0).
\end{equation*}
In fact, the inner sum equals~$p$ when~$p\mid z_0$ and vanishes otherwise.
Writing~$z_0=pz_1$ then leaves~$z_1$ modulo~$p^{\nu-2}$ with phase~$e_{p^{\nu-2}}(az_1^2)$.
The recurrence, with~$g_1(a,0)=1$ and the prime case, proves the fourth power identity
for all odd prime powers.
The Chinese remainder decomposition used in~\eqref{eq:crt} factors~$g_q(a,0)$ into the corresponding
prime power sums, each with a unit coefficient.
This proves~\eqref{eq:oddG}.

\subsection{Lifting an odd denominator}

For odd~$v\in\N$, integers~$r,t$ and~$b\in\Z_v^4$, put
\begin{equation}\label{eq:B}
 \mathcal K_v(r,t;b)=v^{-2}\stsum_{a\in\Z_v}e_v\big(-ar-\overline{4a}\,t Q(b)\big).
\end{equation}
The two integer parameters may be read modulo~$v$. Orthogonality in~$r$ gives
\begin{equation}\label{eq:Bsq}
 \sum_{r\in\Z_v}|\mathcal K_v(r,t;b)|^2=v^{-3}|\Z_v^\times|\le v^{-2}.
\end{equation}
We shall use the uniformity of~\eqref{eq:Bsq} in~$t$ to pass from denominator~$v$ to~$vd$, even
when~$v$ and~$d$ have common prime factors.

Write~$\mu:\N\to\{-1,0,1\}$ for the M\"obius function.
It vanishes on multiples of a prime square and equals~$(-1)^j$ on products of~$j$ distinct primes,
including~$\mu(1)=1$.

\begin{lemma}\label{lem:lifts}
For odd positive integers~$v,d$, every~$b\in\Z_v^4$ and every~$n\in\N$,
\begin{equation}\label{eq:lifts}
 C_{vd}(n,b/v)=
 \sum_{\substack{he=d\\(e,v)=1\\h\mid n}}\frac{\mu(e)}{he^2}\,\mathcal K_v(n/h,h;b).
\end{equation}
The indices~$h,e$ in the sum are positive integers.
\end{lemma}
\begin{proof}
To prove~\eqref{eq:lifts}, we separate the coprimality conditions modulo~$v$ and~$d$.
Represent~$b/v$ by~$db/(vd)$ and use~\eqref{eq:oddG} in~\eqref{eq:C}.
For~$(a,vd)=1$, the inverse of~$4a$ modulo~$vd$ reduces to its inverse modulo~$v$.
Thus, indicating the modulus on each inverse, we have
\begin{equation*}
 e_{vd}\big(-\overline{4a}_{vd}\,d^2 Q(b)\big)
 =e_v\big(-\overline{4a}_v\,d Q(b)\big).
\end{equation*}
The phase on the right is defined for every~$a$ coprime to~$v$. We may therefore
impose coprimality with~$d$ by an indicator, even if~$(v,d)>1$:
\begin{equation*}
 C_{vd}(n,b/v)=\frac{1}{v^2d^2}
 \sum_{\substack{a\in\Z_{vd}\\(a,v)=1}}
 \ind_{(a,d)=1}\, e_{vd}(-an)e_v\big(-\overline{4a}\,d Q(b)\big).
\end{equation*}
Expand~$\ind_{(a,d)=1}=\sum_{e\mid(a,d)}\mu(e)$.
Only~$e$ coprime to~$v$ can occur.
For each such~$e\mid d$, multiplication by~$e$ maps the classes modulo~$vd/e$
bijectively onto the multiples of~$e$ modulo~$vd$. Since~$(e,v)=1$, it also preserves
coprimality with~$v$.
Writing~$d=he$ and~$a=ea'$ leaves a sum over classes~$a'\bmod vh$ coprime to~$v$, and
\begin{equation*}
 e_{vd}(-an)=e_{vh}(-a'n),\qquad
 \overline{4a}\,d\equiv\overline{4a'}\,h\pmod v.
\end{equation*}
Fix a representative~$a_0$ of a unit class modulo~$v$.
The second phase is the same for all~$h$ lifts~$a'=a_0+lv$ with~$0\le l<h$, whereas the first gives
\begin{equation*}
 \sum_{l=0}^{h-1}e_{vh}(-(a_0+lv)n)
 =\begin{cases}
 h e_v(-a_0 n/h)& h\mid n,\\
 0& h\nmid n.
 \end{cases}
\end{equation*}
For~$h\mid n$ the sum over~$a_0$ is~$v^2\mathcal K_v(n/h,h;b)$.
Now~$h/d^2=1/(he^2)$ gives~\eqref{eq:lifts}.
\end{proof}

\subsection{Two bounds for a sum of lifts}

The number of possible values of~$(h,v)$ will enter one of our estimates.
Write~$\tau(v)=\#\{t\in\N:t\mid v\}$.
We recall that~$\tau(v)\lesssim_\varepsilon v^\varepsilon$ for each fixed~$\varepsilon>0$.
Indeed,~$a+1\le2^a\le p^{a\varepsilon}$ for every integer~$a\ge0$ when the prime~$p$ is large
enough.
For each remaining prime the supremum of~$(a+1)p^{-a\varepsilon}$ over~$a\ge0$ is finite.
Multiplying over the prime factorisation of~$v$ gives the bound.

For each~$\gamma$ we shall sum over denominators before taking the supremum over~$n$.
This is possible because the same scalar~$z_\gamma$ multiplies each occurrence of~$\gamma$.
To prove~\eqref{eq:oneOrder}, we obtain~$z_\gamma$ by evaluating the convolution
in~\eqref{eq:order} at a fixed lattice point (see~\S\ref{sec:poisson}).

\begin{lemma}\label{lem:coeff}
Let~$s=2^jv$ with~$j\in\Z_{\ge0}$ and~$v$ a positive odd integer.
Fix an integer~$k\ge j$, a real number~$D\ge1$, and a set~$I\subseteq[1,D]$ of positive odd
integers.
Write each~$\gamma\in\Gamma_s$ uniquely as~$\gamma_2+b/v$, where~$\ord(\gamma_2)=2^j$
and~$b\in\Z_v^4$.
For~$z=(z_\gamma)_{\gamma\in\Gamma_s}\in\C^{\Gamma_s}$ define
\begin{equation*}
 \mathcal C_{u,r,t}(z)=\sum_{\gamma\in\Gamma_s}
 C_{2^k}(u,\gamma_2)\mathcal K_v(r,t;b)z_\gamma,
\end{equation*}
where~$u\in\Z_{2^k}$, $r\in\Z_v$ and~$t$ runs over the positive divisors of~$v$. Then
\begin{equation}\label{eq:coeff}
 \sup_{n\in\mathcal N}\frac{1}{\rho(n)}
 \left|\sum_{d\in I}\sum_{\gamma\in\Gamma_s}C_{2^kvd}(n,\gamma)z_\gamma\right|
 \le 2\max_{u,r,t}|\mathcal C_{u,r,t}(z)|.
\end{equation}
An alternative upper bound for the same supremum is
\begin{equation}\label{eq:coeff2}
 2\sum_{1\le h\le D}\frac1h\max_{u,r}|\mathcal C_{u,r,(h,v)}(z)|.
\end{equation}
\end{lemma}
\begin{proof}
For both bounds we first separate the power of two from the odd part of the denominator.
Apply~\eqref{eq:crt} with the factors~$2^k$ and~$vd$.
By~\eqref{eq:lifts} of Lemma~\ref{lem:lifts}, the sum inside the absolute value in~\eqref{eq:coeff}
equals
\begin{equation*}
 \sum_{\substack{he\in I\\(e,v)=1\\h\mid n}}\frac{\mu(e)}{he^2}
 \sum_{\gamma\in\Gamma_s} C_{2^k}(n,\gamma_2) \mathcal K_v(n/h,h;b)z_\gamma.
\end{equation*}
The weight~$1/h$ will be summed using~$\rho(n)$. For this to work, we need a maximum
that bounds the inner sum for every~$h\mid n$ without estimating its frequencies separately.
We therefore reduce the second parameter of~$\mathcal K_v$ to a divisor of~$v$.
Given~$h$, put~$t=(h,v)$.
Choose~$w\in\Z_v^\times$ with~$tw\equiv h\pmod v$.
To do this, impose~$w\equiv h/t\pmod{v/t}$, which forces~$w$ to be prime to~$v/t$,
and~$w\equiv1\pmod p$ for the primes dividing~$v$ but not~$v/t$.
Substituting~$a=wa'$ in~\eqref{eq:B} gives
\begin{equation*}
 \mathcal K_v(n/h,h;b)=\mathcal K_v(w n/h,t;b).
\end{equation*}
Since~$w$ is independent of~$b$, the entire inner sum over~$\gamma$ is~$\mathcal C_{u,r,t}(z)$
with~$u=n\bmod 2^k$ and~$r=wn/h\bmod v$.
This holds also for~$v=1$ under the convention for the unit group.

The total absolute weight after normalisation is at most
\begin{equation*}
 \frac{1}{\rho(n)}\sum_{h\mid n}\frac1h\sum_{e=1}^\infty\frac{1}{e^2}<2.
\end{equation*}
This proves~\eqref{eq:coeff}.
Alternatively, keep~$h\le D$, drop the restriction~$h\mid n$ after maximising in~$u,r$, and
use~$\rho(n)\ge1$.
Summing~$e^{-2}$ as before gives~\eqref{eq:coeff2}.
\end{proof}

Estimate~\eqref{eq:coeff} is uniform in the number of denominators.
Estimate~\eqref{eq:coeff2} costs a factor of order~$1+\log D$ but avoids the maximum over divisors
of~$v$.
We shall use both estimates when summing over~$s$.

\subsection{The weight on the real line}

We now turn to the convolution factors. Fourier inversion in the argument
of~$h_{q/R}$ in~\eqref{eq:Dkernel} will first give the estimate~\eqref{eq:Done}
for a single denominator.
To sum over small denominators we replace~$\widehat h_{q/R}(t)$ by a constant on~$1+|t|\le R/q$ and
discard the integral over the complement.
The resulting error has square-summable maximal norms over the dyadic scales.
In the main term, each occurrence of a fixed frequency now has the same convolution factor, as
required in Lemma~\ref{lem:coeff}.

For a real parameter~$s>0$ consider~$h_s$ from~\eqref{eq:hs}.
We use the Fourier transform~$\widehat h_s(t)=\int_\R h_s(v)e(-tv)\,\dd v$.
We claim that there is a fixed real number~$c_\psi$ such that for~$0<s\le2$,~$v,t\in\R$ and
integers~$j,N\ge0$,
\begin{align}
 |\partial_v^j h_s(v)|&\lesssim_{j,N} s^{-1-j}(1+|v|/s)^{-N},\label{eq:hder}\\
 |\widehat h_s(t)|&\lesssim_N (1+s|t|)^{-N},\label{eq:hhat}\\
 |\widehat h_s(t)-c_\psi|&\lesssim s(1+|t|).\label{eq:hnear}
\end{align}

The rapid decay in~\eqref{eq:hder} comes from the cancellation of two Riemann sums.
Put~$C_\psi=\int_0^\infty\psi(v)\,\dd v/v$ and
\begin{equation*}
 A(s)=\sum_{l\ge1}\frac{\psi(sl)}l,\qquad
 H_0(u)=C_\psi-\sum_{l\ge1}\frac{\psi(|u|/l)}l\qquad(u\in\R).
\end{equation*}
Separating out the common integral in~\eqref{eq:hs} gives
\begin{equation*}
 h_s(v)=s^{-1}\phi(v)\big(A(s)-C_\psi+H_0(v/s)\big).
\end{equation*}
For~$v>0$ let~$a_1(v)=\psi(v)/v$ and~$a_2(v)=\psi(1/v)/v$, and extend both by zero to~$v\le0$.
These are smooth compactly supported functions with integral~$C_\psi$.
We have
\begin{equation*}
 A(s)=s\sum_{l\in\Z}a_1(sl),\qquad
 C_\psi-H_0(u)=\frac1{|u|}\sum_{l\in\Z}a_2(l/|u|)\quad(u\ne0).
\end{equation*}
Poisson summation therefore yields
\begin{equation*}
 A(s)-C_\psi=\sum_{k\in\Z\setminus\{0\}}\widehat a_1(k/s),\qquad
 H_0(u)=-\sum_{k\in\Z\setminus\{0\}}\widehat a_2(k|u|)\quad(|u|\ge1).
\end{equation*}
The sum for~$A(s)-C_\psi$ is~$O_N(s^N)$ for every~$N$, by taking at least~$N+2$ powers of decay
of~$\widehat a_1$.
The sum for~$H_0(u)$ and each of its derivatives decay faster than any power of~$|u|$
as~$|u|\to\infty$.
Indeed, the factors~$|k|^j$ arising from differentiation are absorbed by the rapid decay of the
derivatives of~$\widehat a_2$, which also justifies termwise differentiation.
On every bounded interval the defining sum for~$H_0$ is finite, and near zero~$H_0$ is constant.
Thus~$H_0$ is a Schwartz function.
In the formula for~$h_s$, the term~$A(s)-C_\psi$ is multiplied by a function supported in~$|v|\le1$,
where~$(1+|v|/s)^N\lesssim_N s^{-N}$.
When~$m$ of the~$j$ derivatives fall on~$H_0(v/s)$, the term has size at most
\begin{equation*}
 C_{j,N}s^{-1-m}(1+|v|/s)^{-N}
 \lesssim_{j,N}s^{-1-j}(1+|v|/s)^{-N},
\end{equation*}
since~$m\le j$ and~$s\le2$. The term with~$A(s)-C_\psi$ satisfies the same bound by
the support estimate and~$|A(s)-C_\psi|\lesssim_N s^N$. This proves~\eqref{eq:hder}.

Integrating~\eqref{eq:hder} gives
\[
 \|\partial_v^j h_s\|_{L^1(\R)}\lesssim_j s^{-j},\qquad
 \int_\R |v h_s(v)|\,\dd v\lesssim s.
\]
Integration by parts~$N$ times, together with the bound for~$j=0$, proves~\eqref{eq:hhat}.
Since~$|e(-tv)-1|\le2\pi|tv|$, the moment bound
gives~$|\widehat h_s(t)-\widehat h_s(0)|\lesssim s|t|$.
Taking~$c_\psi=\int_\R H_0(u)\,\dd u$, we have
\begin{equation*}
 \widehat h_s(0)-c_\psi
 =\frac{A(s)-C_\psi}{s}\int_\R\phi(v)\,\dd v+
 \int_\R(\phi(su)-1)H_0(u)\,\dd u
\end{equation*}
by a change of variables.
The first term is~$O(s)$ by the bound with~$N=2$, and the second is~$O(s)$
since~$|\phi(su)-1|\lesssim s|u|$.
This proves~\eqref{eq:hnear}.

\subsection{A maximal estimate for one denominator}

For~$f\in\ell^1(\Z^4)$ let~$\widehat f(\xi)=\sum_{y\in\Z^4}f(y)e(-y\cdot\xi)$ for~$\xi\in\T^4$, and
extend the transform to~$\ell^2$ by Plancherel.
For a bounded measurable~$m:\T^4\to\C$ let~$T_m:\ell^2(\Z^4)\to\ell^2(\Z^4)$ denote the operator
given by~$\widehat{T_m f}=m\widehat f$.

In this section and the next it suffices to prove the maximal estimates for finitely supported
functions.
Indeed, for bounded linear operators~$T_1,\ldots,T_m$ on~$\ell^2(\Z^4)$ and~$f,g\in\ell^2(\Z^4)$,
\[
 \left\|\max_{1\le j\le m}|T_j f|-\max_{1\le j\le m}|T_j g|\right\|_2
 \le \sum_{j=1}^m\|T_j(f-g)\|_2.
\]
Thus the estimates for each finite family extend by density.
For a countable family, exhaust the indices by finite sets and apply monotone convergence to the
squares of the maxima.
The functions~$G_{B,\alpha}^>$ already have finite support.

Fix~$R\in\D$, $R\ge4$, $1\le q\le2R$ integral and~$n\in\mathcal N_R$.
For~$\alpha\in\T$ define~$U_{R,\alpha}:\ell^2(\Z^4)\to\ell^2(\Z^4)$ by
\begin{equation}\label{eq:theta}
 U_{R,\alpha}f(x)=R^{-4}\sum_{y\in\Z^4}\exp(-\pi Q(y)/R^2)e(\alpha Q(y))f(x-y).
\end{equation}
The summability of the Gaussian makes this a bounded convolution operator.
To insert the operators~\eqref{eq:theta} in~\eqref{eq:Dkernel}, put~$z=x-y$.
Fourier inversion for~$h_{q/R}$ introduces the factor~$e(t(Q(z)-n)/R^2)$.
Each character in the Ramanujan sum then combines with it as follows:
\begin{equation*}
 e_q\big(a(Q(z)-n)\big)e\big(t(Q(z)-n)/R^2\big)
 =e_q(-an)e(-nt/R^2)e\big((a/q+t/R^2)Q(z)\big).
\end{equation*}
The last factor supplies precisely the phase in~\eqref{eq:theta}. Thus
\begin{equation}\label{eq:Dfourier}
 \mathcal D_{R,q,n}f
 =\frac{c_{R,n}}{\rho(n)}
 \stsum_{a\in\Z_q}e_q(-an)
 \int_\R \widehat h_{q/R}(t)e(-nt/R^2)U_{R,a/q+t/R^2}f\,\dd t.
\end{equation}
The integral converges absolutely at every point by~\eqref{eq:hhat} for finitely supported~$f$.
All dependence on the choice of~$n$ in this formula is in scalar factors outside~$U_{R,a/q+t/R^2}$.

For~$a\in\Z_q^\times$ and~$t\in\R$ set~$\alpha=a/q+t/R^2$,~$T=1+|t|$ and~$L=R/T$.
The Gaussians below have frequency width of order~$1/L$.
Define, for~$\eta\in\R^4$ and~$\gamma\in\Q^4/\Z^4$,
\begin{align}
 w_{R,t}(\eta)&=(1-2it)^{-2}\exp\left(-\frac{\pi R^2|\eta|^2}{1-2it}\right),\notag\\
 W_{R,t,\gamma}(\xi)&=\sum_{l\in\Z^4}w_{R,t}(\xi-\gamma-l),\qquad \xi\in\T^4.\label{eq:Wgamma}
\end{align}
In the second formula the representatives of~$\xi,\gamma$ are arbitrary.
We use these definitions also for~$R=1,2$.

Finite Fourier inversion and~\eqref{eq:G} give
\begin{equation*}
 e_q(aQ(y))=\sum_{q\gamma=0}G_q(a,\gamma)e(\gamma\cdot y).
\end{equation*}
The Euclidean Fourier transform of~$z\mapsto R^{-4}\exp(-\pi(1-2it)|z|^2/R^2)$ is~$w_{R,t}$.
This follows by multiplying four copies of the one-variable Gaussian transform, which extends to
complex parameters with positive real part by analytic continuation.
In the multiplier of~$U_{R,\alpha}$ the factor~$e(\gamma\cdot y)$ changes the
Fourier variable from~$\xi$ to~$\xi-\gamma$. For each~$\gamma$, Poisson summation gives
\begin{equation*}
 R^{-4}\sum_{y\in\Z^4}e^{-\pi(1-2it)Q(y)/R^2}e(-(\xi-\gamma)\cdot y)
 =\sum_{l\in\Z^4} w_{R,t}(\xi-\gamma-l).
\end{equation*}
Multiplying by~$G_q(a,\gamma)$ and summing over~$\gamma$ yields
\begin{equation}\label{eq:pois}
 \widehat{U_{R,\alpha}f}(\xi)=
 \sum_{q\gamma=0}G_q(a,\gamma)W_{R,t,\gamma}(\xi)\widehat f(\xi).
\end{equation}
Since~$\Re((1-2it)^{-1})=(1+4t^2)^{-1}$, there is an absolute constant~$c>0$ such that
\begin{equation}\label{eq:damp}
 |w_{R,t}(\eta)|\lesssim T^{-2}\exp(-cL^2|\eta|^2).
\end{equation}
The sum of these bounds over all~$\gamma$ with~$q\gamma=0$ and all their integer translates can be
estimated using
\begin{equation}\label{eq:separate}
 \sup_{\xi\in\R^4}\sum_{b\in\Z^4}\exp(-cL^2|\xi-b/q|^2)
 \lesssim_c (1+q/L)^4.
\end{equation}
Indeed, in one dimension choose a nearest point~$b_0/q$ to~$\xi$.
The two terms~$b_0\pm j$ for~$j\ge1$ have distance at least~$j/(2q)$ from~$\xi$ after scaling
by~$1/q$.
Their sum over~$j$ is bounded by~$C_c q/L$ by comparison with a Gaussian integral.
Taking the product of the four bounds proves~\eqref{eq:separate} for every~$c>0$.

Write~$\sigma=q/R$.
By~\eqref{eq:Gbound} and~\eqref{eq:pois}--\eqref{eq:separate}, Plancherel gives
\begin{equation}\label{eq:Dall}
 \|U_{R,a/q+t/R^2}f\|_2
 \lesssim q^{-2}T^{-2}(1+\sigma T)^4\|f\|_2.
\end{equation}
In~\eqref{eq:Dfourier} we take absolute values inside the integral and the sum
before maximising over~$n\in\mathcal N_R$.
Since~$c_{R,n}/\rho(n)\lesssim1$, Minkowski's inequality gives
\begin{equation*}
 \Big\|\max_{n\in\mathcal N_R}|\mathcal D_{R,q,n}f|\Big\|_2
 \lesssim\stsum_{a\in\Z_q}\int_\R|\widehat h_\sigma(t)|
                  \|U_{R,a/q+t/R^2}f\|_2\,\dd t.
\end{equation*}
There are at most~$q$ terms, and~$\sigma\le2$ implies~$1+\sigma T\le3(1+\sigma|t|)$.
Using~\eqref{eq:hhat} with~$N=6$ and~\eqref{eq:Dall}, we obtain
\begin{equation*}
 \Big\|\max_{n\in\mathcal N_R}|\mathcal D_{R,q,n}f|\Big\|_2
 \lesssim q^{-1}\int_\R T^{-2}(1+\sigma|t|)^{-2}\,\dd t\,\|f\|_2
 \lesssim q^{-1}\|f\|_2.
\end{equation*}
This is~\eqref{eq:Done}.

\subsection{A common weight for the small denominators}\label{sec:poisson}

When~$1+|t|\le R/q$, the width~$1/L$ of the Gaussians in~\eqref{eq:damp} is at most the
spacing~$1/q$.
In~\eqref{eq:Dfourier} we therefore replace~$\widehat h_{q/R}(t)$
by~$c_\psi\ind_{\{1+|t|\le R/q\}}$.
With
\begin{equation*}
 D_R(t)=\min\{Q_R,R/(1+|t|)\}
\end{equation*}
the resulting approximation to~$L_{R,n}f$ is~$\kappa_R c_\psi P_{R,n}f$, where
\begin{equation}\label{eq:principal}
 P_{R,n}f=\frac{c_{R,n}}{\rho(n)}\int_\R e(-nt/R^2)
 \sum_{q\le D_R(t)}\stsum_{a\in\Z_q}e_q(-an)U_{R,a/q+t/R^2}f\,\dd t.
\end{equation}
We claim that
\begin{equation}\label{eq:compare}
 \Big\|\max_{n\in\mathcal N_R}|(L_{R,n}-\kappa_R c_\psi P_{R,n})f|\Big\|_2
 \lesssim J_R^{-2}(1+\log J_R)\|f\|_2.
\end{equation}

For~$q\le Q_R$ we have~$\sigma=q/R\le J_R^{-2}\le1/9$.
On~$T\le1/\sigma$ we have~$|\widehat h_\sigma(t)-c_\psi|\le C\sigma T$ by~\eqref{eq:hnear},
and~$(1+\sigma T)^4$ is bounded.
On~$T>1/\sigma$ use~\eqref{eq:hhat} with~$N=6$ to absorb this fourth power.
In particular, if~$\sigma=q/R$ and~$T=1+|t|$, the scalar error satisfies
\begin{equation*}
 (1+\sigma T)^4
 \big|\widehat h_\sigma(t)-c_\psi\ind_{\{T\le1/\sigma\}}\big|
 \lesssim
 \begin{cases}
 \sigma T,&T\le1/\sigma,\\
 1,&T>1/\sigma.
 \end{cases}
\end{equation*}
As in the proof of~\eqref{eq:Done}, we take absolute values in~\eqref{eq:Dfourier}
before maximising in~$n$. The sum over the units contributes at most~$q$ and
the remaining factor in~\eqref{eq:Dall} is~$q^{-2}T^{-2}$. Hence the maximal error
for a single~$q$ has~$\ell^2$ norm at most
\begin{equation*}
 Cq^{-1}\left(\sigma\int_{T\le1/\sigma}T^{-1}\,\dd t+
                     \int_{T>1/\sigma}T^{-2}\,\dd t\right)\|f\|_2
 \lesssim R^{-1}(1+\log(R/q))\|f\|_2.
\end{equation*}
Suppose~$Q_R\ge1$.
In the range~$2^{-j-1}Q_R<q\le2^{-j}Q_R$, there are at most~$2^{-j}Q_R$ denominators,
and~$\log(R/q)\le\log(R/Q_R)+(j+1)\log2$.
Summing over~$j\ge0$ bounds the total cost by
\begin{equation*}
 C\frac{Q_R}R(1+\log(R/Q_R))\|f\|_2
 \lesssim J_R^{-2}(1+\log J_R)\|f\|_2.
\end{equation*}
When~$Q_R<1$ both sums are empty.
Since~$\kappa_R$ is bounded, this proves~\eqref{eq:compare}.

We now group the terms in~\eqref{eq:principal} by their spatial frequencies.
For fixed~$q,t$, inserting~\eqref{eq:pois} and summing first in~$a$ gives
\begin{equation*}
 \stsum_{a\in\Z_q}e_q(-an)U_{R,a/q+t/R^2}f
 =\sum_{q\gamma=0} C_q(n,\gamma) T_{W_{R,t,\gamma}}f.
\end{equation*}
A frequency~$\gamma$ of order~$s$ occurs exactly for the multiples~$q$ of~$s$, with the same
convolution~$T_{W_{R,t,\gamma}}f$ for all those~$q$.
Thus, defining for~$s\in\N$,~$s\le D_R(t)$ and~$n\in\mathcal N$,
\begin{equation}\label{eq:order}
 V_{R,t,s,n}f=\frac{1}{\rho(n)}\sum_{\substack{q\le D_R(t)\\s\mid q}}
 \sum_{\gamma\in\Gamma_s}C_q(n,\gamma)T_{W_{R,t,\gamma}}f,
\end{equation}
we arrive at the following identity for~$n\in\mathcal N_R$,
\begin{equation}\label{eq:P}
 P_{R,n}f=c_{R,n}\int_\R e(-nt/R^2)
 \sum_{s\le D_R(t)} V_{R,t,s,n}f\,\dd t.
\end{equation}
Whenever the sum is nonempty,~$s\le D_R(t)\le L$.
We will first exploit this frequency separation at fixed~$R,t$, and then use a smaller set of orders
for which the frequency localisation can be taken independent of~$R$.

\section{The small denominator estimates}\label{sec:low}

To complete the proof of Proposition~\ref{prop:low} we need~\eqref{eq:Lhi}
for the large values of the input and~\eqref{eq:Lall} for a fixed input at all scales.
By~\eqref{eq:compare}, it remains to estimate the operator~$P_{R,n}$ in~\eqref{eq:P}.
Fix~$t\in\R$, and recall that~$T=1+|t|$,~$L=R/T$ and~$D_R(t)=\min(Q_R,L)$.
For any one order~$s\le D_R(t)$, the Gaussian estimate~\eqref{eq:separate}
gives~$\sum_{\gamma\in\Gamma_s}|W_{R,t,\gamma}(\xi)|\lesssim T^{-2}$ uniformly in~$\xi$.
To sum over~$s$, we estimate the Fourier mass of~$f$ near~$\Gamma_s$ and count how many times
each~$\xi\in\T^4$ contributes as~$s$ varies.

We use this count first at a single scale. It allows us to discard large~$s$ and large~$T$
with an error whose squared norm is summable in~$R$. The remaining terms require a
different argument: the neighbourhoods in which we measure the Fourier mass must now
work for every scale in the supremum. We construct them at the end of this section.

\subsection{Counting nearby rational points}

Fixing one point~$a/q$ of order~$q$ in a small cube constrains every other denominator~$s$ in that
cube.
Indeed, multiplication by~$s$ must bring each coordinate of~$a/q$ close to an integer.
We count the possible residues of~$s$ by imposing these four conditions in succession.

\begin{lemma}\label{lem:count}
For~$S\in\N$,~$\xi\in\R^4$ and~$\delta>0$,
\begin{align}
 &\#\{(s,b)\in\N\times\Z^4:S\le s<2S,\ (s,b_1,\ldots,b_4)=1,\ |\xi-b/s|_\infty\le\delta\}\notag\\
 &\hspace{30mm}\lesssim 1+S^2\delta(1+S\delta)^3.\label{eq:count}
\end{align}
Consequently, if~$L\ge S/2$ and~$c>0$,
\begin{equation}\label{eq:countG}
 \sum_{S\le s<2S}\ \sum_{\substack{b\in\Z^4\\(s,b_1,\ldots,b_4)=1}}
 \exp(-c L^2|\xi-b/s|^2)\lesssim_c 1+S^2/L.
\end{equation}
\end{lemma}

\begin{proof}
If~$8S\delta\ge1$, for each of the~$S$ denominators~$s$ there are at most~$(1+4S\delta)^4$ choices
of~$b$, since~$|b-s\xi|_\infty\le 2S\delta$.
As~$1+4S\delta\le12S\delta$ in this case, we get~\eqref{eq:count}.
Suppose then that~$8S\delta<1$.
Each denominator now determines at most one~$b$ because~$4S\delta<1$.

If the set in~\eqref{eq:count} is nonempty, choose one member~$(q,a)$.
Every member~$(s,b)$ satisfies
\begin{equation*}
 \left|s\frac{a_i}{q}-b_i\right|\le 2s\delta\le 4S\delta
 \qquad(1\le i\le4).
\end{equation*}
Let~$q_0=1$ and let~$q_i$ be the least positive integer clearing the first~$i$ coordinates of~$a/q$.
Then~$q_{i-1}\mid q_i$ and~$q_4=q$ by primitivity.
Put~$m_i=q_i/q_{i-1}$.

Fix one admissible residue~$s_0$ modulo~$q_{i-1}$. All of its lifts
$s=s_0+jq_{i-1}$, $0\le j<m_i$, satisfy the same first~$i-1$ restrictions,
because~$q_{i-1}a_h/q\in\Z$ for~$h<i$. For the next coordinate we have
\begin{equation*}
 \frac{s a_i}q=\frac{s_0 a_i}q+j\frac{q_{i-1}a_i}q\pmod1.
\end{equation*}
The increment has order exactly~$m_i$: the least positive multiple of~$q_{i-1}$
that also clears~$a_i/q$ is~$q_i$. The lifts therefore give~$m_i$ equally spaced
points on~$\R/\Z$. An arc of length~$8S\delta<1$ about zero contains at
most~$1+8S\delta m_i$ of them.
Thus the number of possible residues of~$s$ modulo~$q$ is at most
\begin{equation*}
 \prod_{i=1}^4(1+8S\delta m_i)
 \le 1+15\cdot8S\delta\,q\lesssim 1+S^2\delta.
\end{equation*}
In the expansion each nonconstant term is at most~$8S\delta\,q$, since~$8S\delta<1$
and~$\prod_i m_i=q$.
As~$q\ge S$, distinct denominators in~$[S,2S)$ give distinct residues modulo~$q$.
This proves~\eqref{eq:count}.

For~\eqref{eq:countG}, apply~\eqref{eq:count} in the cube of radius~$1/L$ and in each larger cube of
radius~$2^l/L$ for integers~$l\ge1$.
In the part of the latter cube outside the previous cube, the Gaussian is at most~$\exp(-c4^{l-1})$.
Since~$S/L\le2$, the count in the cube of radius~$2^l/L$ is~$O(1+2^{4l}S^2/L)$.
The weighted sum gives~\eqref{eq:countG}.
\end{proof}

\subsection{A dyadic interval of orders}

For~$f\in\ell^2(\Z^4)$, $s\in\N$ and~$L>0$, we measure the Fourier mass near the points of order~$s$
by
\begin{equation}\label{eq:energy}
 E_s(f;L)^2=
 \int_{\T^4}|\widehat f(\xi)|^2
 \sum_{\substack{b\in\Z^4\\(s,b_1,\ldots,b_4)=1}}
 \exp(-cL^2|\xi-b/s|^2)\,\dd\xi,
\end{equation}
where~$c$ is as in~\eqref{eq:damp}.
The sum is periodic in~$\xi$.
Primitivity means that~$\ord(b/s)=s$.

Take~$L=R/T$. For~$1\le s\le D_R(t)$ we first show that
\begin{equation}\label{eq:oneOrder}
 \Big\|\sup_{n\in\mathcal N}|V_{R,t,s,n} f|\Big\|_2
 \lesssim \frac{T^{-2}}{s}\min\big\{s^{1/4},1+\log(D_R(t)/s)\big\}\,E_s(f;L).
\end{equation}
The supremum has been enlarged from~$\mathcal N_R$ to~$\mathcal N$.
This is possible because the coefficients in~\eqref{eq:order} make sense for all these~$n$ and the
remaining operators are independent of~$n$.

Write~$s=2^jv$ with~$v$ odd.
Group the multiples of~$s$ in~\eqref{eq:order} as~$q=2^kvd$ with~$k\ge j$ and~$d$ odd.
At fixed~$k$ the variable~$d$ runs over the odd integers in~$[1,D]$, where~$D=D_R(t)/(2^kv)$.
If~$D<1$ there is nothing to estimate.
Otherwise apply Lemma~\ref{lem:coeff} pointwise with
\begin{equation*}
 z_\gamma(x)=T_{W_{R,t,\gamma}}f(x)\qquad(\gamma\in\Gamma_s).
\end{equation*}
For every positive divisor~$t_0$ of~$v$ we claim that
\begin{equation}\label{eq:F}
 \Big\|\max_{u\in\Z_{2^k},\,r\in\Z_v}
 |\mathcal C_{u,r,t_0}(z(\cdot))|\Big\|_2
 \lesssim \frac{T^{-2}}{2^kv} E_s(f;L).
\end{equation}
For fixed~$u,r$ and~$\gamma=\gamma_2+b/v$ write
\begin{equation*}
 a_\gamma(u,r)=C_{2^k}(u,\gamma_2)\mathcal K_v(r,t_0;b).
\end{equation*}
Bound the pointwise maximum by the square function in~$u,r$. Applying
Plancherel to each term of the square sum gives
\begin{align*}
 &\Big\|\max_{u,r}|\mathcal C_{u,r,t_0}(z(\cdot))|\Big\|_2^2\\
 &\qquad\le\int_{\T^4}|\widehat f(\xi)|^2
 \sum_{u,r}\left|\sum_{\gamma\in\Gamma_s}a_\gamma(u,r)W_{R,t,\gamma}(\xi)\right|^2\,\dd\xi.
\end{align*}
To separate the frequencies while keeping their Gaussian weights, fix~$\xi,u,r$,
write~$a_\gamma=a_\gamma(u,r)$ and apply Cauchy--Schwarz:
\begin{align*}
 \left|\sum_{\gamma\in\Gamma_s}a_\gamma W_{R,t,\gamma}(\xi)\right|^2
 &\le \left(\sum_{\gamma\in\Gamma_s}|W_{R,t,\gamma}(\xi)|\right)
 \sum_{\gamma\in\Gamma_s}|a_\gamma|^2 |W_{R,t,\gamma}(\xi)|\\
 &\lesssim T^{-2}\sum_{\gamma\in\Gamma_s}|a_\gamma|^2|W_{R,t,\gamma}(\xi)|.
\end{align*}
Here we used~\eqref{eq:damp} and~\eqref{eq:separate} with~$q=s$, because~$s\le L$.
On the other hand,~\eqref{eq:Gbound} and~\eqref{eq:Bsq} give
\begin{equation*}
 \sum_{u\in\Z_{2^k}}\sum_{r\in\Z_v}|a_\gamma(u,r)|^2
 =\sum_u |C_{2^k}(u,\gamma_2)|^2\sum_r|\mathcal K_v(r,t_0;b)|^2
 \le\frac{16}{(2^kv)^2}.
\end{equation*}
Sum the preceding multiplier estimate over~$u,r$ and insert this bound.
By~\eqref{eq:damp},
\begin{equation*}
 \sum_{\gamma\in\Gamma_s}|W_{R,t,\gamma}(\xi)|
 \lesssim T^{-2}\sum_{\substack{b\in\Z^4\\(s,b_1,\ldots,b_4)=1}}
                    \exp(-c L^2|\xi-b/s|^2).
\end{equation*}
Thus after multiplication by~$|\widehat f(\xi)|^2$ and integration the squared norm on the left
of~\eqref{eq:F} is at most~$C T^{-4}(2^kv)^{-2} E_s(f;L)^2$, by Plancherel.

For the terms with a given~$k$, the two bounds in Lemma~\ref{lem:coeff} now
lead to different ways of using~\eqref{eq:F}. In~\eqref{eq:coeff} we have
\begin{equation*}
 \Big\|\max_{u,r,t_0}|\mathcal C_{u,r,t_0}(z(\cdot))|\Big\|_2^2
 \le\sum_{t_0\mid v}
 \Big\|\max_{u,r}|\mathcal C_{u,r,t_0}(z(\cdot))|\Big\|_2^2.
\end{equation*}
Including the factor~$2$ in~\eqref{eq:coeff}, the loss relative to~\eqref{eq:F}
is at most~$2\sqrt{\tau(v)}\le2\sqrt{2}\,s^{1/4}$, since the divisors of~$v$
pair up around~$\sqrt v$.
In~\eqref{eq:coeff2}, each~$h$ determines just one~$t_0=(h,v)$. We can apply~\eqref{eq:F}
for that divisor and then sum the norms with weights~$2/h$. This costs at
most~$2\sum_{h\le D}1/h\le2(1+\log D)$. We take the smaller of the two bounds.
Since
\begin{equation*}
 D\le D_R(t)/s,\qquad
 \sum_{k\ge j}\frac{1}{2^kv}=\frac2s
\end{equation*}
we obtain~\eqref{eq:oneOrder} by summing in~$k$.

For a dyadic~$S\le D_R(t)$, Lemma~\ref{lem:count}, in the form~\eqref{eq:countG},
and~\eqref{eq:energy} yield
\begin{equation}\label{eq:energyS}
 \sum_{S\le s<2S} E_s(f;L)^2\lesssim (1+S^2/L)\|f\|_2^2.
\end{equation}
To sum over the block~$S\le s<2S$, use Cauchy--Schwarz in~\eqref{eq:oneOrder} and
then~\eqref{eq:energyS}.
Since~$\sum_{S\le s<2S}s^{-2}\lesssim S^{-1}$, we obtain
\begin{align}
 &\sum_{\substack{S\le s<2S\\s\le D_R(t)}}
       \Big\|\sup_{n\in\mathcal N}|V_{R,t,s,n}f|\Big\|_2\notag\\
 &\quad\lesssim T^{-2}\min\{S^{1/4},1+\log(D_R(t)/S)\}
              \left(S^{-1/2}+\sqrt{S/L}\right)\|f\|_2\notag\\
 &\quad\lesssim T^{-2}\left(S^{-1/4}+\sqrt{\frac{S}{L}}
                    \left(1+\log\frac{D_R(t)}{S}\right)\right)\|f\|_2.\label{eq:orderblock}
\end{align}
We used the divisor bound for the term~$S^{-1/2}$ and the logarithmic bound for~$\sqrt{S/L}$.
This choice makes the first term summable starting from the smallest order, while the second can be
summed starting from the largest order.

\subsection{A remainder summable in the scale}

Put~$P_R=R^{1/40}$.
We retain the part of~\eqref{eq:P} for which both~$T$ and~$s$ are at most~$P_R$, namely
\begin{equation}\label{eq:short}
 P_{R,n}^{\,0} f=c_{R,n}\int_{T\le P_R} e(-nt/R^2)
       \sum_{s\le\min(P_R,D_R(t))} V_{R,t,s,n} f\,\dd t.
\end{equation}
The choice~$P_R=R^{1/40}$ has two consequences.
The kernel estimate below for~$P_{R,n}^{\,0}G_{B,\alpha}^>$ costs a factor~$P_R^5=R^{1/8}$.
Also, the Gaussians have width~$T/R\le R^{-39/40}$, much smaller than the separation of distinct
rational frequencies of orders at most~$P_R$.

We first estimate the contribution of~$T>P_R$ or~$s>P_R$ to~\eqref{eq:P}. We claim that
\begin{equation}\label{eq:long}
 \Big\|\max_{n\in\mathcal N_R}|(P_{R,n}-P_{R,n}^{\,0})f|\Big\|_2
 \lesssim (P_R^{-1/4}+\sqrt{Q_R/R})\|f\|_2\lesssim J_R^{-1}\|f\|_2.
\end{equation}
For~$D_R(t)\ge1$ let~$S_0$ be the largest power of two at most~$D_R(t)$.
In the growing term of~\eqref{eq:orderblock}, set~$S=2^{-j}S_0$ to obtain
\begin{equation}\label{eq:sumscale}
 \begin{aligned}
 \sum_{\substack{S\in\D\\S\le D_R(t)}}\sqrt{S/L}\big(1+\log(D_R(t)/S)\big)
 &\lesssim\sqrt{D_R(t)/L}\sum_{j=0}^\infty 2^{-j/2}(1+j)\\
 &\lesssim\min(1,\sqrt{Q_RT/R}).
 \end{aligned}
\end{equation}
For~$D_R(t)<1$ the sum is empty.
To estimate the difference in~\eqref{eq:long}, we use Minkowski's inequality in the two regions
\begin{equation*}
 \{T>P_R,\ s\le D_R(t)\},\qquad
 \{T\le P_R,\ P_R<s\le D_R(t)\}.
\end{equation*}
In the first region we sum~\eqref{eq:orderblock} over all~$S$, using~$\sum_{S\in\D} S^{-1/4}<\infty$
and~\eqref{eq:sumscale}.
The resulting norm is at most
\begin{equation*}
 C\int_{T>P_R}T^{-2}\,\dd t\,\|f\|_2\lesssim P_R^{-1}\|f\|_2.
\end{equation*}
In the second region we need only intervals with~$2S>P_R$. We obtain
\begin{equation*}
 \sum_{P_R<s\le D_R(t)}\Big\|\sup_{n\in\mathcal N}|V_{R,t,s,n}f|\Big\|_2
 \lesssim T^{-2}\big(P_R^{-1/4}+\sqrt{Q_RT/R}\big)\|f\|_2.
\end{equation*}
Integrating in~$t$ proves the first inequality in~\eqref{eq:long},
since~$\int_\R T^{-3/2}\,\dd t<\infty$.
The second follows from~$P_R^{-1/4}=R^{-1/160}\lesssim J_R^{-1}$ and~$Q_R/R=J_R^{-2}$.
Together with~\eqref{eq:compare} this gives
\begin{equation}\label{eq:Jerror}
 \Big\|\max_{n\in\mathcal N_R}|(L_{R,n}-\kappa_R c_\psi P_{R,n}^{\,0})f|\Big\|_2
 \lesssim J_R^{-1}\|f\|_2.
\end{equation}

To prove~\eqref{eq:Lhi} it remains to bound~$P_{R,n}^{\,0}G_{B,\alpha}^>$.
We first estimate the coefficient of each Gaussian kernel.
Fix~$\gamma\in\Gamma_s$ with~$s=2^jv$,~$v$ odd.
In~\eqref{eq:coeff} set~$z_\gamma=1$ and all other components to zero.
For each~$k\ge j$ use~$D=R$ and take~$I$ to consist of the positive odd integers~$d$
with~$2^kvd\le D_R(t)$.
Bounding the individual coefficients by~\eqref{eq:Gbound} and~\eqref{eq:Bsq}, we have
\begin{equation*}
 \sup_{n\in\mathcal N}\frac1{\rho(n)}
 \left|\sum_{\substack{q\le D_R(t)\\s\mid q}} C_q(n,\gamma)\right|
 \le 8\sum_{k\ge j}\frac1{2^kv}=\frac{16}s.
\end{equation*}
To compute the kernel of~$T_{W_{R,t,\gamma}}$, unfold the periodisation
in~\eqref{eq:Wgamma}. For~$y\in\Z^4$ we have~$e(l\cdot y)=1$ for every~$l\in\Z^4$, so
\begin{align*}
 \int_{\T^4}W_{R,t,\gamma}(\xi)e(y\cdot\xi)\,\dd\xi
 &=e(\gamma\cdot y)\int_{\R^4}w_{R,t}(\eta)e(y\cdot\eta)\,\dd\eta\\
 &=R^{-4}e^{-\pi Q(y)/R^2} e(\gamma\cdot y+tQ(y)/R^2),
\end{align*}
by the Gaussian transform used in~\eqref{eq:pois}.
Its modulus~$K_R(y)=R^{-4}\exp(-\pi Q(y)/R^2)$ is independent of~$\gamma$ and~$t$,
and~$\|K_R\|_2\lesssim R^{-2}$ by a Gaussian sum.
There are at most~$s^4$ frequencies of order~$s$, and the range of integration has length at
most~$2P_R$.
In~\eqref{eq:short} we therefore have
\begin{equation*}
 \max_{n\in\mathcal N_R}|P_{R,n}^{\,0} f|
 \lesssim P_R\sum_{s\le P_R}s^3(K_R*|f|)
 \lesssim P_R^5(K_R*|f|).
\end{equation*}

By~\eqref{eq:heightinput}, if~$M_B>0$ and~$G_{B,\alpha}^>(y)>0$, then~$G_B(y)>M_B R^{-2+\alpha}$.
Hence
\begin{equation*}
 \|G_{B,\alpha}^>\|_1\le R^{2-\alpha}M_B^{-1}\|G_B\|_2^2=R^{2-\alpha}M_B.
\end{equation*}
The inequality with right side~$R^{2-\alpha}M_B$ also holds when~$M_B=0$.
By the convolution inequality from~$\ell^1$ to~$\ell^2$ and~$\alpha\ge1/4$,
\begin{equation*}
 \Big\|\max_{n\in\mathcal N_R}|P_{R,n}^{\,0}G_{B,\alpha}^>|\Big\|_2
 \lesssim P_R^5\|K_R\|_2\|G_{B,\alpha}^>\|_1
 \lesssim R^{1/8-\alpha} M_B\lesssim J_R^{-1}M_B.
\end{equation*}
Together with~\eqref{eq:Jerror} and~$\|G_{B,\alpha}^>\|_2\le M_B$, this proves~\eqref{eq:Lhi}.
For an arbitrary~$f\in\ell^2(\Z^4)$ we cannot use the same~$\ell^1$ estimate.
We shall instead exploit orthogonality on disjoint frequency neighbourhoods and a Gaussian maximal
estimate on a sublattice.

\subsection{A Gaussian maximal estimate on a sublattice}

For~$s\in\N$,~$R\in\D$ and~$t\in\R$ recall~$T=1+|t|$ and set
\begin{equation*}
 m_{R,t,s}(\xi)=\sum_{b\in\Z^4}w_{R,t}(\xi-b/s),\qquad \xi\in\T^4.
\end{equation*}
This sum contains all points of the grid~$s^{-1}\Z^4$, including those whose order is smaller
than~$s$.
The periodicity of~$m_{R,t,s}$ under translations by~$s^{-1}\Z^4$ will let us work on the cosets
of~$s\Z^4$.

\begin{lemma}\label{lem:heat}
For every~$s\in\N$,~$t\in\R$ and~$g\in\ell^2(\Z^4)$,
\begin{equation}\label{eq:heat}
 \left\|\sup_{\substack{R\in\D\\R\ge sT}}|T_{m_{R,t,s}}g|\right\|_2
 \lesssim T^{-2}(1+\log T)^{1/2}\|g\|_2.
\end{equation}
\end{lemma}

\begin{proof}
We compare the complex Gaussian with a positive one after removing their relative scalar factor.
Put
\begin{equation*}
 d_{R,t,s}=(1-2it)^2 m_{R,t,s}-m_{R,0,s}.
\end{equation*}
By the triangle inequality and~$|1-2it|^{-2}\lesssim T^{-2}$, the left side of~\eqref{eq:heat} is at
most a constant times
\begin{equation*}
 T^{-2}\left(
 \Big\|\sup_{R\in\D,\,R\ge s}|T_{m_{R,0,s}}g|\Big\|_2+
 \left(\sum_{\substack{R\in\D\\R\ge sT}}\|T_{d_{R,t,s}}g\|_2^2\right)^{1/2}
 \right).
\end{equation*}
Thus by Plancherel it suffices to prove
\begin{equation}\label{eq:heatGoals}
 \left\|\sup_{R\in\D,\, R\ge s}|T_{m_{R,0,s}}g|\right\|_2\lesssim\|g\|_2,
 \qquad
 \sup_{\xi\in\T^4}\sum_{\substack{R\in\D\\R\ge sT}}|d_{R,t,s}(\xi)|^2\lesssim 1+\log T.
\end{equation}

For the positive Gaussian we sum the kernel just computed at~$t=0$ over all
frequencies~$b/s$ with~$b\in\Z_s^4$. This gives the kernel of~$T_{m_{R,0,s}}$:
\begin{equation*}
 y\longmapsto \frac{s^4}{R^4}\exp(-\pi|y|^2/R^2)\ind_{s\Z^4}(y),\qquad y\in\Z^4.
\end{equation*}
Indeed, the sum of the modulations at all~$s^4$ grid points modulo~$\Z^4$ is~$s^4\ind_{s\Z^4}$.
For each~$a\in\{0,\ldots,s-1\}^4$ define~$g_a(z)=g(a+sz)$ for~$z\in\Z^4$.
On this coset put~$u=R/s\ge1$.
Separate~$|z'|_\infty\le u$ and the regions~$2^{l-1}u<|z'|_\infty\le2^lu$ for~$l\in\N$.
Then
\begin{align*}
 |T_{m_{R,0,s}}g(a+sz)|
 &\le u^{-4}\sum_{z'\in\Z^4}e^{-\pi|z'|^2/u^2}|g_a(z-z')|\\
 &\lesssim \left(1+\sum_{l\ge1}2^{4l}e^{-\pi4^{l-1}}\right)
 \sup_{m\in\Z,\,m\ge0}\frac{\sum_{|z'|_\infty\le m}|g_a(z-z')|}{(2m+1)^4}.
\end{align*}
The maximal cube average on the right is bounded on~$\ell^2(\Z^4)$ by the discrete Hardy--Littlewood
inequality.
Here is a direct argument.
Write~$\mathcal M h$ for this supremum with~$g_a$ replaced by~$h$.
For~$h\in\ell^1$ and~$\lambda>0$ take a finite subset of~$\{\mathcal M h>\lambda\}$ and a cube
centred at each point on which the average of~$|h|$ exceeds~$\lambda$.
Select disjoint cubes greedily in decreasing order of radius.
A discarded cube intersects a selected cube with at least as large a radius and lies in its triple.
Each triple contains at most~$3^4$ times as many lattice points as the original cube.
Thus
\begin{equation*}
 \#\{\mathcal M h>\lambda\}\le 3^4\lambda^{-1}\|h\|_1
\end{equation*}
by taking the supremum over finite subsets.
For~$h\in\ell^2$, apply the last bound at height~$\lambda/2$ to~$h\ind_{\{|h|>\lambda/2\}}$.
The complementary part has maximal function at most~$\lambda/2$.
Integrating against~$2\lambda\,\dd\lambda$ gives
\begin{equation*}
 \|\mathcal M h\|_2^2\lesssim \sum_z |h(z)|\int_0^{2|h(z)|}\dd\lambda
 =2\|h\|_2^2.
\end{equation*}
Squaring the bound for each coset and using~$\sum_a\|g_a\|_2^2=\|g\|_2^2$ proves the first part
of~\eqref{eq:heatGoals}.

To bound the sum of~$|d_{R,t,s}(\xi)|^2$, fix~$\xi\in\T^4$, choose a representative in~$\R^4$ and
round each coordinate of~$s\xi$ to a nearest integer to obtain~$b_0\in\Z^4$.
For~$b\ne b_0$ we have~$|s\xi-b|\ge |b-b_0|/2$.
Since~$R\ge sT$, the contribution of these terms to~$|d_{R,t,s}(\xi)|$ is bounded by
\begin{equation*}
 C\sum_{b\ne b_0}\exp\big(-c(R/(sT))^2|b-b_0|^2\big)\lesssim \exp\big(-c'(R/(sT))^2\big).
\end{equation*}
For the last inequality, use~$|b-b_0|\ge1$ in half the exponent and~$R/(sT)\ge1$
in the other half. The remaining sum~$\sum_{m\in\Z^4}e^{-c|m|^2/2}$ is finite.
As~$R/(sT)$ doubles at each step, the squared bound is summable uniformly in~$s,t$.

For the term~$b=b_0$ let~$u=R|\xi-b_0/s|$.
Both exponents~$-\pi u^2/(1-2it)$ and~$-\pi u^2$ lie in the closed left half-plane.
Along the segment joining them the derivative of the exponential has modulus at most
one. The distance between the exponents is~$\pi u^2|2t|/|1-2it|\le\pi u^2$.
On the other hand, the real parts of both exponents are at most~$-cu^2/T^2$. Hence
\begin{equation*}
 \left|\exp\left(-\frac{\pi u^2}{1-2it}\right)-e^{-\pi u^2}\right|
 \lesssim\min\{u^2,1,\exp(-cu^2/T^2)\}.
\end{equation*}
If~$\xi=b_0/s$ the difference vanishes.
Otherwise~$u$ doubles with~$R$.
For~$u\le1$ the squares are bounded by a constant times~$u^4$, whose sum is bounded
by~$\sum_{j\ge0}2^{-4j}$. For~$u>T$ we sum the Gaussian bound, using at most one value
of~$u$ in each interval~$(2^jT,2^{j+1}T]$,~$j\ge0$. This costs at
most~$C\sum_{j\ge0}\exp(-2c4^j)$. Only the range~$1<u\le T$ contributes a logarithm:
it contains at most~$1+\log_2 T$ scales, each with a bounded contribution.
This proves the second part of~\eqref{eq:heatGoals} and hence the lemma.
\end{proof}

\subsection{Frequency neighbourhoods independent of scale}

\begin{proof}[Proof of~\eqref{eq:Lall} in Proposition~\ref{prop:low}]
We have proved~\eqref{eq:Done} and~\eqref{eq:Lhi}.
For~\eqref{eq:Lall}, estimate the supremum of the errors in~\eqref{eq:Jerror} by their square sum:
\[
 \begin{aligned}
 &\left\|\sup_{\substack{R\in\D\\R\ge4}}\max_{n\in\mathcal N_R}
       |(L_{R,n}-\kappa_R c_\psi P_{R,n}^{\,0})f|\right\|_2^2\\
 &\qquad\le\sum_{\substack{R\in\D\\R\ge4}}
       \Big\|\max_{n\in\mathcal N_R}|(L_{R,n}-\kappa_R c_\psi P_{R,n}^{\,0})f|\Big\|_2^2
 \lesssim \sum_{R\in\D}J_R^{-2}\|f\|_2^2
 \lesssim \|f\|_2^2.
 \end{aligned}
\]
Since~$\kappa_R\lesssim1$, it remains to prove
\begin{equation}\label{eq:Jall}
 \left\|\sup_{\substack{R\in\D\\ R\ge4}}\max_{n\in\mathcal N_R}
        |P_{R,n}^{\,0} f|\right\|_2\lesssim\|f\|_2.
\end{equation}
Lemma~\ref{lem:heat} requires that~$g$ in~\eqref{eq:heat} be independent of~$R$.
We therefore localise~$\widehat f$ near each~$\gamma\in\Gamma_s$ in a neighbourhood whose size
depends only on~$s$.
On this neighbourhood the multiplier~$m_{R,t,s}$ differs from~$W_{R,t,\gamma}$ by an exponentially
small quantity.

In~\eqref{eq:short} we have~$T,s\le P_R$, so~$L\ge R^{39/40}\ge s$.
For each~$\gamma\in\Gamma_s$ define on~$\T^4$
\begin{equation*}
 \chi_\gamma(\xi)=\ind_{\{\min_{l\in\Z^4}|\xi-\gamma-l|_\infty<1/(100s^2)\}}.
\end{equation*}
Two distinct rational points of orders~$s,s'$ differ in at least one coordinate by a multiple
of~$1/(ss')$ that is nonzero modulo one.
If~$S\le s,s'<2S$, their distance on the torus in the maximum norm is at least~$1/(ss')>1/(4S^2)$.
Thus the supports of the~$\chi_\gamma$ with~$S\le s<2S$ are pairwise disjoint, including across
different orders in this interval.

In~\eqref{eq:order} replace
\begin{equation}\label{eq:local}
 W_{R,t,\gamma}\quad\longmapsto\quad m_{R,t,s}\chi_\gamma.
\end{equation}
Where~$\chi_\gamma=0$, every centre of a Gaussian in~$W_{R,t,\gamma}$ is at distance at
least~$1/(100s^2)$ from~$\xi$.
Where~$\chi_\gamma=1$, the additional centres in~$m_{R,t,s}$ are at distance at least~$1/(2s)$
from~$\xi$.
In each case we use half of the exponent in~\eqref{eq:damp} for this distance and sum the remaining
Gaussian by~\eqref{eq:separate}.
This yields
\begin{equation*}
 \|W_{R,t,\gamma}-m_{R,t,s}\chi_\gamma\|_\infty
 \lesssim T^{-2}\exp(-c' L^2/s^4)
 \le C T^{-2}\exp(-c'R),
\end{equation*}
since~$L^2/s^4\ge R^{74/40}$.
For the error we may bound~$|C_q(n,\gamma)|$ by~$4/q$, use~$\rho(n)\ge1$, and count all~$q^4$
frequencies satisfying~$q\gamma=0$.
Taking the modulus of each scalar coefficient before maximising over~$n$, we obtain by Plancherel
and Minkowski a bound for the maximal error in~\eqref{eq:short} of
\begin{equation*}
 C\sum_{q\le R}q^3\int_\R T^{-2}e^{-c'R}\,\dd t\,\|f\|_2\lesssim R^4e^{-c'R}\|f\|_2.
\end{equation*}
These norms are summable over~$R\in\D$.

To take the supremum over~$R$, write~$\widetilde V_{R,t,s,n}$ for the operator obtained
from~$V_{R,t,s,n}$ by~\eqref{eq:local}, interpreted as zero for~$s>D_R(t)$.
Let~$\widetilde P_{R,n}^{\,0}$ denote the corresponding operator in~\eqref{eq:short}.
First bound~$c_{R,n}$ uniformly for~$n\in\mathcal N_R$. In each term of order~$s$,
we can then enlarge the range of~$n$ to~$\mathcal N$ and take the supremum over
the scales for which that term occurs. The triangle inequality gives
\begin{align*}
 &\sup_{\substack{R\in\D\\R\ge4}}\max_{n\in\mathcal N_R}
       |\widetilde P_{R,n}^{\,0} f(x)|\\
 &\qquad\lesssim \int_\R\sum_{s\ge1}
 \sup_{\substack{R\in\D,\ R\ge4\\T,s\le P_R}}\sup_{n\in\mathcal N}
 |\widetilde V_{R,t,s,n}f(x)|\,\dd t .
\end{align*}
We will estimate the norm of each supremum inside the integral.
Fix~$t\in\R$ and~$s=2^j v$ with~$v$ odd.
For each integer~$k\ge j$ and~$u,r,t_0$ as in Lemma~\ref{lem:coeff}, let
\begin{equation*}
 g_{k,u,r,t_0}=\mathcal C_{u,r,t_0}\big((T_{\chi_\gamma}f)_{\gamma\in\Gamma_s}\big),\qquad
 H_s(f)^2=\sum_{\gamma\in\Gamma_s}\|T_{\chi_\gamma}f\|_2^2.
\end{equation*}
In this formula the coefficients of~$\mathcal C_{u,r,t_0}$ use the power~$2^k$.
All these functions~$g_{k,u,r,t_0}$ are independent of~$R$.
Apply~\eqref{eq:coeff} pointwise with~$D=R$, taking~$I$ to be the set of positive odd~$d$ for
which~$2^kvd\le D_R(t)$.
The multiplier~$m_{R,t,s}$ is common to every~$\gamma$ of order~$s$.
With the following choice of~$z_\gamma(x)$, linearity gives
\begin{equation*}
 z_\gamma(x)=T_{m_{R,t,s}}T_{\chi_\gamma}f(x),\qquad
 \mathcal C_{u,r,t_0}(z(x))=T_{m_{R,t,s}} g_{k,u,r,t_0}(x).
\end{equation*}
The set~$I$ still depends on~$R$, but the right side of~\eqref{eq:coeff} does not
involve~$I$. For each~$R$ we first sum that bound over~$k\ge j$, including the
indices for which~$I$ is empty. We then take the supremum in~$R$ separately for
each~$k,u,r,t_0$. Thus
\begin{equation}\label{eq:allscale}
 \sup_{\substack{R\in\D,\ R\ge4\\T,s\le P_R}}\sup_{n\in\mathcal N}
 |\widetilde V_{R,t,s,n}f|
 \le2\sum_{k\ge j}\max_{u,r,t_0}\sup_{R\in\D,\,R\ge sT}
 |T_{m_{R,t,s}}g_{k,u,r,t_0}|.
\end{equation}
Indeed,~$sT\le P_R^2=R^{1/20}\le R$ on the left.
For each fixed~$k$, bounding the maximum by the square function and applying
\eqref{eq:heat} of Lemma~\ref{lem:heat} to each~$g_{k,u,r,t_0}$ gives
\begin{align*}
 &\left\|\max_{u,r,t_0}\sup_{R\in\D,\,R\ge sT}
       |T_{m_{R,t,s}}g_{k,u,r,t_0}|\right\|_2^2\\
 &\qquad\le\sum_{u,r,t_0}
    \Big\|\sup_{R\in\D,\,R\ge sT}|T_{m_{R,t,s}}g_{k,u,r,t_0}|\Big\|_2^2\\
 &\qquad\lesssim T^{-4}(1+\log T)\sum_{u,r,t_0}\|g_{k,u,r,t_0}\|_2^2.
\end{align*}
To evaluate the last sum, recall that the functions~$T_{\chi_\gamma}f$
with~$\gamma\in\Gamma_s$ have disjoint Fourier supports. Writing~$\gamma=\gamma_2+b/v$
as in Lemma~\ref{lem:coeff}, we obtain by Plancherel
\begin{equation*}
 \|g_{k,u,r,t_0}\|_2^2
 =\sum_{\gamma\in\Gamma_s}
 |C_{2^k}(u,\gamma_2)|^2|\mathcal K_v(r,t_0;b)|^2\|T_{\chi_\gamma}f\|_2^2.
\end{equation*}
Summing first in~$u,r$ by~\eqref{eq:Gbound} and~\eqref{eq:Bsq}, then over
the~$\tau(v)$ choices of~$t_0$, yields
\begin{equation*}
 \sum_{u,r,t_0}\|g_{k,u,r,t_0}\|_2^2
 \le16\tau(v)(2^kv)^{-2}H_s(f)^2.
\end{equation*}
Consequently the~$\ell^2$ norm of the left side of~\eqref{eq:allscale} is bounded by
\begin{equation*}
 C T^{-2}(1+\log T)^{1/2}
 \sum_{k\ge j}\frac{\sqrt{\tau(v)}}{2^kv}H_s(f)
 \lesssim T^{-2}(1+\log T)^{1/2}s^{-3/4}H_s(f).
\end{equation*}
Here we used~$\sum_{k\ge j}(2^kv)^{-1}=2/s$ and~$\sqrt{\tau(v)}\lesssim s^{1/4}$.
For a dyadic interval~$S\le s<2S$ we can use the disjointness across orders as well.
Cauchy--Schwarz and Plancherel give
\begin{equation*}
 \sum_{S\le s<2S}s^{-3/4}H_s(f)
 \le S^{-1/4}\left(\sum_{S\le s<2S}H_s(f)^2\right)^{1/2}
 \le S^{-1/4}\|f\|_2.
\end{equation*}
We sum this bound over~$S\in\D$ and use
\begin{equation*}
 \int_\R(1+|t|)^{-2}\big(1+\log(1+|t|)\big)^{1/2}\,\dd t<\infty.
\end{equation*}
Minkowski's inequality now bounds the norm of the sum and integral majorising
the supremum of~$|\widetilde P_{R,n}^{\,0}f|$ by~$C\|f\|_2$. Indeed we can first
restrict to finitely many orders and a bounded interval of~$t$, then pass to the
limit by monotone convergence for the nonnegative majorant. This
proves~\eqref{eq:Jall} with the replacement~\eqref{eq:local}.
Adding the summable localisation error proves~\eqref{eq:Jall} itself.
Together with~\eqref{eq:Jerror} it proves~\eqref{eq:Lall}.
\end{proof}

\section{Large denominators and congruences along short directions}\label{sec:factor}

We begin the proof of Proposition~\ref{prop:classification} by estimating the
contribution of the centres we can remove one at a time.
For~$q=pL$ with~$p$ an odd prime and~$p\nmid L$, we group the centres
according to the residues of~$(x,n_x)$ modulo~$L$. Suppose that in each
group the centres lie in a hyperplane modulo~$p$ whose normal~$w$
satisfies~$Q(w)\ne0$ modulo~$p$. We then gain a factor of order~$p^{-1/2}$
in the finite group estimate, even if the hyperplane varies with the group.

The denominators in~$T_{R,n}$ form the set
\begin{equation*}
 \mathcal Q_R'=\{q\in\N: Q_R<q\le2R\}.
\end{equation*}
Fix~$R\in\D$ with~$R\ge4$.
Since~$R/q<J_R^2$, we can cover each enlarged box~$B^*$ by~$O(J_R^8)$ cubes of side~$q$.
Reduction modulo~$q$ is injective on the lattice points of each half-open cube.
On each cube we expand the smooth factor in~\eqref{eq:Dkernel} in a Fourier series.
The sum of the suprema of the coefficient moduli is~$O(R/q)$.
In each term a character multiplies~$f$ by a phase. The finite group operator
then uses only~$n_x\bmod q$. The smooth weight and the normalising factor can still
depend on the integer~$n_x$; we bound them uniformly for~$n_x\in\mathcal N_R$.

\subsection{A uniform estimate over all residues}

For~$q\in\N$ consider the operator
\begin{equation}\label{eq:finiteV}
 \begin{split}
 \mathcal V_q&:\ell^2(\Z_q^4)\longrightarrow\ell^2(\Z_q^4\times\Z_q),\\
 \mathcal V_q F(x,r)&=q^{-3}\sum_{y\in\Z_q^4}\mathcal R_q(Q(x-y)-r)F(y).
 \end{split}
\end{equation}
We evaluate~$Q$ in~$\Z_q$ and use the~$q$-periodicity of~$\mathcal R_q$.
We shall often evaluate~$\mathcal V_q F(x,r)$ at just one residue~$r$ for each~$x$.
Summing over all~$r$ gives the uniform bound
\begin{equation}\label{eq:finiteVnorm}
 \|\mathcal V_q F\|_{\ell^2(\Z_q^4\times\Z_q)}\le4\|F\|_{\ell^2(\Z_q^4)}.
\end{equation}
Indeed, at fixed~$r$ the Fourier multiplier in the spatial variable, at frequency~$\gamma=b/q$
with~$b\in\Z_q^4$, is
\begin{equation*}
 q^{-3}\stsum_{a\in\Z_q}e_q(-ar)
       \sum_{z\in\Z_q^4} e_q(aQ(z))e(-\gamma\cdot z)=q C_q(r,\gamma).
\end{equation*}
By~\eqref{eq:Gbound},
\begin{equation*}
 \sum_{r\in\Z_q}|q C_q(r,\gamma)|^2\le16.
\end{equation*}
To see the normalisation in Plancherel's identity, put
$\widehat F(b)=\sum_{y\in\Z_q^4}F(y)e_q(-b\cdot y)$ for~$b\in\Z_q^4$. Then
\begin{align*}
 \|\mathcal V_q F\|_2^2
 &=q^{-4}\sum_{b\in\Z_q^4}|\widehat F(b)|^2
          \sum_{r\in\Z_q}|q C_q(r,b/q)|^2\\
 &\le16q^{-4}\sum_{b\in\Z_q^4}|\widehat F(b)|^2=16\|F\|_2^2,
\end{align*}
which gives~\eqref{eq:finiteVnorm}.
At~$q=1$ the operator is the identity on a singleton.

For~$q=dL$ with~$(d,L)=1$, the Chinese remainder identification in the variables~$x,y,r$ gives
\begin{equation}\label{eq:vcrt}
 \mathcal V_q=\mathcal V_d\otimes\mathcal V_L.
\end{equation}
Indeed, the decomposition~$a/q=a_d/d+a_L/L\bmod1$ used in~\eqref{eq:crt}
gives~$\mathcal R_q(m)=\mathcal R_d(m)\mathcal R_L(m)$, and~$q^{-3}=d^{-3}L^{-3}$.
We may apply~$\mathcal V_d$ and~$\mathcal V_L$ in either order, keeping the other coordinates fixed
at each step.
To prove~\eqref{eq:planecrt} below we apply~$\mathcal V_L$ first.
For each fixed pair~$(x\bmod L,r\bmod L)$ we can then restrict the centres modulo the prime~$d=p$ to
a hyperplane.

\subsection{Transfer to finite groups}

Fix a box~$B=B_{R,j}$, a subset~$E\subseteq B$, and a map~$x\mapsto n_x\in\mathcal N_R$ on~$E$.
For~$q\in\mathcal Q_R'$ intersect~$E$ and~$B^*$ separately with the cubes~$ql+[0,q)^4$,~$l\in\Z^4$.
Write~$E'$ for a nonempty intersection with~$E$ and~$I$ for one with~$B^*$.
We call these sets blocks.
Each family contains at most~$C(R/q)^4$ blocks since~$q\le2R$.
Write~$\bar y$ and~$\bar n$ for reduction of an integer vector or an integer modulo~$q$.
Reduction is injective on any one block.

\begin{lemma}\label{lem:transfer}
Let~$f:\Z^4\to\C$ be supported in~$B^*$.
For each block~$I\subseteq B^*$ and a function~$\theta:I\to\C$ with~$|\theta|=1$,
let~$f_{I,\theta}:\Z_q^4\to\C$ be given by~$f_{I,\theta}(\bar y)=\theta(y)f(y)$ for~$y\in I$, and by
zero elsewhere.
If~$K\ge0$ satisfies
\begin{equation}\label{eq:finiteinput}
 \left(\sum_{x\in E'}|\mathcal V_q f_{I,\theta}(\bar x,\bar n_x)|^2\right)^{1/2}\le K,
\end{equation}
for every~$I,\theta$ and every block~$E'\subseteq E$, then
\begin{equation}\label{eq:transfer}
 \left(\sum_{x\in E}|\mathcal D_{R,q,n_x}f(x)|^2\right)^{1/2}
 \lesssim\frac1q\left(\frac Rq\right)^3 K.
\end{equation}
\end{lemma}

The constant~$K$ in~\eqref{eq:finiteinput} may depend on~$f$, for instance through the~$\ell^2$
norms of its restrictions to congruence classes.
It must be uniform in~$I$, $\theta$ and~$E'$.

\begin{proof}
We prove~\eqref{eq:transfer} first for~$f\ind_I$ on~$E'$ and then sum over the blocks.
We may assume~$E\ne\varnothing$.
Fix blocks~$I,E'$ and let~$y_0$ be the lower corner of the cube of side~$q$ containing~$I$.
Set~$s=q/R$.
For~$x\in E'$ define~$w_x:\R^4\to\R$ by
\begin{equation*}
 \xi_x=\frac{x-y_0}R,\qquad
 w_x(u)=e^{-\pi|\xi_x-su|^2}
 h_s\left(|\xi_x-su|^2-\frac{n_x}{R^2}\right).
\end{equation*}
For~$y\in I$, the variable~$u=(y-y_0)/q$ belongs to~$[0,1)^4$ and~$\xi_x-su=(x-y)/R$.
Also~$|\xi_x|\lesssim1$ because~$x\in B$,~$I\subseteq B^*$ and~$q\le2R$.

Choose a smooth function~$\chi$ equal to~$1$ on~$[0,1]^4$ and compactly supported in~$(-1,2)^4$.
We claim that for every multi-index~$\nu\in\Z_{\ge0}^4$,
\begin{equation*}
 \sup_{u\in\R^4}|\partial_u^\nu(\chi w_x)(u)|\lesssim_\nu s^{-1}.
\end{equation*}
If~$j$ of the derivatives fall on~$w_x$ and the other~$|\nu|-j$ on~$\chi$,
the change of variable~$u\mapsto\xi_x-su$ contributes~$s^j$.
On the support of~$\chi$ we have~$|\xi_x-su|\lesssim1$, so the derivatives
of the Gaussian and the polynomial in this new variable are bounded.
The chain rule leaves derivatives of~$h_s$ of orders~$m\le j$. By~\eqref{eq:hder}
their contribution, including the factor~$s^j$, is bounded by
\begin{equation*}
 s^j\|\partial^m h_s\|_\infty\lesssim_m s^{j-m}s^{-1}\le2^{|\nu|}s^{-1}.
\end{equation*}
Summing the finitely many terms proves the claim.

Extend~$\chi w_x$ periodically from~$[-2,2)^4$ with period~$4$ in each coordinate.
Integration by parts six times in a coordinate with largest~$|k_i|$ for~$k\ne0$ gives
\begin{equation*}
 w_x(u)=\sum_{k\in\Z^4}c_k(x)e(k\cdot u/4)\quad(u\in[0,1)^4),
 \qquad |c_k(x)|\lesssim s^{-1}(1+|k|)^{-6}.
\end{equation*}
The estimate also holds for~$k=0$ by integration of the absolute value.
Since the coefficient bound is summable, we may substitute the expansion term by term
in~\eqref{eq:Dkernel}.

For~$k\in\Z^4$ take~$\theta_k(y)=e(k\cdot(y-y_0)/(4q))$.
By~\eqref{eq:finiteV}, for~$x\in E'$,
\begin{equation*}
 \mathcal D_{R,q,n_x}(f\ind_I)(x)
 =\frac{c_{R,n_x}q^3}{R^4\rho(n_x)}
       \sum_{k\in\Z^4}c_k(x)\mathcal V_q f_{I,\theta_k}(\bar x,\bar n_x).
\end{equation*}
The estimate for~$c_k(x)$ is uniform in~$x$, and hence
\[
 \sum_{k\in\Z^4}\sup_{x\in E'}|c_k(x)|
 \lesssim \frac Rq\sum_{k\in\Z^4}(1+|k|)^{-6}\lesssim \frac Rq.
\]
Since~$c_{R,n_x}/\rho(n_x)\lesssim1$, the triangle inequality in~$\ell^2(E')$
and~\eqref{eq:finiteinput} give
\begin{equation*}
 \left(\sum_{x\in E'}|\mathcal D_{R,q,n_x}(f\ind_I)(x)|^2\right)^{1/2}
 \lesssim \frac{q^3}{R^4}\frac Rq K.
\end{equation*}
Sum over~$I$ by the triangle inequality and then sum the squares over the disjoint sets~$E'$.
Each family of blocks has cardinality~$O((R/q)^4)$, so the two summations contribute factors of at
most~$C(R/q)^4$ and~$C(R/q)^2$, respectively.
Since
\begin{equation*}
 \frac{q^3}{R^4}\frac Rq\left(\frac Rq\right)^4\left(\frac Rq\right)^2
 =\frac1q\left(\frac Rq\right)^3,
\end{equation*}
this proves~\eqref{eq:transfer}.
\end{proof}

\subsection{The removal criterion}\label{sec:directions}

Let~$q=pL\in\mathcal Q_R'$ with~$p$ an odd prime and~$(p,L)=1$.
By~\eqref{eq:vcrt} we may first apply~$\mathcal V_L$ and then restrict~$\mathcal V_p$ to a set of
centres modulo~$p$.
For this purpose we group the centres in each box~$B_{R,j}$ by the joint residues
\begin{equation*}
 (x\bmod L,\ n_x\bmod L).
\end{equation*}
If~$x$ and~$z$ are distinct members of such a group, then~$z=x+Lu$ for some nonzero integer
vector~$u$, and~$L$ divides~$n_z-n_x$.
We take~$L$ large enough that~$|u|_\infty<R/L$ forces~$u$ to be short.
At the time we remove a centre from a box we will choose a single hyperplane through it.
For all but a set of denominators of small reciprocal sum, this hyperplane will contain all the
remaining centres with the same joint residues.

Recall~$J=J_R=1+\log_2R$ and~$H=H_R=J^2\exp(J^{3/4})$.
In the rest of the paper~$L$ will denote a positive integer step or modulus, except where explicitly
specified.
Let~$B=B_{R,j}$ and suppose that~$X\subseteq B$ is given, with~$n_x\in\mathcal N_R$ for
each~$x\in X$.
For~$Y\subseteq X$,~$x\in Y$ and~$u\in\Z^4\setminus\{0\}$, put
\begin{align}
 \mathcal L_Y(x,u)&=\{L\in\N:R/H<L\le R,\ x+Lu\in Y,\
                         L\mid(n_{x+Lu}-n_x)\},\label{eq:steps}\\
 \mathcal U_Y(x)&=\{u\in\Z^4:0<|u|_\infty\le H,\
                         |\mathcal L_Y(x,u)|\ge R/H^{12}\}.\label{eq:dirs}
\end{align}
The direction~$u$ need not be primitive and the step~$L$ need not be prime.
We allow~$x$ to be removed from~$Y$ if~$\mathcal U_Y(x)$ fails to span~$\R^4$.
In that case there is an integral normal vector perpendicular to every direction occurring with at
least~$R/H^{12}$ steps.
The other directions together account for very few steps.

As centres are removed, the set of available directions shrinks, and the hyperplane may change at
every step.
To obtain a bound independent of the number of steps, we estimate the entire sequence of removed
centres at once.

\begin{lemma}\label{lem:directions}
For each~$R\in\D$ with~$R\ge4$ and each~$j\in\Z^4$, let~$x_1,\ldots,x_M$ be distinct centres
in~$B_{R,j}$ with~$n_{x_i}\in\mathcal N_R$.
The length~$M=M(R,j)$ may be zero, and a centre occurring at different scales may have different
squared radii there.
Put~$Y_i=\{x_i,\ldots,x_M\}$ and suppose that
\begin{equation}\label{eq:peel}
 \operatorname{span}_{\R}\mathcal U_{Y_i}(x_i)\ne\R^4\qquad(1\le i\le M).
\end{equation}
Let~$E_R$ be the union of these sequences of centres over the boxes at scale~$R$.
Then for every~$f\in\ell^2(\Z^4)$,
\begin{equation}\label{eq:directionbound}
 \sum_{\substack{R\in\D\\R\ge4}}\sum_{x\in E_R}
              |T_{R,n_x} f(x)|^2\lesssim\|f\|_2^2.
\end{equation}
\end{lemma}

The actual set~$Y$ present at the time of removing~$x_i$ may be larger than~$Y_i$.
Indeed we will sometimes take out a whole subset to be treated by a different argument.
Since~$Y_i\subseteq Y$ implies~$\mathcal U_{Y_i}(x_i)\subseteq\mathcal U_Y(x_i)$ by~\eqref{eq:steps}
and~\eqref{eq:dirs}, failure to span in~$Y$ suffices for~\eqref{eq:peel}.

\subsection{Restriction to a hyperplane}

Let~$p$ be an odd prime.
Use the dot product~$u\cdot v=\sum_{i=1}^4 u_iv_i$ over~$\Z_p$.
Suppose~$w\in\Z_p^4$ satisfies~$Q(w)\ne0$ and~$b\in\Z_p$.
For every subset~$E\subseteq\{x:w\cdot x=b\}$ and every map~$r:E\to\Z_p$ we have
\begin{equation}\label{eq:planeff}
 \sum_{x\in E}|\mathcal V_p F(x,r(x))|^2
 \le\frac{2}p\|F\|_2^2\qquad(F\in\ell^2(\Z_p^4)).
\end{equation}
We prove~\eqref{eq:planeff} by duality.
In the direction normal to the hyperplane, each value of~$s\mapsto Q(w)s^2$ occurs at most twice.
This lets us apply character orthogonality even when the values~$r(x)$ vary with~$x$ or vanish.

Translate the variables~$y$ and~$x$ in~\eqref{eq:finiteV} by~$-bw/Q(w)$ so that~$b=0$.
Put~$W=w^\perp$.
Since~$Q(w)\ne0$, we have~$\Z_p^4=W\oplus\Z_p w$.
The dot product on~$W$ is nondegenerate, because an element of~$W$ perpendicular to~$W$ is also
perpendicular to~$w$ and hence to all of~$\Z_p^4$.

Let~$T:\ell^2(\Z_p^4)\to\ell^2(E)$ be given by~$TF(x)=\mathcal V_p F(x,r(x))$.
For~$g:E\to\C$, the value of~$T^*g$ at~$y=y'+s w$ with~$y'\in W$ and~$s\in\Z_p$ is
\begin{equation*}
 p^{-3}\stsum_{a\in\Z_p}e_p(-a Q(w)s^2)
 \sum_{x\in E}g(x)e_p\big(a(r(x)-Q(x-y'))\big).
\end{equation*}
To sum the squared modulus over~$s$, observe that for any complex numbers~$(b_a)_{a\in\Z_p^\times}$,
\begin{equation*}
 \sum_{s\in\Z_p}\left|\stsum_{a\in\Z_p}e_p(-aQ(w)s^2)b_a\right|^2
 \le2\sum_{t\in\Z_p}\left|\stsum_{a\in\Z_p}e_p(-at)b_a\right|^2
 =2p\stsum_{a\in\Z_p}|b_a|^2.
\end{equation*}
Here each~$t$ has at most two preimages under~$s\mapsto Q(w)s^2$.
Expanding~$Q(x-y')$ and dropping a scalar phase in~$y'$, we find that $\|T^*g\|_2^2$ is at most
\begin{equation*}
 2p^{-5}\stsum_{a\in\Z_p}\sum_{y'\in W}
 \left|\sum_{x\in E} g(x)e_p\big(a(r(x)-Q(x))+2a x\cdot y'\big)\right|^2.
\end{equation*}
For~$a\ne0$ the characters~$y'\mapsto e_p(2a x\cdot y')$ of~$W$ are distinct as~$x$ ranges over~$E$.
Orthogonality makes the sum over~$y'$ equal to~$p^3\sum_{x\in E}|g(x)|^2$.
We obtain the upper bound~$2p^{-5}(p-1)p^3\|g\|_2^2\le2p^{-1}\|g\|_2^2$.
By duality this proves~\eqref{eq:planeff}.

Now let~$q=pL$,~$(p,L)=1$,~$E\subseteq\Z_q^4$ and~$r:E\to\Z_q$.
Suppose that for each~$(a,t)\in\Z_L^4\times\Z_L$, the points
\begin{equation*}
 \{x\bmod p:x\in E,\ (x,r(x))\equiv(a,t)\pmod L\}
\end{equation*}
lie in a hyperplane~$w\cdot x=b$ modulo~$p$ with~$Q(w)\ne0$.
Both~$w$ and~$b$ may depend on~$(a,t)$.
We claim that for~$F\in\ell^2(\Z_q^4)$,
\begin{equation}\label{eq:planecrt}
 \left(\sum_{x\in E}|\mathcal V_q F(x,r(x))|^2\right)^{1/2}
 \le4\sqrt{2/p}\,\|F\|_2.
\end{equation}
In~\eqref{eq:vcrt} first apply~$\mathcal V_L$ in the variable~$y_L\in\Z_L^4$.
For~$y_p\in\Z_p^4$ denote the resulting function by~$G(y_p,a,t)=\mathcal V_L(F(y_p,\cdot))(a,t)$.
By~\eqref{eq:finiteVnorm},
\begin{equation*}
 \sum_{a,t}\|G(\cdot,a,t)\|_2^2\le16\|F\|_2^2.
\end{equation*}
At fixed~$(a,t)$ the selected centres agree modulo~$L$ and are distinct modulo~$q$, so their spatial
coordinates modulo~$p$ are distinct.
Consequently~$r(x)\bmod p$ defines a function of those coordinates within the group.
Using~\eqref{eq:vcrt} to evaluate each group separately, we obtain
\begin{align*}
 \sum_{x\in E}|\mathcal V_q F(x,r(x))|^2
 &=\sum_{a,t}\ \sum_{\substack{x\in E\\(x,r(x))\equiv(a,t)\bmod L}}
 |\mathcal V_p(G(\cdot,a,t))(x\bmod p,r(x)\bmod p)|^2\\
 &\le\frac2p\sum_{a,t}\|G(\cdot,a,t)\|_2^2
 \le\frac{32}{p}\|F\|_2^2.
\end{align*}
Here~\eqref{eq:planeff} applies within each group, so the hyperplanes may vary
with~$(a,t)$. Taking square roots gives~\eqref{eq:planecrt}.

\subsection{An elementary sieve}

We want~$p$ large enough for the factor~$p^{-1/2}$ in~\eqref{eq:planecrt} to absorb the loss
in~\eqref{eq:transfer}, yet small enough that~$L=q/p>R/H$.
For~$q\in\N$ define
\begin{equation}\label{eq:primeset}
 \mathcal P_R(q)=\{p\text{ prime}: J^{32}<p\le\exp(J^{3/4}),\ p\mid q,\ p^2\nmid q\}.
\end{equation}
We shall prove
\begin{equation}\label{eq:exceptionalmass}
 \sum_{\substack{q\in\mathcal Q_R'\\\mathcal P_R(q)=\varnothing}}\frac1q
 \lesssim J^{-3/4}(1+\log J)^4.
\end{equation}
It is the square of this bound that must be summable over~$R\in\D$.

We may assume~$R$ sufficiently large.
Abbreviate~$P=J^{32}$ and~$Z=\exp(J^{3/4})$ and let~$p$ always range over primes in the following
sums and products.
First count the exceptional integers~$q\le U$ for a real number~$Q_R\le U\le2R$.
At most~$U\sum_{p>P}p^{-2}\lesssim U/P$ such integers are divisible by~$p^2$ for some~$p>P$.
Every remaining~$q$ with~$\mathcal P_R(q)=\varnothing$ has no prime factor in~$(P,Z]$.

To estimate the density of these integers, let~$z\ge2$ and~$\sigma=1+1/\log z$.
Expanding the finite Euler product gives
\begin{equation*}
 \exp\Big(\sum_{p\le z}p^{-\sigma}\Big)
 \le\prod_{p\le z}(1-p^{-\sigma})^{-1}
 \le\sum_{n\ge1}n^{-\sigma}\le1+\log z.
\end{equation*}
Since~$p^{1/\log z}\le e$ for~$p\le z$, it follows that~$\sum_{p\le z}1/p\le e\log(1+\log z)$.
Using~$-\log(1-u)\le u+2u^2$ for~$0\le u\le1/2$, we get
\begin{equation*}
 \prod_{p\le P}(1-1/p)^{-1}
 \lesssim \exp\Big(\sum_{p\le P}1/p\Big)\le(1+\log P)^e.
\end{equation*}
On the other hand~$\prod_{p\le Z}(1-1/p)^{-1}\ge\sum_{n\le Z}1/n\ge\log Z$.
Taking the ratio, we obtain
\begin{equation}\label{eq:eulermass}
 \prod_{P<p\le Z}(1-1/p)\lesssim
 \frac{(1+\log P)^3}{\log Z}\lesssim J^{-3/4}(1+\log J)^3.
\end{equation}

To pass from this product to a count with a controlled error, let~$k$ be the least even integer at
least~$100\log J$ and~$\mathcal A=\{p:P<p\le Z\}$.
If~$l$ primes from~$\mathcal A$ divide~$q$, then
\begin{equation*}
 \ind_{\{l=0\}}\le \sum_{i=0}^k(-1)^i\binom li.
\end{equation*}
For~$l>0$ the sum on the right is~$\binom{l-1}k\ge0$, with the usual convention for a lower index
larger than the upper one.
Sum over positive integers~$q\le U$.
For each subset~$\mathcal S\subseteq\mathcal A$ with~$|\mathcal S|\le k$, the number of multiples
of~$\prod_{p\in\mathcal S}p$ is~$U\prod_{p\in\mathcal S}p^{-1}+O(1)$.
Thus the count of integers with no prime factor in~$\mathcal A$ is bounded above by
\begin{equation*}
 U\sum_{i=0}^k(-1)^i
 \sum_{\substack{\mathcal S\subseteq\mathcal A\\|\mathcal S|=i}}
 \prod_{p\in\mathcal S}p^{-1}
 +O((k+1) Z^k).
\end{equation*}
The terms of degree greater than~$k$ in the expansion of the product in~\eqref{eq:eulermass} have
total absolute value at most
\begin{equation*}
 \sum_{i>k}\frac1{i!}\Big(\sum_{p\le Z}p^{-1}\Big)^i
 \le\sum_{i>k}\left(\frac{3e\log J}{i}\right)^i\lesssim J^{-2}.
\end{equation*}
Indeed~$e\log(1+J^{3/4})\le3\log J$ for large~$J$, and~$i!\ge(i/e)^i$ by integration of~$\log v$
from~$1$ to~$i$.
The last series is dominated by a geometric series with ratio~$3e/100$ starting at~$i>100\log J$.
Also
\begin{equation*}
 \log((k+1)Z^k)=O(J^{3/4}\log J)=o(\log R).
\end{equation*}
Hence~$(k+1)Z^k\le U J^{-2}$ for large~$R$, uniformly in~$U\ge Q_R$.
Including the integers divisible by a large prime square, we have counted at
most~$CU J^{-3/4}(1+\log J)^3$ exceptional integers up to~$U$.
Finally take~$U=2R,R,R/2,\ldots$ as long as~$U>Q_R$ and use~$1/q\le2/U$ on~$U/2<q\le U$.
At most~$O(1+\log J)$ intervals are required.
This proves~\eqref{eq:exceptionalmass}.

\subsection{The first centre in a congruence class}

\begin{proof}[Proof of Lemma~\ref{lem:directions}]
Fix a dyadic~$R\ge4$.
We split the denominators in~$T_{R,n_x}$ into three sets: those excluded at every centre, those
excluded by a condition at~$x$, and those retained at~$x$.
For the first two sets we use~\eqref{eq:Done}.
For the third, the first retained centre in each congruence class determines the hyperplane
in~\eqref{eq:planecrt}.
We shall obtain a bound for the squared~$\ell^2(E_R)$ norm that is summable over~$R$.

To estimate a set of denominators that can depend on~$x$, fix a real number~$w\ge0$.
For each~$x\in E_R$ take an arbitrary set~$\mathcal A_x\subseteq\mathcal Q_R'$
with~$\sum_{q\in\mathcal A_x}1/q\le w$.
At each~$x$ use Cauchy--Schwarz with factors~$q^{-1/2}$ and~$q^{1/2}$.
Summing over~$x$, enlarging the range of~$q$ and applying~\eqref{eq:Done}, we obtain
\begin{align}
 \sum_{x\in E_R}\left|\sum_{q\in\mathcal A_x}\mathcal D_{R,q,n_x}f(x)\right|^2
 &\le w\sum_{q\in\mathcal Q_R'}q\Big\|\max_{n\in\mathcal N_R}
                           |\mathcal D_{R,q,n}f|\Big\|_2^2\notag\\
 &\lesssim w(1+\log J)\|f\|_2^2.\label{eq:smallweight}
\end{align}
We used~$\sum_{Q_R<q\le2R}1/q\lesssim1+\log J$.
When~$\mathcal A_x$ is independent of~$x$, we can instead take the triangle inequality
in~$\ell^2(E_R)$ before summing in~$q$.
Indeed, for a common set~$\mathcal A$ the bound in~\eqref{eq:Done} gives
\begin{equation*}
 \left\|\sum_{q\in\mathcal A}\mathcal D_{R,q,n_x} f(x)\right\|_{\ell^2_x(E_R)}
 \le \sum_{q\in\mathcal A}\Big\|\max_{n\in\mathcal N_R}|\mathcal D_{R,q,n}f|\Big\|_2
 \lesssim w\|f\|_2.
\end{equation*}
The resulting factor~$w^2$ in the squared norm is needed for the exceptional
denominators in~\eqref{eq:exceptionalmass}.

We first exclude all~$q\in\mathcal Q_R'$ with~$\mathcal P_R(q)=\varnothing$.
This set is independent of~$x$, so by~\eqref{eq:exceptionalmass} the sum of the~$\ell^2(E_R)$ norms
of~$x\mapsto\mathcal D_{R,q,n_x}f(x)$ over these~$q$ is at most
\begin{equation*}
 C J^{-3/4}(1+\log J)^4\|f\|_2.
\end{equation*}
For each remaining~$q$ fix a prime~$p=p(q)\in\mathcal P_R(q)$ and write~$L=q/p$.
By~\eqref{eq:primeset},~$(p,L)=1$ and~$L>R/(J^2\exp(J^{3/4}))=R/H$.

We next specify the exclusions at~$x=x_i$ in each box.
Condition~\eqref{eq:peel} gives a nonzero integral vector~$w_x$ with
\begin{equation*}
 |w_x|\le C H^3,\qquad w_x\cdot u=0\quad(u\in\mathcal U_{Y_i}(x)).
\end{equation*}
Indeed, choose a maximal independent subset of~$\mathcal U_{Y_i}(x)$ and complete it, if necessary,
to three independent vectors using coordinate unit vectors.
The four signed maximal minors of the matrix with these rows give the required vector.
In particular~$1\le Q(w_x)\lesssim H^6$.

At~$x$ discard~$q$ if~$p(q)$ divides~$Q(w_x)$.
The positive integer~$Q(w_x)$ has at most~$C J$ distinct prime divisors, since its logarithm
is~$O(J)$.
All primes~$p(q)$ are larger than~$J^{32}$, so the total weight discarded in this way satisfies
\begin{equation*}
 \sum_{q:\,p(q)\mid Q(w_x)}1/q
 \le \sum_{\substack{p\text{ prime},\ p\mid Q(w_x)\\p>J^{32}}}
 \frac1p\sum_{l\le2R/p}\frac1l\lesssim J^{-30}.
\end{equation*}

Also discard~$q$ at~$x=x_i$ if there is a~$z\in Y_i$ such that
\begin{equation}\label{eq:outside}
 z\equiv x\pmod L,\qquad n_z\equiv n_x\pmod L,\qquad
 w_x\cdot(z-x)\ne0.
\end{equation}
The last condition is over the integers.
Such a~$z$ differs from~$x$ and is in the same box.
Hence~$L\le R$ and~$u=(z-x)/L$ is an integer vector with~$0<|u|_\infty\le H$.
By construction~$L\in\mathcal L_{Y_i}(x,u)$, whereas~$w_x\cdot u\ne0$
implies~$u\notin\mathcal U_{Y_i}(x)$.
There are~$O(H^4)$ choices for~$u$, and each accounts for fewer than~$R/H^{12}$ steps.
Each step~$L$ is associated with at most~$\exp(J^{3/4})$ denominators~$q=pL$.
Since~$1/q<J^2/R$, their combined weight is at most
\begin{equation*}
 C\frac{J^2}R H^4\frac R{H^{12}}\exp(J^{3/4})=C H^{-7}.
\end{equation*}
Take~$\mathcal A_x$ to be the union of the two sets just excluded at~$x$.
By~\eqref{eq:smallweight} the squared norm of their contribution is bounded by
\begin{equation*}
 C(J^{-30}+H^{-7})(1+\log J)\|f\|_2^2.
\end{equation*}

It remains to estimate the retained denominators.
Fix~$q=pL$ with~$p=p(q)$ and let~$E_R(q)$ be the set of centres at which~$q$ was retained.
In each box group the elements of~$E_R(q)$ by~$(x\bmod L,n_x\bmod L)$.
In a nonempty group take~$x=x_i$ with the smallest index.
Every~$z$ of the group then belongs to~$Y_i$ and satisfies the first two conditions
of~\eqref{eq:outside}.
Since~$q$ was retained at~$x$, we must have
\begin{equation*}
 w_x\cdot z=w_x\cdot x,\qquad p\nmid Q(w_x).
\end{equation*}
Thus a single normal vector works for every member of the group, although the removal test used a
different remainder at each point.

Fix~$B=B_{R,j}$.
By the support property
in~\eqref{eq:Dkernel},~$\mathcal D_{R,q,n_x}(f\ind_{B^*})(x)=\mathcal D_{R,q,n_x}f(x)$
for~$x\in E_R(q)\cap B$.
Apply Lemma~\ref{lem:transfer} to~$E_R(q)\cap B$ and~$f\ind_{B^*}$.
The hyperplane condition just obtained persists on restriction to any centre block.
Since~$\|f_{I,\theta}\|_2\le\|f\ind_{B^*}\|_2$, we can take~$K=4\sqrt{2/p}\,\|f\ind_{B^*}\|_2$
in~\eqref{eq:finiteinput} by~\eqref{eq:planecrt}.
Use~\eqref{eq:transfer} and sum the squared bounds over the boxes.
The overlap estimate~\eqref{eq:overlap} applied to~$|f|$ gives
\begin{equation*}
 \left(\sum_{x\in E_R(q)}|\mathcal D_{R,q,n_x}f(x)|^2\right)^{1/2}
 \lesssim \frac{1}{q\sqrt p}\left(\frac Rq\right)^3\|f\|_2.
\end{equation*}
For each~$q$ extend~$x\mapsto\mathcal D_{R,q,n_x}f(x)$ from~$E_R(q)$ by zero
on~$E_R\setminus E_R(q)$.
The triangle inequality in~$\ell^2(E_R)$, with~$p(q)>J^{32}$, now bounds the norm of the sum by
\begin{equation*}
 C J^{-16} \sum_{q>Q_R}\frac{R^3}{q^4}\|f\|_2
 \lesssim J^{-16}(R/Q_R)^3\|f\|_2=J^{-10}\|f\|_2.
\end{equation*}

Combining all three estimates and using~$\kappa_R\lesssim1$, we arrive at
\begin{align*}
 \sum_{x\in E_R}|T_{R,n_x}f(x)|^2
 &\lesssim \big(J^{-3/2}(1+\log J)^8\\
 &\hspace{15mm}+(J^{-30}+H^{-7})(1+\log J)+J^{-20}\big)\|f\|_2^2.
\end{align*}
The right side is summable over dyadic~$R$ since~$J=1+\log_2 R$ and~$H\ge J^2$.
This proves~\eqref{eq:directionbound}.
\end{proof}

\section{Recovering a quadratic polynomial from congruences}\label{sec:interpolation}

Suppose at least one centre remains and the criterion in~\S\ref{sec:directions}
allows no further removals. At each remaining centre we have four
independent directions and many congruences in each direction.
We first recover polynomials on individual lines. On a large subset we then
interpolate in four common directions, obtaining degree at most two in each
new coordinate. Comparing two grids, one with widely spaced nodes and one in
a small box, gives the same bound for the total degree.

\subsection{Congruences on a line}\label{sec:integercurves}

To see what a single direction tells us, write two centres in the same box as~$x_0+iu$ and~$x_0+ju$,
where~$x_0\in\Z^4$,~$i,j\in\Z$ and~$u\in\Z^4\setminus\{0\}$.
Denote their squared radii by~$n_i,n_j$.
The relation in~\eqref{eq:steps} becomes
\begin{equation*}
 R/H<j-i\le R,\qquad j-i\mid n_j-n_i.
\end{equation*}
For the values of any polynomial with integer coefficients the divisibility holds automatically.
We need a converse for a set on which only a fraction of these relations is known.

Let~$I\subseteq\Z$ and suppose~$n_i=P(i)$ for every~$i\in I$, where~$P(T)=aT^2+bT+c$
with~$a,b,c\in\Q$.
For fixed~$i\in I$ the slope
\begin{equation*}
 \frac{n_j-n_i}{j-i}=a(i+j)+b\qquad(j\in I,\ j>i)
\end{equation*}
is affine in~$j$.
Thus the slopes to three right neighbours satisfy a linear relation.
We will choose three nearby right neighbours and use integrality to bound the number of left points
at which that relation fails.

\Needspace{14\baselineskip}
\begin{prop}\label{prop:chain}
There is an absolute constant~$C$ with the following property.
Let~$R\ge2$ be an integer and let~$H\ge1+\log_2R$ be real.
Suppose~$I\subseteq[0,R]\cap\Z$ and~$i\mapsto n_i$ is a map from~$I$ to~$\Z$ with~$|n_i|\le4R^2$.
Put
\begin{equation}\label{eq:chainneighbors}
 \begin{aligned}
  \mathcal A(i)&=\{j\in I:j-i>R/H,\ j-i\mid n_j-n_i\},\\
  I_*&=\{i\in I:|\mathcal A(i)|\ge R/H^{12}\}.
 \end{aligned}
\end{equation}
There exists a family~$\mathcal P\subseteq\Q[T]$ of at most~$H^C$ polynomials of degree at most two
for which
\begin{equation}\label{eq:chain}
 \#\{i\in I_*:P(i)\ne n_i\text{ for all }P\in\mathcal P\}\le R^{3/4}H^C.
\end{equation}
\end{prop}

\begin{proof}
To prove~\eqref{eq:chain}, it suffices to cover a fraction~$H^{-O(1)}$ of the remaining indices
whenever their number exceeds a suitable multiple of~$R^{3/4}$ depending on~$H$.
More precisely, we will find absolute positive integers~$c_1,c_2$ such that for every
nonempty~$S\subseteq I_*$ there is a polynomial~$P\in\Q[T]$ of degree at most two satisfying
\begin{equation}\label{eq:onegraph}
 |S|\le H^{c_1}\#\{i\in S:P(i)=n_i\}+H^{c_2}R^{3/4}.
\end{equation}
We shall iterate~\eqref{eq:onegraph}, always taking the right neighbours~$\mathcal A(i)$ in the
original set~$I$.
Throughout the proof, $U\ll_H V$ means~$U\le H^c V$ for some absolute constant~$c$, which may
increase from line to line.

Fix a nonempty set~$S\subseteq I_*$ and put~$N=\lceil R/H^{12}\rceil$.
We first find three common right neighbours for many indices in~$S$.
If~$N<8$, then~$R<8H^{12}$, so~$|S|\le R+1\ll_H R^{3/4}$ gives~\eqref{eq:onegraph} with any~$P$.
Suppose~$N\ge8$.
Partition the integers from~$0$ to~$R$ into consecutive blocks of length
\begin{equation*}
 L_0=\left\lceil\frac{16(R+1)}{N}\right\rceil\ll_H 1,
\end{equation*}
with the last block possibly shorter.
There are at most~$N/16+1$ blocks.
For each~$i\in S$, those containing at most two members of~$\mathcal A(i)$ account for at
most~$2(N/16+1)\le N/2$ of its neighbours.
Each of the remaining neighbours belongs to a triple of distinct neighbours in one block.
Since each triple contains only three points, there are at least~$N/6$ such triples for~$i$.

The number of possible increasing triples is at most~$(R+1)L_0^2$, by choosing the smallest entry
and two positive offsets.
Counting pairs consisting of a left point and a triple of its neighbours, we find integers~$a,u,v$
with~$0<u<v<L_0$ for which the set
\begin{equation*}
 X=\{i\in S:a,a+u,a+v\in\mathcal A(i)\}
\end{equation*}
has size at least~$N|S|/(6(R+1)L_0^2)$. In particular~$|S|\ll_H|X|$.

Write~$\mathcal S=\{a-i:i\in X\}$ and~$m_s=n_{a-s}$ for~$s\in\mathcal S$.
The three gaps~$s,s+u,s+v$ all belong to~$(R/H,R]$.
The divisibilities defining~$\mathcal A(a-s)$ imply that each of the three slopes is integral.
Their failure to be affine in the right endpoint is measured by the integer
\begin{equation}\label{eq:slopes}
 K_s=(v-u)\frac{n_a-m_s}{s}
          -v\frac{n_{a+u}-m_s}{s+u}
          +u\frac{n_{a+v}-m_s}{s+v}.
\end{equation}
Put
\begin{equation*}
 A_0=(v-u)n_a,\qquad A_1=-v n_{a+u},\qquad
 A_2=u n_{a+v},\qquad D=uv(v-u).
\end{equation*}
Since~$(v-u)(s+u)(s+v)-vs(s+v)+us(s+u)=D$, we have
\begin{equation}\label{eq:slopesexpand}
 K_s=\frac{A_0}{s}+\frac{A_1}{s+u}+\frac{A_2}{s+v}
                       -\frac{D m_s}{s(s+u)(s+v)}.
\end{equation}
In particular, $K_s=0$ implies~$m_s=P(a-s)$ for the single polynomial~$P$ defined by
\begin{equation*}
 D P(a-s)=A_0(s+u)(s+v)+A_1s(s+v)+A_2s(s+u).
\end{equation*}
Here~$D\ne0$, so~$P$ has rational coefficients and degree at most two.
Since~$|\mathcal S|=|X|$ and~$|S|\ll_H|X|$, to prove~\eqref{eq:onegraph} it suffices to show that
\begin{equation}\label{eq:badslopes}
 \#\{s\in\mathcal S:K_s\ne0\}\ll_H R^{3/4}.
\end{equation}

The inequalities~$0<u<v<L_0$ allow us to approximate~$K_s s^2$ by an affine function of~$s$.
Multiply~\eqref{eq:slopesexpand} by~$s^2$ and use~$s^2/(s+w)=s-w+w^2/(s+w)$ for~$w=u,v$.
With~$A=A_0+A_1+A_2$ and~$B=-uA_1-vA_2$, this gives
\begin{align}
 K_s s^2&=As+B+E_s,\label{eq:thin}\\
 E_s&=\frac{u^2A_1}{s+u}+\frac{v^2 A_2}{s+v}
                  -\frac{D m_s s}{(s+u)(s+v)}.\notag
\end{align}
The bounds~$u,v\ll_H1$, $|n_i|\le4R^2$ and the lower bounds for the gaps give
\begin{equation}\label{eq:thinbounds}
 |A|+|B|\ll_H R^2,\qquad |E_s|\ll_H R .
\end{equation}
We use~\eqref{eq:thin} in two ways, according as the nonzero integer~$K_s$ occurs more than once or
only once.

\emph{Repeated values.}
Suppose~$K_s=K_t=k\ne0$ with~$s\ne t$.
Eliminate~$A$ from the two equations in~\eqref{eq:thin} to obtain
\begin{equation*}
 (t-s)(kst+B)=sE_t-tE_s .
\end{equation*}
By~\eqref{eq:thinbounds} and~$|t-s|\ge1$ we have
\[
 |k|st\le |B|+\frac{s|E_t|+t|E_s|}{|t-s|}\ll_H R^2.
\]
Thus~$|k|\ll_H1$ by~$st\ge R^2/H^2$.

For a fixed such~$k$ take any three distinct members~$r,s,t$ of its level set.
Multiply~\eqref{eq:thin} at~$r,s,t$ by~$s-t,t-r,r-s$, respectively, and add.
These weights annihilate the constant and linear terms. Factoring the sum
of the quadratic terms gives
\begin{equation*}
 k(r-s)(r-t)(s-t)=(s-t)E_r+(t-r)E_s+(r-s)E_t .
\end{equation*}
The absolute value of the right side is~$\ll_H R^2$.
Since~$|k|\ge1$, two of the three points are within~$H^c R^{2/3}$ of one another for some
absolute~$c$.
A maximal subset with pairwise distances greater than this bound therefore has at most two members.
The intervals of radius~$H^c R^{2/3}$ about them cover the level set, giving~$\ll_H R^{2/3}$
integers in it.
This bound still holds after summation over all repeated nonzero values~$k$.

\emph{Values occurring once.}
Let~$\mathcal T$ consist of the~$s\in\mathcal S$ for which~$K_s$ is nonzero and occurs only once.
Set~$L=\lceil R^{1/4}\rceil$.
At most~$1+R/L$ points of~$\mathcal T$ have no other point of~$\mathcal T$ within distance~$L$,
since these points are separated by more than~$L$.
For every remaining~$s$ choose such a point~$t$ and record the two nonzero integers
\begin{equation*}
 \delta=t-s,\qquad k=K_s-K_t .
\end{equation*}
We claim that~$|k|\ll_H L$ and that at most~$H^c L$ starting points give any one pair~$(\delta,k)$.

Indeed, multiply the equation for~$s$ in~\eqref{eq:thin} by~$t^2$ and the one for~$t$ by~$s^2$.
Subtraction gives
\begin{equation*}
 (kst-\delta A)st=E_s t^2-E_t s^2+B\delta(t+s).
\end{equation*}
Dividing by~$st$ gives
\begin{equation*}
 |kst-\delta A|\le |E_s|\,\frac ts+|E_t|\,\frac st+
       |B|\,|\delta|\left(\frac1s+\frac1t\right).
\end{equation*}
Since~$R/H<s,t\le R$, the first two terms are~$\ll_H R$ by~\eqref{eq:thinbounds}.
The last is~$\ll_H R^2 L/R$ since~$|\delta|\le L$. Substituting~$t=s+\delta$ yields
\begin{equation}\label{eq:pairslope}
 |ks(s+\delta)-\delta A|\ll_H LR .
\end{equation}
It follows that~$|k|st\le|\delta A|+H^c LR\ll_H LR^2$.
As~$st\ge R^2/H^2$, this proves~$|k|\ll_H L$.
If~$r$ is another starting point for the same pair, apply~\eqref{eq:pairslope} at~$s$ and~$r$ to get
\begin{equation*}
 |k|\,|s-r|\,|s+\delta+r|\ll_H LR .
\end{equation*}
Here~$s+\delta=t>R/H$ and~$r>0$.
Since~$k\ne0$, all such~$r$ lie within~$H^c L$ of~$s$.
This proves the second claim.

Both~$\delta$ and~$k$ are integers of modulus~$\ll_H L$, so there are~$\ll_H L^2$
pairs. Each pair accounts for~$\ll_H L$ starting points. Adding the isolated points
and recalling that~$L=\lceil R^{1/4}\rceil$ balances~$R/L$ and~$L^3$, we obtain
\begin{equation*}
 |\mathcal T|\ll_H 1+R/L+L^3\ll_H R^{3/4}.
\end{equation*}
Combining this with the repeated values proves~\eqref{eq:badslopes} and hence~\eqref{eq:onegraph}.

We now iterate~\eqref{eq:onegraph} to prove~\eqref{eq:chain}.
Set~$S_0=I_*$.
For each~$j\ge0$ with~$S_j\ne\varnothing$, choose~$P_j$ as in~\eqref{eq:onegraph} for~$S=S_j$ and
set
\[
 S_{j+1}=\{i\in S_j:P_j(i)\ne n_i\}.
\]
With~$\beta=H^{-c_1}$ and~$E_0=H^{c_2}R^{3/4}$, we have
\begin{equation*}
 |S_{j+1}|-E_0\le(1-\beta)(|S_j|-E_0).
\end{equation*}
If we have not stopped earlier with~$S_j=\varnothing$, then for~$m=\lceil\beta^{-1}\log(R+1)\rceil$
we have
\[
 |S_m|-E_0\le(1-\beta)^m(|S_0|-E_0)\le e^{-\beta m}(R+1)\le1.
\]
The number of steps is~$\ll_H1$ since~$\log(R+1)\le H$.
Increasing the absolute exponent~$C$ to cover both bounds proves~\eqref{eq:chain}.
\end{proof}

\subsection{Four common directions}

Proposition~\ref{prop:chain} gives a family of polynomials on each progression, and the family can
vary even between parallel progressions.
We use four independent directions to find a large set on which the chosen squared radii agree with
one polynomial.
Interpolation first gives degree at most two in each variable.
To bound the total degree, we compare two interpolation formulas for the same polynomial, one on a
widely spaced grid and one on a grid in a small box.

Let~$R\in\D$ and let~$H$ be as in~\eqref{eq:HR}.
Fix~$j\in\Z^4$,~$B=B_{R,j}$ and~$b=Rj$.
The polynomial we recover is to be evaluated in coordinates relative to~$b$.

\begin{prop}\label{prop:interpolate}
There is an absolute constant~$C$ such that the following holds for all sufficiently large~$R$.
Suppose~$\varnothing\ne X\subseteq B$ with~$n_x\in\mathcal N_R$ for~$x\in X$.
If
\begin{equation}\label{eq:fullspan}
 \operatorname{span}_{\R}\mathcal U_X(x)=\R^4\qquad(x\in X),
\end{equation}
then there exist a subset~$E\subseteq X$ and a polynomial~$P:\R^4\to\R$ with rational coefficients
such that
\begin{equation}\label{eq:interpolate}
 |E|\ge R^4 H^{-C},\qquad n_x=P(x-b)\quad(x\in E).
\end{equation}
One can take~$P(v)=v^{\mathsf T}A v+\ell\cdot v+c$ with~$A\in\Q^{4\times4}$ symmetric,~$\ell\in\Q^4$
and~$c\in\Q$.
There is an integer~$1\le d_0\le H^C$ such that~$d_0 A,d_0 \ell,d_0 c$ have integral entries, and
\begin{equation}\label{eq:gridheight}
 \max_{1\le k,h\le4}|A_{kh}|\le H^C,\qquad |\ell|_\infty\le R H^C,\qquad |c|\le R^2 H^C.
\end{equation}
\end{prop}

We first show that~\eqref{eq:fullspan} forces~$X$ to be large.
We then choose four common directions and, on a large subset of~$X$, a single polynomial for each
progression in these directions.
The interpolation argument will use grids with common nodes in the resulting coordinates.
All constants in~$H^{O(1)}$ in this section are absolute.

By~\eqref{eq:fullspan}, for every~$x\in X$ the set~$\mathcal U_X(x)$ contains a linearly independent
quadruple~$(u_1,\ldots,u_4)$.
Choose one such quadruple at each~$x$.
Since~$|u_i|_\infty\le H$, there are at most~$C H^{16}$ ordered quadruples.
Some quadruple therefore occurs on a set~$X'\subseteq X$ of size~$|X'|\gtrsim |X|H^{-16}$.
Fix this quadruple.
Let~$U$ be the integer matrix with columns~$u_i$.
Each line parallel to~$u_i$ through a point of~$X'$ contains at least~$R/H^{12}$ points of~$X$, by
the definition of~$\mathcal L_X(x,u_i)$ in~\eqref{eq:steps}.

For~$1\le i\le4$ let~$\pi_i:\R^4\to\R^3$ delete the~$i$th coordinate.
Each point of~$\pi_i(U^{-1}X')$ corresponds to one of these lines, and lines of the same direction
are disjoint.
The discrete Loomis--Whitney inequality gives
\begin{equation}\label{eq:lw}
 |X'|^3\le\prod_{i=1}^4|\pi_i(U^{-1}X')|
 \le (|X| H^{12}/R)^4.
\end{equation}
For the first inequality, take nonnegative finitely supported functions~$f_i:\R^3\to[0,\infty)$ and
use counting measure.
H\"older's inequality gives
\begin{equation*}
 \sum_{v\in\R^4}\prod_{i=1}^4 f_i(\pi_i v)
 \le \prod_{i=1}^4\left(\sum_{w\in\R^3} f_i(w)^3\right)^{1/3}.
\end{equation*}
Indeed, sum first in~$v_1$, leaving~$f_1(\pi_1 v)$ outside the sum, and apply H\"older with exponent
three to the remaining three factors.
Each is replaced by its~$\ell^3$ norm in~$v_1$.
Next sum in~$v_2$, leaving the new factor corresponding to~$f_2$ outside the sum, and repeat
through~$v_4$.
Every factor has then been summed in its three variables.
Taking~$f_i=\ind_{\pi_i(U^{-1}X')}$ proves the first inequality of~\eqref{eq:lw} after cubing.
The lower bound for~$|X'|$ gives
\begin{equation*}
 |X|^3 H^{-48}\lesssim |X'|^3\le |X|^4 H^{48}R^{-4}.
\end{equation*}
Since~$X\ne\varnothing$, we have obtained
\begin{equation}\label{eq:denseX}
 |X|\gtrsim R^4 H^{-96},\qquad |X'|\gtrsim R^4 H^{-112}.
\end{equation}

For each fixed~$u_i$, partition the lattice points of~$B$ into progressions by their cosets
modulo~$\Z u_i$.
Every progression takes the form
\begin{equation*}
 x_0+t u_i,\qquad t\in[0,T]\cap\Z,\qquad 0\le T\le R,
\end{equation*}
with~$x_0-u_i\notin B$.
This last condition puts~$x_0$ within distance~$H$ of a face of the box, so there are~$O(R^3H)$
progressions.
Using cosets here is necessary because~$u_i$ may be nonprimitive.
On each progression let~$I$ consist of the integers~$t$ for which~$x_0+t u_i\in X$, and
set~$n_t=n_{x_0+t u_i}$.
For~$x=x_0+t u_i\in X'$ we have
\begin{equation*}
 \mathcal A(t)=\{t+L:L\in\mathcal L_X(x,u_i)\}.
\end{equation*}
Indeed, both sides require~$x+Lu_i\in X$, $L>R/H$ and~$L\mid n_{x+Lu_i}-n_x$,
and~$t+L\le T\le R$ enforces the upper bound on~$L$. The right neighbours here
are taken in~$X$, even though we are testing only points of~$X'$.
Thus~$u_i\in\mathcal U_X(x)$ implies~$t\in I_*$ in~\eqref{eq:chainneighbors}.

Let~$C_8$ be the exponent in Proposition~\ref{prop:chain}. On each progression we
obtain at most~$H^{C_8}$ polynomials of degree at most two and at most
$R^{3/4}H^{C_8}$ exceptional indices in~$I_*$. The fraction of~$X'$ exceptional
in at least one of the four directions is, by~\eqref{eq:denseX}, at most
\begin{equation*}
 \frac{C R^3 H\,R^{3/4}H^{C_8}}{|X'|}
 \lesssim R^{-1/4}H^{C_8+113}=o(1),
\end{equation*}
since~$H=R^{o(1)}$.
Number the polynomials on each progression starting at one. At every nonexceptional
point choose one index in each direction giving the correct squared radius.
There are at most~$H^{4C_8}$ possible quadruples of indices. Some quadruple is therefore
fixed on a subset~$X''\subseteq X'$ of size at least~$|X'|/(2H^{4C_8})\ge R^4H^{-O(1)}$
for large~$R$.
This means that on each progression in each of the four directions, one univariate quadratic agrees
with all the values assigned to~$X''$.
The polynomial itself can still vary from one progression to another.

\subsection{Grids with common nodes}

We pass to coordinates in which a unit step in the~$i$th direction is a step by~$u_i$.
There are only~$H^{O(1)}$ cosets of~$U\Z^4$ in~$\Z^4$, since~$0<|\det U|\lesssim H^4$
and~$(\det U)\Z^4\subseteq U\Z^4$ by the adjugate identity.
Choose a coset containing at least~$R^4 H^{-O(1)}$ points of~$X''$, and a point~$x_*$ of~$X''$ in
this coset.
Define
\begin{equation}\label{eq:indexY}
 Y=\{t\in\Z^4:x_*+U t\in X''\},\qquad v(t)=n_{x_*+U t}\quad(t\in Y).
\end{equation}
The entries of~$U^{-1}$ are~$O(H^3)$ by the cofactor formula, so~$Y\subseteq I^4$ for a symmetric
interval~$I$ of~$M\le C R H^3$ consecutive integers.
We have~$\delta=|Y|/M^4\ge H^{-O(1)}$.
Along a coordinate line in~$Y$, the varying coordinate~$t_i$ differs by an integer translation from
the parameter of the corresponding progression in~$B$.
Thus~$v:Y\to\Z$ agrees with a quadratic on the intersection of~$Y$ with every coordinate line.

We need a lower bound for the number of Cartesian products contained in a set of given density.
Let~$S$ be any set of~$M\ge1$ elements and let~$Y_0\subseteq S^4$ have density~$\delta_0=|Y_0|/M^4$.
For a positive integer~$r$ choose an ordered list~$t_{i,1},\ldots,t_{i,r}\in S$ in each of the four
coordinates, initially allowing repetitions.
The number of choices for which
\begin{equation}\label{eq:grid}
 \prod_{i=1}^4\{t_{i,1},\ldots,t_{i,r}\}\subseteq Y_0
\end{equation}
is at least~$\delta_0^{r^4} M^{4r}$.
In fact, start with one uniform independent draw in each coordinate.
Replace the first coordinate by~$r$ independent draws.
Conditional on the other three coordinates, the probability of success for all~$r$ draws is
the~$r$th power of the original conditional probability.
Averaging and applying Jensen's inequality gives a lower bound~$\delta_0^r$.
Now repeat the second coordinate, conditioning on all the first-coordinate draws and on the third
and fourth coordinates.
The lower bound becomes~$\delta_0^{r^2}$.
Repeating in the remaining two coordinates gives~$\delta_0^{r^4}$.
There are at most~$4\binom r2 M^{4r-1}$ choices with a repetition: specify one
axis and a pair of equal entries on that axis, then choose the other~$4r-1$ entries.

Apply~\eqref{eq:grid} with~$Y_0=Y$ and~$r=4$.
Since~$M\ge |Y|^{1/4}\ge R H^{-O(1)}$ and~$\delta\ge H^{-O(1)}$, we have
$\delta^{256}M\to\infty$. Of the~$\delta^{256}M^{16}$ or more complete grids,
at most~$24M^{15}$ have repeated nodes on some axis. Group the remaining grids
by the first three nodes on each axis. There are at most~$M^{12}$ groups,
so we can fix these twelve nodes with at least
\begin{equation*}
 \frac{\delta^{256}M^{16}-24M^{15}}{M^{12}}
 \ge \tfrac12\delta^{256}M^4\ge R^4H^{-O(1)}
\end{equation*}
distinct completions~$(t_{1,4},t_{2,4},t_{3,4},t_{4,4})$.

Let~$T=(T_1,\ldots,T_4)$ be a tuple of indeterminates.
On the grid formed by the three fixed nodes on each axis, the Lagrange interpolant
of~$v$ is the polynomial~$F\in\Q[T_1,\ldots,T_4]$ given by
\begin{equation}\label{eq:gridinterp}
 F(T)=\sum_{1\le j_1,\ldots,j_4\le3}
 v(t_{1,j_1},\ldots,t_{4,j_4})
 \prod_{i=1}^4\ \prod_{\substack{1\le k\le3\\ k\ne j_i}}
 \frac{T_i-t_{i,k}}{t_{i,j_i}-t_{i,k}}.
\end{equation}
This polynomial has degree at most two in each variable and agrees with~$v$ on the initial~$3^4$
points.
Consider a completion of the grid.
Keeping the last three coordinates at any of the initial nodes, allow the first coordinate to take
its fourth value.
The restrictions of~$F$ and~$v$ to this line agree at the first three nodes, so uniqueness of
univariate quadratic interpolation gives equality at the fourth.
Next allow the second coordinate to take its fourth value, with any of the four choices in the first
coordinate.
The same argument applies.
Continuing through all four coordinates, we conclude that~$F=v$ on the full grid, in particular at
its last point.
We have proved that
\begin{equation}\label{eq:agreeset}
 Y_1=\{t\in Y:v(t)=F(t)\}\qquad\text{satisfies}\qquad
 |Y_1|\ge R^4 H^{-O(1)}.
\end{equation}

\subsection{The total degree and the common denominator}

Since~$F$ has degree at most two in each variable, every grid contained in~$Y_1$ with three distinct
nodes on each axis recovers~$F$ by~\eqref{eq:gridinterp}.
To see uniqueness, fix the other variables at nodes and use univariate interpolation in the first
variable, then repeat with the other variables in turn.
We can therefore use one grid to make the coefficients small and a different grid to bound their
common denominator.

\emph{Widely separated nodes.}
Apply~\eqref{eq:grid} with~$r=3$ to~$Y_1\subseteq I^4$, whose density is at least~$H^{-O(1)}$.
We obtain at least~$R^{12}H^{-C_1}$ ordered grids for some absolute~$C_1$.
For any~$D\ge1$, at most~$C D M^{11}$ of them have a pair of entries on the same axis at distance
less than~$D$.
Indeed, fix the two positions, choose the other eleven entries including the first of this pair, and
note that at most~$2\lceil D\rceil-1$ values remain for the second.
Take~$D=R H^{-C_2}$ with~$C_2>C_1+40$.
Since~$M\lesssim RH^3$, for large~$R$ we have~$D\ge1$ and~$C D M^{11}<R^{12} H^{-C_1}$.
Hence some grid has all the required separations.

In~\eqref{eq:gridinterp} each univariate Lagrange basis polynomial has denominator of modulus at
least~$D^2$.
For~$a\in\{0,1,2\}$ the coefficient of~$T_i^a$ in its numerator is at most~$C M^{2-a}$ in modulus.
Thus this coefficient in the basis polynomial is~$O(M^{2-a}/D^2)\le R^{-a}H^{O(1)}$.
Since~$|v|\le4R^2$ on the grid, writing~$F(T)=\sum_{\nu\in\{0,1,2\}^4}c_\nu T^\nu$
with~$T^\nu=\prod_i T_i^{\nu_i}$ and~$|\nu|=\sum_i\nu_i$, we find
\begin{equation}\label{eq:coefgrid}
 |c_\nu|\le R^{2-|\nu|}H^{O(1)}.
\end{equation}

\emph{Nodes in a small box.}
By~\eqref{eq:agreeset} and~$M\lesssim RH^3$, fix an absolute~$C_4$ such that
$|Y_1|/(2M)^4\ge H^{-C_4}$. Now choose~$C_3>81C_4+1$ and put~$L=\lceil H^{C_3}\rceil$.
Since~$M\ge R H^{-O(1)}$ and~$H=R^{o(1)}$, we have~$L\le M$ for large~$R$.
Extend~$I$ to an interval of~$L\lceil M/L\rceil\le2M$ consecutive integers and partition
its fourth power into cubes with~$L$ entries on each axis. By averaging, at least one
cube has density of~$Y_1$ at least~$H^{-C_4}$.
Translate its four coordinate intervals separately to the same interval.
By the count for~\eqref{eq:grid} with~$r=3$, the number of complete grids in this cube with three
distinct nodes on each axis is at least
\begin{equation*}
 H^{-81 C_4} L^{12}-12L^{11}>0
\end{equation*}
for large~$R$, since~$H^{-81C_4}L>12$.
Translate the nodes back to their original positions.

Apply~\eqref{eq:gridinterp} using these nodes~$t_{i,j}$.
All values of~$v$ are integers.
For each axis, the denominator of a Lagrange basis polynomial is the product of two of the three
pairwise differences, up to sign.
Hence all the~$c_\nu$ have a common denominator
\begin{equation*}
 d_*=\prod_{i=1}^4\prod_{1\le j<k\le3}|t_{i,j}-t_{i,k}|
 \le L^{12}\le H^{O(1)}.
\end{equation*}
If~$|\nu|\ge3$,~\eqref{eq:coefgrid} gives~$|d_*c_\nu|\le R^{-1}H^{O(1)}<1$.
Since~$d_*c_\nu$ is integral, it vanishes.
Thus~$F$ has total degree at most two.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:interpolate}]
Pass back to the original coordinates by setting
\begin{equation*}
 E=x_*+U Y_1,\qquad P(z)=F\big(U^{-1}(z+b-x_*)\big)\quad(z\in\R^4).
\end{equation*}
Equations~\eqref{eq:indexY} and~\eqref{eq:agreeset} give~\eqref{eq:interpolate}.
The change of variables is affine, so the total degree stays at most two.
The substitution introduces at most two factors of~$U^{-1}$ per monomial, and~$(\det U)U^{-1}$ is
integral.
Splitting each mixed coefficient equally between the two symmetric entries of~$A$, we may therefore
take~$d_0=2d_*|\det U|^2$.
This is at most~$H^{O(1)}$.
Each entry of~$U^{-1}$ is~$O(H^3)$ and~$|b-x_*|_\infty\le R$.
In a term of degree~$a$ of~$F$, the contribution to a coefficient of degree~$r\le a$ after
substitution is therefore bounded by
\begin{equation*}
 R^{2-a}H^{O(1)} R^{a-r} H^{O(1)}=R^{2-r}H^{O(1)},
\end{equation*}
using~\eqref{eq:coefgrid}.
Taking a common upper bound for the fixed exponents proves~\eqref{eq:gridheight}.
\end{proof}

\subsection{The decomposition of the centre set}

\begin{proof}[Proof of Proposition~\ref{prop:classification}]
We construct the decomposition in each box and then estimate the centres removed individually,
keeping their order of removal.
Take~$R_0\ge4$ so that Proposition~\ref{prop:interpolate} holds for every dyadic~$R\ge R_0$.
For each such~$R$ and each~$j\in\Z^4$, start with~$X_{R,j}$ and denote the current remainder by~$Y$.
If~$Y$ is empty, stop.
If some~$x\in Y$ satisfies~$\operatorname{span}_{\R}\mathcal U_Y(x)\ne\R^4$, remove one such point
and append it to the list of points of~$X_{R,j}^{(0)}$.
Otherwise apply Proposition~\ref{prop:interpolate} to~$Y$ and remove its set~$E$ as the next~$E_i$.
Only the points of~$E$ leave~$Y$ in this step. In particular, any points set
aside during the choice of progressions and grids remain available at the next step.

Every step removes at least one point, so this gives a disjoint decomposition~\eqref{eq:decompose}.
Each~$E_i$ satisfies~\eqref{eq:polynomial},~\eqref{eq:height} and the common denominator condition.
Also~$|E_i|\ge R^4 H^{-C}$ and~$|X_{R,j}|\le R^4$, so~$m\le H^C$ with the same constant~$C$.
The case of an empty list of polynomial pieces is allowed.

Keep the points of~$X_{R,j}^{(0)}$ in their order of removal.
Write~$Y$ for the remainder just before an individual point~$x_i$ was removed.
Every later individual point was then still present, even if whole polynomial
pieces were removed between successive entries of the list. For the tail
$Y_i=\{x_i,\ldots,x_M\}$ we thus have
\begin{equation*}
 Y_i\subseteq Y
 \ \Longrightarrow\ \mathcal L_{Y_i}(x_i,u)\subseteq\mathcal L_Y(x_i,u)
 \ \Longrightarrow\ \mathcal U_{Y_i}(x_i)\subseteq\mathcal U_Y(x_i),
\end{equation*}
where the middle inclusion holds for every nonzero~$u\in\Z^4$.
The last set fails to span~$\R^4$, so~\eqref{eq:peel} holds.
We can apply Lemma~\ref{lem:directions} once to the completed lists in all boxes,
using empty lists below~$R_0$. Thus~\eqref{eq:directionbound} gives~\eqref{eq:zerotype}
with a constant independent of the number of polynomial pieces.
This finishes the proof, with choices determined solely by the centres and their squared radii.
\end{proof}

\section{A finite field estimate for quadratic polynomials}\label{sec:conj}

We turn to the first term in the bound for~$W_{B,n_x}F(x)$ in~\S\ref{sec:polynomialchoices}.
To prove Proposition~\ref{prop:polynorm} we need to estimate~$T_{R,n_x}G_{\le}(x)$
when~$G_{\le}=G_{B,\alpha}^{\le}$ has little squared mass on each level set of~$P$.
We first prove the corresponding estimate modulo a prime.

\subsection{The finite field operator and the main estimate}

Fix an odd prime~$p$ and write~$\mathbb F_p=\Z_p$.
We work on~$\mathbb F_p^4$ with counting measure and the inner
product~$\langle f,g\rangle=\sum_y f(y)\overline{g(y)}$, linear in its first argument.
Let~$P:\mathbb F_p^4\to\mathbb F_p$ be a nonconstant polynomial of the form
\begin{equation}\label{eq:fieldP}
 P(y)=y^{\mathsf T} A y+\ell\cdot y+c,\qquad
 A=A^{\mathsf T}\in\mathbb F_p^{4\times4},\quad
 \ell\in\mathbb F_p^4,\quad c\in\mathbb F_p,
\end{equation}
so~$A$ and~$\ell$ do not both vanish.
Using the operator~$\mathcal V_p$ from~\eqref{eq:finiteV}, define
$V_{p,P}:\ell^2(\mathbb F_p^4)\to\ell^2(\mathbb F_p^4)$ by
\begin{equation*}
 V_{p,P} f(x)=\mathcal V_p f(x,P(x)).
\end{equation*}
Restricting~$\mathcal V_p f$ to any graph gives the bound
$\|V_{p,P}f\|_2\le4\|f\|_2$ by~\eqref{eq:finiteVnorm}.
For a polynomial graph we can say more. If~$f\ne0$ and
$\|V_{p,P}f\|_2\ge\delta\|f\|_2$ for some~$\delta>0$, then for~$p$ sufficiently
large in terms of~$\delta$ a single level set of~$P$ carries a positive
fraction of~$\|f\|_2^2$ depending only on~$\delta$.

\begin{prop}\label{prop:finitepoly}
There exist absolute constants~$p_0,C$ such that for all primes~$p>p_0$, all nonconstant~$P$ as
in~\eqref{eq:fieldP} and every nonzero~$f\in\ell^2(\mathbb F_p^4)$,
\begin{equation}\label{eq:finitepoly}
 \|V_{p,P}f\|_2\le C\|f\|_2
 \left(p^{-1}+\max_{s\in\mathbb F_p}
       \frac{\|f\ind_{\{P=s\}}\|_2}{\|f\|_2}\right)^{1/162}.
\end{equation}
\end{prop}

The relevance of level sets can be seen from the identity
\begin{equation*}
 e_p(tP)f=\sum_{s\in\mathbb F_p}e_p(ts) f\ind_{\{P=s\}}\qquad(t\in\mathbb F_p).
\end{equation*}
For a fixed unitary operator~$U$, averaging~$|\langle U(e_p(tP)f),f\rangle|^2$
over~$t$ separates the restrictions~$f\ind_{\{P=s\}}$ by orthogonality.
To introduce this average, we write~$V_{p,P}$ as a sum of~$p-1$ unitary
operators, each with coefficient~$1/p$, and expand~$(V_{p,P}^*V_{p,P})^k$
in products of these operators and their inverses.
For~$k=81$, composing the products on the right with all the modulations~$f\mapsto e_p(tP)f$
increases their number, up to scalar phases, by at most an absolute factor.
We also bound the multiplicity of each product outside a small exceptional set of parameters.
The counting lemma in~\S\ref{sec:ratmaps} gives both bounds once we know
the relevant Jacobian ranks. In~\S\ref{sec:averaging} we use them to
average over~$t$ and prove Proposition~\ref{prop:finitepoly}.

\subsection{Images and fibres of rational maps}\label{sec:ratmaps}

In~\S\ref{sec:translations} we associate to each product a matrix that determines it
up to a scalar phase. The entries are rational functions of the parameters.
The distinct matrices thus form the image of a rational map, and the parameter
tuples giving any one matrix form a fibre.
If the map has~$m$ variables and its Jacobian has rank~$r$, we bound the image
by~$O(p^r)$ and each fibre by~$O(p^{m-r})$. The latter bound requires us to
discard~$O(p^{m-1})$ parameter tuples. We state the precise uniformity below.

Let~$m,n,D$ be positive integers.
Write~$T=(T_1,\ldots,T_m)$ and~$K=\mathbb F_p(T_1,\ldots,T_m)$.
Consider~$n$ rational functions
\begin{equation*}
 f_i(T)=A_i(T)/B_i(T)\in K,\qquad
 A_i,B_i\in\mathbb F_p[T_1,\ldots,T_m],\qquad B_i\ne0,
\end{equation*}
where the numerators and denominators have total degree at most~$D$. Define
\begin{equation*}
 U=\{t\in\mathbb F_p^m:\prod_{i=1}^n B_i(t)\ne0\},\qquad
 \Phi:U\to\mathbb F_p^n,\quad \Phi(t)=(f_i(t))_{1\le i\le n}.
\end{equation*}
Let~$r$ be the rank of the matrix~$(\partial f_i/\partial T_j)_{i,j}$ over~$K$.
We take formal derivatives and compute the rank before evaluating at points of the finite field.

\begin{lemma}\label{lem:ratmaps}
There are constants~$p_0,C$ depending only on~$m,n,D$ such that for every prime~$p>p_0$ and every
map as above,
\begin{equation}\label{eq:ratimage}
 |\Phi(U)|\le C p^r.
\end{equation}
Moreover, there is a subset~$U_0\subseteq U$ with
\begin{equation}\label{eq:ratfiber}
 |U\setminus U_0|\le C p^{m-1},\qquad
 \sup_{z\in\mathbb F_p^n}\#\{t\in U_0:\Phi(t)=z\}\le C p^{m-r}.
\end{equation}
\end{lemma}

\begin{proof}
All constants in the proof depend only on~$m,n,D$.
For~\eqref{eq:ratfiber} we fix~$m-r$ variables and separate the remaining solutions by polynomials
of bounded degree.
For~\eqref{eq:ratimage} we bound the dimension of the space of functions on~$\Phi(U)$.
We shall show that after composition with~$\Phi$ and multiplication by a common denominator,
polynomials of suitably small degree are determined by their restriction to a fixed
affine~$r$-plane.

We use an elementary zero count, also needed later over~$\Q$.
If~$S$ is a nonempty finite subset of a field, a nonzero polynomial in~$m$ variables of total degree
at most~$d$ has at most~$d|S|^{m-1}$ zeros in~$S^m$.
The case~$m=1$ is the root bound.
In the induction step let~$l$ be the degree in the last variable.
The leading coefficient has total degree at most~$d-l$ and hence, by induction, has at
most~$(d-l)|S|^{m-2}$ zeros in~$S^{m-1}$.
At each such point count all~$|S|$ values of the last variable.
At any other point there are at most~$l$ choices, giving the claim.

To prove~\eqref{eq:ratfiber}, reorder the variables~$T_j$ and the functions~$f_i$ so that the
minor~$\Delta$ on the first~$r$ rows and columns is nonzero in~$K$, with~$\Delta=1$ if~$r=0$.
Clearing denominators by multiplying row~$i$ by~$B_i^2$ gives a nonzero polynomial of degree at
most~$r(2D-1)$, since each cleared entry is~$B_i\partial_j A_i-A_i\partial_j B_i$.
Set
\begin{equation*}
 U_0=\{t\in U:\Delta(t)\ne0\}.
\end{equation*}
Applying the zero count to this polynomial and to~$\prod_i B_i$, of degree at most~$nD$,
gives~$|\mathbb F_p^m\setminus U_0|\lesssim p^{m-1}$.
In particular~$U_0$ is nonempty for large~$p$.

If~$r=0$,~\eqref{eq:ratfiber} follows immediately.
For~$r>0$ fix~$z\in\mathbb F_p^n$ and fix the last~$m-r$ coordinates of~$t$.
Let~$X=(X_1,\ldots,X_r)$ stand for its first~$r$ coordinates.
The points in the fibre~$\Phi(t)=z$ satisfy
\begin{equation*}
 F_i(X)=A_i(t)-z_i B_i(t)=0\qquad(1\le i\le r),
\end{equation*}
and at the solutions under consideration, namely those in~$U_0$, we have
\begin{equation*}
 \frac{\partial F_i}{\partial X_j}=B_i(t)\frac{\partial f_i}{\partial T_j}(t)\qquad(i,j\le r).
\end{equation*}
Thus the Jacobian of these~$r$ polynomials is invertible there.

For any such solution~$x\in\mathbb F_p^r$ write
\begin{equation*}
 F_i(X)-F_i(x)=\sum_{j=1}^r (X_j-x_j) H_{ij}^{(x)}(X),
 \qquad \deg H_{ij}^{(x)}\le D-1.
\end{equation*}
This is a polynomial identity obtained by replacing each~$x_j$ by~$X_j$ in succession and
factoring~$X_j-x_j$ from the change in~$F_i$ at that step.
Put~$H_x(X)=\det(H_{ij}^{(x)}(X))_{i,j\le r}$.
Differentiating the identity at~$x$ shows that~$H_x(x)$ is the nonzero Jacobian determinant.
At any other solution~$x'$ the matrix~$(H_{ij}^{(x)}(x'))$ has~$x'-x\ne0$ in its kernel,
so~$H_x(x')=0$.
The polynomials~$H_x$ are therefore linearly independent, as can be seen by evaluating a linear
relation at each solution.
They lie in the space of polynomials in~$r$ variables of total degree at most~$r(D-1)$, of
dimension~$\binom{rD}{r}$.
There are at most this many solutions for each of the~$p^{m-r}$ choices of the last coordinates,
proving~\eqref{eq:ratfiber}.

To bound the number of distinct values of~$\Phi$, consider the functions
$t\mapsto\ind_{\{\Phi(t)=z\}}$ on~$U$, one for each~$z\in\Phi(U)$.
Their supports are disjoint and nonempty, so these functions are linearly
independent. To prove~\eqref{eq:ratimage}, it suffices to show that their span
has dimension~$O(p^r)$. For~$r=m$ this follows from~$|U|\le p^m$.

Suppose~$r<m$ and choose~$t_0\in U_0$.
The derivative has rank exactly~$r$ there, since~$\Delta(t_0)\ne0$ and every larger minor is
identically zero.
Change coordinates by an invertible affine map~$\eta:\mathbb F_p^m\to\mathbb F_p^m$ taking~$0$
to~$t_0$.
For the linear part keep the first~$r$ coordinate vectors and complete them by a basis of the kernel
of the derivative at~$t_0$.
These vectors together form a basis since the first~$r$ columns of the derivative are independent.

Replacing~$U,\Phi$ by~$\eta^{-1}(U),\Phi\circ\eta$ preserves the image and the degree bounds.
It also preserves the formal rank.
Indeed the chain rule gives~$J_{\Phi\circ\eta}(T)=J_\Phi(\eta(T))D\eta$ for the Jacobian matrices,
substitution of~$\eta$ induces an automorphism of~$K$, and~$D\eta$ is invertible.
In the new coordinates, for which we keep the same notation,
\begin{equation*}
 B_i(0)\ne0,\qquad \Delta(0)\ne0,\qquad
 \partial_j f_i(0)=0\quad(1\le i\le n,\ r<j\le m).
\end{equation*}
Here~$\partial_j$ denotes differentiation in~$T_j$.

We first treat pullbacks of monomials of small degree. The degree restriction
will let us detect dependence on a variable by differentiation: in characteristic
$p$ the derivative of~$T_j^p$ would vanish. We will recover arbitrary point
indicators by grouping their monomials at the end of the proof.
Put~$L=\lfloor(p-1)/(nD)\rfloor$ and let~$\mathcal W\subseteq K$ be the~$\mathbb F_p$-linear span of
\begin{equation*}
 f_1^{a_1}\cdots f_n^{a_n},\qquad 0\le a_i\le L,\quad a_i\in\Z.
\end{equation*}
Use~$B=\prod_{i=1}^n B_i^L$ as a common denominator.
For every~$g\in\mathcal W$, the polynomial~$P=B g$ has total degree at most~$nDL<p$, since each
monomial above becomes~$\prod_i A_i^{a_i} B_i^{L-a_i}$.
We claim that the linear map
\begin{equation}\label{eq:jetslice}
 \mathcal W\longrightarrow\mathbb F_p[T_1,\ldots,T_r],\qquad
 g\longmapsto P(T_1,\ldots,T_r,0,\ldots,0)
\end{equation}
is injective.
When~$r=0$ the right side means evaluation at the origin, with target~$\mathbb F_p$.

For~$g\ne0$ let~$P_k$ be the lowest nonzero homogeneous part of~$P$, with~$0\le k<p$.
The claim is immediate when~$k=0$.
For~$k>0$ we shall show that~$P_k$ uses only the first~$r$ variables.
By the chain rule the gradient of~$g$, written as a row vector, is a linear combination over~$K$ of
the rows of derivatives of the~$f_i$.
For each~$j>r$ it follows that the determinant on the rows of~$f_1,\ldots,f_r,g$ and the
columns~$1,\ldots,r,j$ vanishes identically.

Multiply the last row by~$B^2$ and each of the first~$r$ rows by~$B_i^2$.
Expansion along the last row gives an identity of polynomials
\begin{equation*}
 \sum_{i\in\{1,\ldots,r,j\}} C_i(T)\big(B\partial_iP-P\partial_i B\big)=0.
\end{equation*}
The coefficients~$C_i$ are the signed minors of the first~$r$ rows after clearing denominators.
At~$0$ the column indexed by~$j$ in the first~$r$ rows vanishes, so~$C_i(0)=0$ for~$i\le r$,
whereas~$C_j(0)=\Delta(0)\prod_{i\le r}B_i(0)^2\ne0$.
For~$r=0$ only~$C_j=1$ occurs.
All terms containing a factor of~$P$ start in degree at least~$k$.
Comparing the terms of degree~$k-1$ gives
\begin{equation*}
 C_j(0) B(0)\partial_j P_k=0\qquad(r<j\le m).
\end{equation*}
Since~$k<p$, every positive power of~$T_j$ occurring in~$P_k$ has nonzero derivative.
Different monomials containing~$T_j$ remain distinct after differentiation.
Thus~$P_k$ uses only~$T_1,\ldots,T_r$, so it survives restriction in~\eqref{eq:jetslice}.
In particular if~$r=0$ the case~$k>0$ cannot occur.
This proves injectivity.
Since all the exponents of the restricted polynomials are less than~$p$, we
get~$\dim_{\mathbb F_p}\mathcal W\le p^r$.

To pass from the bound on~$\dim\mathcal W$ to~\eqref{eq:ratimage}, observe that
every~$\mathbb F_p$-valued function on~$\Phi(U)$ is a linear combination of monomials with each
exponent less than~$p$.
Indeed, in the coordinates~$Z_1,\ldots,Z_n$ of~$\mathbb F_p^n$, the indicator of a single point~$z$
is represented by~$\prod_{i=1}^n(1-(Z_i-z_i)^{p-1})$.
Pullback by~$\Phi$ preserves the dimension~$|\Phi(U)|$ of the space of functions on the image.

Partition~$\{0,\ldots,p-1\}$ into consecutive intervals of~$L+1$ elements, except possibly for a
shorter last interval.
There are at most~$nD+1$ of them, since~$nD(L+1)>p-1$.
Choose one interval for each exponent and let~$b_i$ denote its left endpoint.
All pullbacks in this group are evaluations on~$U$ of functions
\begin{equation*}
 f_1^{b_1}\cdots f_n^{b_n} g,\qquad g\in\mathcal W.
\end{equation*}
Multiplication by the fixed factor and evaluation on~$U$ cannot increase dimension.
Each group therefore contributes dimension at most~$p^r$, giving~$|\Phi(U)|\le(nD+1)^n p^r$.
This is~\eqref{eq:ratimage}.
\end{proof}

\subsection{Translations and modulations}\label{sec:translations}

We return to the polynomial~$P$ in~\eqref{eq:fieldP}.
To apply Lemma~\ref{lem:ratmaps} we need a matrix description of the
unitary operators in the expansion of~$V_{p,P}$.

For~$f:\mathbb F_p^4\to\C$ we use the Fourier transform
\[
 \widehat f(\xi)=\sum_{y\in\mathbb F_p^4}f(y)e_p(-y\cdot\xi)
 \qquad(\xi\in\mathbb F_p^4).
\]
For~$s,b\in\mathbb F_p$ define unitary operators~$M_s,S_b$ on~$\ell^2(\mathbb F_p^4)$ by
\begin{equation*}
 M_s f(y)=e_p(sP(y))f(y),\qquad
 \widehat {S_b f}(\xi)=e_p(b Q(\xi))\widehat f(\xi).
\end{equation*}
For~$a\in\mathbb F_p^\times$ set~$U_a=M_{-a} S_{-1/(4a)}$.
To identify the kernel of~$S_{-1/(4a)}$, use~\eqref{eq:G} and~\eqref{eq:oddG}:
\begin{equation*}
 \sum_{y\in\mathbb F_p^4} p^{-2}e_p(aQ(y))e_p(-y\cdot\xi)
 =p^2G_p(a,\xi/p)=e_p\big(-Q(\xi)/(4a)\big).
\end{equation*}
Convolution with~$p^{-2}e_p(aQ)$ followed by multiplication by~$e_p(-aP)$ gives
\begin{equation*}
 U_a f(x)=p^{-2}\sum_{y\in\mathbb F_p^4}
           e_p\big(a(Q(x-y)-P(x))\big) f(y).
\end{equation*}
Expanding the Ramanujan sum in~\eqref{eq:finiteV} at~$r=P(x)$ and writing
$p^{-3}=p^{-1}p^{-2}$, we obtain
\begin{equation}\label{eq:unitary}
 V_{p,P}=\frac1p\sum_{a\in\mathbb F_p^\times} U_a.
\end{equation}
In particular~$\|V_{p,P}\|_{2\to2}\le1$.

To identify products of the~$U_a$ up to constant phase, we compute how conjugation by~$U_a$ acts on
translations and modulations.
The phase in the following definition makes that action linear, including the effect of the linear
term~$\ell\cdot y$ of~$P$.
For~$z=(v,\xi,\sigma)\in\mathbb F_p^4\times\mathbb F_p^4\times\mathbb F_p$ define the unitary
operator~$W(z)$ on~$\ell^2(\mathbb F_p^4)$ by
\begin{equation*}
 W(z)f(y)=e_p\big(\sigma+\xi\cdot(y-v/2)\big) f(y-v).
\end{equation*}
Let~$\mathcal G$ be the group of unitaries generated by all the~$M_s,S_b$ and their inverses.
For each~$U\in\mathcal G$ there is a unique invertible~$9\times9$ matrix~$D_U$ over~$\mathbb F_p$
such that
\begin{equation}\label{eq:conj}
 U W(z)U^*=W(D_U z)\qquad(z\in\mathbb F_p^9).
\end{equation}

To verify this, define linear maps~$N,B$ on the space of parameters~$\mathbb F_p^9$ by
\begin{equation*}
 N(v,\xi,\sigma)=(0,2Av,\ell\cdot v),\qquad
 B(v,\xi,\sigma)=(-2\xi,0,0).
\end{equation*}
The identity
\begin{equation*}
 P(y)-P(y-v)=2Av\cdot(y-v/2)+\ell\cdot v
\end{equation*}
shows that in~$M_s W(z) M_s^*$ the frequency~$\xi$ is replaced by~$\xi+2sAv$ and the last coordinate
by~$\sigma+s \ell\cdot v$.
For the other generator a change of variable in the Fourier transform gives
\begin{equation*}
 \widehat{W(z) f}(\theta)
 =e_p\big(\sigma-(\theta-\xi/2)\cdot v\big)\widehat f(\theta-\xi).
\end{equation*}
Conjugating by~$S_b$ adds~$b(Q(\theta)-Q(\theta-\xi))=2b(\theta-\xi/2)\cdot\xi$ to the phase on the
right.
This replaces~$v$ by~$v-2b\xi$.
Hence
\begin{equation}\label{eq:generators}
 D_{M_s}=I+sN,\qquad D_{S_b}=I+bB,\qquad N^2=B^2=0.
\end{equation}
The two nilpotence identities follow by applying the definitions twice.

The map~$z\mapsto W(z)$ is injective.
Testing on the point masses first recovers~$v$ from their translated supports, then~$\xi$
and~$\sigma$ from the phases.
This proves uniqueness in~\eqref{eq:conj}.
Conjugating successively shows~$D_{UV}=D_U D_V$ and~$D_{U^{-1}}=D_U^{-1}$, proving existence for the
group generated by the two families.

If~$D_U=D_{U'}$, the unitary~$(U')^*U$ commutes with every~$W(z)$.
Write~$K(x,y)$ for the matrix entries of~$(U')^*U$ in the basis of point
masses. Commutation with~$W(0,\xi,0)$ means
\begin{equation*}
 \big(e_p(\xi\cdot x)-e_p(\xi\cdot y)\big)K(x,y)=0
 \qquad(\xi\in\mathbb F_p^4).
\end{equation*}
If~$x\ne y$, a coordinate vector~$\xi$ separates the two points, so~$K(x,y)=0$.
Commutation with~$W(v,0,0)$ then gives~$K(x+v,x+v)=K(x,x)$ for every~$v$.
Thus~$D_U$ determines~$U$ up to a scalar of modulus one.
In particular it determines~$|\langle Uf,f\rangle|$.

\subsection{Adding a parameter without increasing the rank}

We regard a matrix as a vector of its~$81$ entries. For an indeterminate~$a$ put
\begin{equation*}
 D(a)=(I-aN)(I-B/(4a)).
\end{equation*}
At nonzero parameter values this is~$D_{U_a}$.
For a positive integer~$k$ and~$2k$ indeterminates~$\boldsymbol a=(a_1,b_1,\ldots,a_k,b_k)$ define
\begin{equation}\label{eq:word}
 \Phi_k(\boldsymbol a)=\prod_{j=1}^k D(a_j)^{-1}D(b_j),
 \qquad D(a)^{-1}=(I+B/(4a))(I+aN).
\end{equation}
The pairs appear in order from left to right. For~$a_j,b_j\in\mathbb F_p^\times$,
$\Phi_k(\boldsymbol a)$ represents the product~$\prod_{j=1}^k U_{a_j}^*U_{b_j}$.
By~\eqref{eq:generators}, composing this product on the right with~$M_t$,
$t\in\mathbb F_p$, replaces~$\Phi_k(\boldsymbol a)$ by~$\Phi_k(\boldsymbol a)(I+tN)$.
Write~$r_k$ for the rank of the formal derivative of~$\Phi_k$ over~$\mathbb F_p(\boldsymbol a)$.
For~$k=81$ and an independent indeterminate~$t$, we claim that the map
\begin{equation}\label{eq:stablerank}
 (\boldsymbol a,t)\longmapsto\Phi_k(\boldsymbol a)(I+tN)
 \quad\text{has a Jacobian of rank }r_k.
\end{equation}

The new derivative in~$t$ in~\eqref{eq:stablerank} is~$\Phi_k N$. We will find it
in the span of the original derivative columns by first adjoining a pair of
parameters to~\eqref{eq:word}. When the pair is specialised to~$(a,a)$, its
matrix factor is the identity, but its derivative in the second parameter,
taken before specialisation, supplies the matrix~$D(a)^{-1}D'(a)$.

To compute this matrix, expand the product defining~$D(a)$:
\begin{equation*}
 D(a)=I-aN-\frac B{4a}+\frac{NB}{4},
 \qquad D'(a)=-N+\frac B{4a^2}.
\end{equation*}
Multiplying on the left by~$(I+B/(4a))(I+aN)$ and using~\eqref{eq:generators} gives
\begin{equation}\label{eq:logder}
 \begin{split}
 D(a)^{-1}D'(a)
 &=-(I+B/(4a))N(I-B/(4a))+B/(4a^2)\\
 &=-N+\frac{NB-BN}{4a}+\frac{BNB+4B}{16a^2}.
 \end{split}
\end{equation}
Since~$P$ is nonconstant,~$N\ne0$.
The constant term in this polynomial in~$1/a$ shows that~$D(a)^{-1}D'(a)$ is nonzero in the rational
function field.
Differentiating~$\Phi_1$ in~$b_1$ and then setting~$a_1=b_1=a$ gives this matrix.
In particular~$r_1\ge1$.

Likewise in~$\Phi_{k+1}$ put~$a_{k+1}=b_{k+1}=a$ after differentiating.
The first~$2k$ derivative columns then reduce to those of~$\Phi_k$.
Since the denominators here are monomials, this specialisation preserves every identically vanishing
minor.
Thus
\begin{equation*}
 1\le r_k\le r_{k+1}\le81.
\end{equation*}
There is consequently some~$1\le k\le81$ for which~$r_{k+1}=r_k$.
For now fix such a~$k$ and set~$r=r_k$.

Let~$K=\mathbb F_p(\boldsymbol a)$, with~$\boldsymbol a$ consisting of just the first~$k$ pairs.
Denote by~$E\subseteq K^{81}$ the span of the derivative columns of~$\Phi_k$.
Consider the first~$2k$ columns of the derivative of~$\Phi_{k+1}$ together with its last column.
After the indicated specialisation, with~$a$ independent of~$\boldsymbol a$, the first~$2k$ columns
still span a space of dimension~$r$ over~$K(a)$.
The last column is
\begin{equation*}
 \Phi_k(\boldsymbol a) D(a)^{-1}D'(a)
\end{equation*}
and must belong to the span of~$E$ over~$K(a)$.
Indeed, if~$r<81$ all the minors of order~$r+1$ vanish before and after specialisation, and
if~$r=81$ the first columns already span the whole space.

Project the expression for this last column to the quotient by~$E$ and use~\eqref{eq:logder}.
In any basis of~$K^{81}/E$ each coordinate is a polynomial in~$1/a$ which vanishes identically.
Its constant term vanishes, giving
\begin{equation}\label{eq:Nspan}
 \Phi_k(\boldsymbol a)N\in E.
\end{equation}
For longer products we need only the inclusion~\eqref{eq:Nspan}. We can
propagate it by differentiating the last~$k$ pairs, even if the ranks of the
longer products increase.
If~$h>k$, split the~$h$ pairs into an initial string~$\boldsymbol u$ of~$h-k$ pairs and a final
string~$\boldsymbol v$ of~$k$ pairs.
Then
\begin{equation*}
 \Phi_h N=\Phi_{h-k}(\boldsymbol u)\Phi_k(\boldsymbol v)N.
\end{equation*}
Writing the linear combination in~\eqref{eq:Nspan} for the final~$k$ pairs gives
\begin{equation*}
 \Phi_h N
 =\sum_{i=1}^{2k}c_i(\boldsymbol v)\Phi_{h-k}(\boldsymbol u)\partial_{v_i}\Phi_k(\boldsymbol v)
 =\sum_{i=1}^{2k}c_i(\boldsymbol v)\partial_{v_i}\Phi_h,
\end{equation*}
where~$v_i$ are the entries of~$\boldsymbol v$ and~$c_i\in\mathbb F_p(\boldsymbol v)$.
The last equality uses the independence of the initial factor from~$\boldsymbol v$.
Taking~$h=81$ if~$k<81$, we conclude in all cases that~$\Phi_{81}N$ lies in the span of the
derivative columns of~$\Phi_{81}$.

Now differentiate the map in~\eqref{eq:stablerank} for~$k=81$.
For each parameter~$u$ in~$\boldsymbol a$ the derivative is~$(\partial_u\Phi_k)(I+tN)$.
Right multiplication by~$I+tN$ is invertible, so these~$2k$ columns still have rank~$r_k$.
It also fixes the last column~$\Phi_k N$, since~$\Phi_k N(I+tN)=\Phi_k N$ by~$N^2=0$.
Thus~$\Phi_k N$ remains in the span of the first~$2k$ columns.
This proves~\eqref{eq:stablerank}.

\subsection{Averaging over the modulations}\label{sec:averaging}

Fix~$k=81$,~$r=r_k$ and~$\Lambda_p=(\mathbb F_p^\times)^{2k}$.
For~$\boldsymbol a\in\Lambda_p$ put
\begin{equation*}
 U(\boldsymbol a)=\prod_{j=1}^k U_{a_j}^*U_{b_j}.
\end{equation*}
By~\eqref{eq:conj} and~\eqref{eq:word},~$D_{U(\boldsymbol a)}=\Phi_k(\boldsymbol a)$.
We apply Lemma~\ref{lem:ratmaps} first to~$\Phi_k$ and then to the map in~\eqref{eq:stablerank}.
Both maps have bounded numbers of variables and entries of bounded degree as rational functions.
Indeed, after multiplying each factor~$D(a)$ or~$D(a)^{-1}$ by~$a$ its entries are polynomials of
degree at most two.
Thus a common denominator is~$\prod_{j=1}^k a_j b_j$, and the numerator degrees are at most~$4k+1$
even after adjoining~$t$.
These bounds are independent of~$p$ and~$P$.
With this denominator the domains of the two maps are~$\Lambda_p$ and~$\Lambda_p\times\mathbb F_p$,
respectively.

For sufficiently large~$p$ the fibre estimate~\eqref{eq:ratfiber} gives a
subset~$\Lambda_p^0\subseteq\Lambda_p$ such that
\begin{align}
 |\Lambda_p\setminus\Lambda_p^0|&\le C p^{2k-1},\notag\\
 \max_D\#\{\boldsymbol a\in\Lambda_p^0:\Phi_k(\boldsymbol a)=D\}
 &\le C p^{2k-r}.\label{eq:fiberwords}
\end{align}
For the enlarged map we use the image estimate~\eqref{eq:ratimage} and the equality of ranks
in~\eqref{eq:stablerank}.
The image of the entire domain~$\Lambda_p\times\mathbb F_p$ has size at most~$C p^r$.
In particular the subset
\begin{equation}\label{eq:omegawords}
 \Omega_p=\{\Phi_k(\boldsymbol a)(I+tN):
          \boldsymbol a\in\Lambda_p^0,\ t\in\mathbb F_p\}
 \quad\text{satisfies}\quad |\Omega_p|\le C p^r.
\end{equation}
Since~$|\Lambda_p^0|\ge(p-1)^{2k}-Cp^{2k-1}\gtrsim p^{2k}$ for large~$p$,~\eqref{eq:fiberwords} also
shows that
\begin{equation*}
 p^r\lesssim|\Phi_k(\Lambda_p^0)|\le|\Omega_p|\lesssim p^r.
\end{equation*}
Here the middle inequality follows by setting~$t=0$.
The useful symmetry of the enlarged set is that right multiplication by~$I+tN$ permutes~$\Omega_p$
for every~$t$.
This follows from~$(I+sN)(I+tN)=I+(s+t)N$.

\begin{proof}[Proof of Proposition~\ref{prop:finitepoly}]
Write~$V=V_{p,P}$.
To prove~\eqref{eq:finitepoly} we estimate the~$2k$th power of~$\|Vf\|_2/\|f\|_2$, separating the
tuples in~$\Lambda_p^0$ from the exceptional ones.
Since~$V^*V$ is positive and self-adjoint,
\begin{equation}\label{eq:power}
 \left(\frac{\|Vf\|_2}{\|f\|_2}\right)^{2k}
 \le\frac{\langle (V^*V)^k f,f\rangle}{\|f\|_2^2}
 =\frac{1}{p^{2k}\|f\|_2^2}
 \sum_{\boldsymbol a\in\Lambda_p}\langle U(\boldsymbol a)f,f\rangle.
\end{equation}
For the inequality, expand~$f/\|f\|_2$ in an orthonormal eigenbasis of~$V^*V$.
The squared moduli of the coefficients sum to one.
Use these as weights in Jensen's inequality for~$t\mapsto t^k$ on the nonnegative eigenvalues.
The equality follows from~\eqref{eq:unitary}, since each of the~$2k$ factors contributes~$1/p$.

Each~$U(\boldsymbol a)$ is unitary.
By~\eqref{eq:fiberwords}, the contribution of the exceptional tuples to~\eqref{eq:power} is bounded
in modulus by
\[
 p^{-2k}\sum_{\boldsymbol a\in\Lambda_p\setminus\Lambda_p^0}
 \frac{|\langle U(\boldsymbol a)f,f\rangle|}{\|f\|_2^2}
 \le p^{-2k}|\Lambda_p\setminus\Lambda_p^0|\le C/p.
\]

For each~$D\in\Omega_p$ choose a unitary~$U_D\in\mathcal G$ with matrix~$D$.
Such a representative exists by the description of~$\Omega_p$ and~\eqref{eq:generators}.
The number~$B_f(D)=|\langle U_D f,f\rangle|$ is independent of this choice.
Using the fibre bound~\eqref{eq:fiberwords} first, then Cauchy--Schwarz and~\eqref{eq:omegawords},
we find
\begin{align}
 p^{-2k}\sum_{\boldsymbol a\in\Lambda_p^0}
       |\langle U(\boldsymbol a)f,f\rangle|
 &\le C p^{-r}\sum_{D\in\Omega_p}B_f(D)\notag\\
 &\le C'\left(p^{-r}\sum_{D\in\Omega_p}B_f(D)^2\right)^{1/2}.\label{eq:wordavg}
\end{align}

We now estimate~$\sum_{D\in\Omega_p}B_f(D)^2$ by averaging over modulations.
For~$s\in\mathbb F_p$ put~$f_s=f\ind_{\{P=s\}}$.
The unitary~$U_D M_t$ represents~$D(I+tN)$, so permuting~$\Omega_p$ and then averaging in~$t$ gives
\begin{align*}
 \sum_{D\in\Omega_p}B_f(D)^2
 &=\sum_{D\in\Omega_p}\frac1p\sum_{t\in\mathbb F_p}
          |\langle U_D M_t f,f\rangle|^2\\
 &=\sum_{D\in\Omega_p}\frac1p\sum_{t\in\mathbb F_p}
          \left|\sum_{s\in\mathbb F_p}e_p(ts)\langle U_D f_s,f\rangle\right|^2\\
 &=\sum_{D\in\Omega_p}\sum_{s\in\mathbb F_p}
          |\langle U_D f_s,f\rangle|^2.
\end{align*}
In the last line we used orthogonality of the characters of~$t$.
For fixed~$D$, the vectors~$U_D f_s/\|f_s\|_2$ with~$f_s\ne0$ are orthonormal, since the~$f_s$ have
disjoint supports.
Apply Bessel's inequality to this orthonormal family and the vector~$f$:
\begin{equation*}
 \sum_s|\langle U_D f_s,f\rangle|^2
 \le \max_s\|f_s\|_2^2
 \sum_{s:\,f_s\ne0}\left|\left\langle\frac{U_D f_s}{\|f_s\|_2},f\right\rangle\right|^2
 \le\max_s\|f_s\|_2^2\,\|f\|_2^2.
\end{equation*}
Summing over~$D$ and using~$|\Omega_p|\le C p^r$ gives
\[
 p^{-r}\sum_{D\in\Omega_p}B_f(D)^2
 \le C\|f\|_2^2\max_s\|f_s\|_2^2.
\]
Thus the left side of~\eqref{eq:wordavg} is at most~$C\|f\|_2\max_s\|f_s\|_2$.
Combining the two parameter sets in~\eqref{eq:power} now gives
\begin{equation*}
 \left(\frac{\|Vf\|_2}{\|f\|_2}\right)^{2k}
 \lesssim p^{-1}+\frac{\max_s\|f_s\|_2}{\|f\|_2}.
\end{equation*}
Taking the~$2k$th root proves~\eqref{eq:finitepoly}, since~$2k=162$.
\end{proof}

\section{From finite fields to integer level sets}\label{sec:product}

To save a power of~$R$ at a single prime~$p$ dividing~$q$ exactly once,
Proposition~\ref{prop:finitepoly} requires a large~$p$ and small relative mass on every level set
modulo~$p$.
These conditions need not hold at any one prime.
We therefore repeat the modulation argument simultaneously for a collection of primes.
The mass we need to bound is then that of a joint level set, described by one congruence modulo a
large divisor of~$q$.
Averaging over~$q$ in~\S\ref{sec:levelsets} will reduce the problem to
bounding the mass on integer level sets. For constant~$P$ we use a
fourth moment of Kloosterman sums instead (\S\ref{sec:constant}).

\subsection{Joint level sets}

Let~$\mathcal P$ be a nonempty finite set of primes larger than the constant~$p_0$ of
Proposition~\ref{prop:finitepoly}, increasing~$p_0$ if necessary.
For each~$p\in\mathcal P$ fix a nonconstant polynomial~$P_p$ as in~\eqref{eq:fieldP}.
We have proved~\eqref{eq:stablerank} with the same~$k=81$ for every prime.
Write~$r_p$ for the respective ranks, which may vary with~$p$.
Put
\begin{equation*}
 d=\prod_{p\in\mathcal P}p,\qquad
 Y=\left(\prod_{p\in\mathcal P}\mathbb F_p^4\right)\times Z,
\end{equation*}
where~$Z$ is an arbitrary nonempty finite set. On~$\ell^2(Y)$ define
\begin{equation*}
 V=\left(\bigotimes_{p\in\mathcal P} V_{p,P_p}\right)\otimes I_Z,
\end{equation*}
so the operators act in their respective coordinates~$y_p\in\mathbb F_p^4$ and leave the
variable~$z\in Z$ unchanged.
Here~$I_Z$ is the identity on~$\ell^2(Z)$.
We allow an arbitrary~$F\in\ell^2(Y)$.

For~$(y,z)\in Y$ with~$y=(y_p)_{p\in\mathcal P}$, define
\begin{equation}\label{eq:massprod}
 M_d(F)=\max_{\substack{\mathcal I\subseteq\mathcal P\\\prod_{p\in\mathcal I}p\ge\sqrt d}}
 \ \max_{(s_p)\in\prod_{p\in\mathcal I}\mathbb F_p}
 \left\|F(y,z)\prod_{p\in\mathcal I}\ind_{\{P_p(y_p)=s_p\}}\right\|_{\ell^2(Y)}.
\end{equation}
We claim that there is an absolute constant~$C$ for which
\begin{equation}\label{eq:prodpower}
 \langle(V^*V)^k F,F\rangle
 \le C^{|\mathcal P|}
 \big(d^{-1/2}\|F\|_2^2+M_d(F)\|F\|_2\big).
\end{equation}
To prove~\eqref{eq:prodpower}, we group the parameters according to the primes at which the fibre
estimate holds.
If the product of these primes is less than~$\sqrt d$, the exceptional primes have product greater
than~$\sqrt d$.
Otherwise we can use~$M_d(F)$ in the modulation argument.

Use the sets~$\Lambda_p,\Lambda_p^0$ of~\S\ref{sec:averaging}.
For~$\boldsymbol a=(\boldsymbol a_p)_{p\in\mathcal P}$ with~$\boldsymbol a_p\in\Lambda_p$ write
\begin{equation*}
 U(\boldsymbol a)=\left(\bigotimes_{p\in\mathcal P}U_p(\boldsymbol a_p)\right)\otimes I_Z.
\end{equation*}
Here~$U_p(\boldsymbol a_p)$ is the product of~$2k$ unitaries associated to~$P_p$ in the proof of
Proposition~\ref{prop:finitepoly}.
Since the operators at different primes act in separate coordinates,
\begin{equation*}
 (V^*V)^k=\left(\bigotimes_{p\in\mathcal P}
        (V_{p,P_p}^*V_{p,P_p})^k\right)\otimes I_Z.
\end{equation*}
Expanding each factor as in~\eqref{eq:power} gives the coefficient
$\prod_{p\in\mathcal P}p^{-2k}=d^{-2k}$ for each tuple. This is an operator
identity, so for arbitrary~$F\in\ell^2(Y)$ we have
\begin{equation*}
 \langle(V^*V)^kF,F\rangle
 =\frac1{d^{2k}}\sum_{\boldsymbol a\in\prod_{p\in\mathcal P}\Lambda_p}
     \langle U(\boldsymbol a)F,F\rangle.
\end{equation*}
Take absolute values of the individual inner products and group the terms by the subset
\begin{equation*}
 \mathcal I=\{p\in\mathcal P:\boldsymbol a_p\in\Lambda_p^0\},\qquad
 \mathcal J=\mathcal P\setminus\mathcal I,\qquad
 e=\prod_{p\in\mathcal I}p.
\end{equation*}
We use the convention that the empty product is one.
If~$e<\sqrt d$ then~$\prod_{p\in\mathcal J}p>\sqrt d$.
Since~$p^{-2k}|\Lambda_p|\le1$ and~$|\langle U(\boldsymbol a)F,F\rangle|\le\|F\|_2^2$, the
exceptional set bound in~\eqref{eq:fiberwords} gives a contribution of at most
\begin{equation*}
 \prod_{p\in\mathcal J}\frac{C}p\,\|F\|_2^2\le C^{|\mathcal P|}d^{-1/2}\|F\|_2^2,
\end{equation*}
where we may take~$C\ge1$.

Suppose~$e\ge\sqrt d$.
Fix all the parameters for~$p\in\mathcal J$.
For~$p\in\mathcal I$ choose a representative unitary for each matrix~$D_p\in\Omega_p$.
For~$D=(D_p)_{p\in\mathcal I}\in\Omega=\prod_{p\in\mathcal I}\Omega_p$ let~$U_D$ be the tensor
product of these representatives, the fixed unitaries for~$\mathcal J$, and~$I_Z$.
The scalar phases in the choice of representatives disappear in~$|\langle U_D F,F\rangle|$.
Multiplying the fibre bounds in~\eqref{eq:fiberwords} and using~\eqref{eq:omegawords} gives
\begin{equation}\label{eq:prodfibers}
 \begin{aligned}
 &\frac1{e^{2k}}\sum_{(\boldsymbol a_p)_{p\in\mathcal I}\in\prod_{p\in\mathcal I}\Lambda_p^0}
   |\langle U(\boldsymbol a)F,F\rangle|\\
 &\qquad\le C^{|\mathcal I|}\Big(\prod_{p\in\mathcal I}p^{-r_p}\Big)
                  \sum_{D\in\Omega}|\langle U_D F,F\rangle|,\\
 &|\Omega|\le C^{|\mathcal I|}\prod_{p\in\mathcal I}p^{r_p}.
 \end{aligned}
\end{equation}

For~$t=(t_p)_{p\in\mathcal I}$ and~$s=(s_p)_{p\in\mathcal I}$
in~$\prod_{p\in\mathcal I}\mathbb F_p$, define a unitary~$M_t$ on~$\ell^2(Y)$ and the
restriction~$F_s$ of~$F$ to a joint level set by
\begin{equation*}
 M_t F= F\prod_{p\in\mathcal I}e_p(t_pP_p(y_p)),\qquad
 F_s=F\prod_{p\in\mathcal I}\ind_{\{P_p(y_p)=s_p\}}.
\end{equation*}
Let~$N_p$ be the matrix~$N$ associated to~$P_p$ in~\eqref{eq:generators}.
By the identity following~\eqref{eq:omegawords}, for each~$t$ the map
\begin{equation*}
 D\longmapsto D(t)=\big(D_p(I+t_p N_p)\big)_{p\in\mathcal I}
\end{equation*}
permutes~$\Omega$, with inverse given by~$-t$. In each of these coordinates the
two unitaries representing the same matrix differ only by a constant phase.
The factors on~$\mathcal J$ and~$Z$ are unchanged. Thus
\begin{equation*}
 U_D M_t=\lambda_{D,t}U_{D(t)},\qquad |\lambda_{D,t}|=1.
\end{equation*}
It follows that the sum over~$D$ of~$|\langle U_D M_t F,F\rangle|^2$ is independent of~$t$.
To compute its average, use
\begin{equation*}
 M_t F=\sum_s\left(\prod_{p\in\mathcal I}e_p(t_p s_p)\right) F_s,\qquad
 \frac1e\sum_t\prod_{p\in\mathcal I}e_p(t_p(s_p-s'_p))=\ind_{\{s=s'\}}.
\end{equation*}
Here the sum over~$t$ has~$e$ terms, and the character sum factors into the
one-dimensional sums modulo~$p$. We obtain
\begin{align*}
 \sum_{D\in\Omega}|\langle U_D F,F\rangle|^2
 &=\sum_{D\in\Omega}\frac1e\sum_{t\in\prod_{p\in\mathcal I}\mathbb F_p}
                 |\langle U_D M_t F,F\rangle|^2\\
 &=\sum_{D\in\Omega}\sum_{s\in\prod_{p\in\mathcal I}\mathbb F_p}
                 |\langle U_D F_s,F\rangle|^2
 \le|\Omega|\,M_d(F)^2\|F\|_2^2.
\end{align*}
Indeed, for each~$D$ the nonzero vectors~$U_D F_s$ are orthogonal, so Bessel's inequality applied
after normalisation gives~$\sum_s |\langle U_D F_s,F\rangle|^2\le\max_s\|F_s\|_2^2\|F\|_2^2$.
The maximum is at most~$M_d(F)^2$ by~\eqref{eq:massprod}, since~$e\ge\sqrt d$.

By Cauchy--Schwarz, the sum over~$D$ in~\eqref{eq:prodfibers} satisfies
\[
 \sum_{D\in\Omega}|\langle U_D F,F\rangle|
 \le|\Omega|^{1/2}\left(\sum_{D\in\Omega}|\langle U_D F,F\rangle|^2\right)^{1/2}
 \le|\Omega| M_d(F)\|F\|_2.
\]
The factor~$\prod_{p\in\mathcal I}p^{r_p}$ from the size of~$\Omega$
cancels~$\prod_{p\in\mathcal I}p^{-r_p}$ in the fibre estimate.
The left side of~\eqref{eq:prodfibers} is thus at most~$C^{2|\mathcal I|}M_d(F)\|F\|_2$.
For this fixed~$\mathcal I$, summing over the remaining parameters costs at most
\begin{equation*}
 \prod_{p\in\mathcal J}\frac{|\Lambda_p\setminus\Lambda_p^0|}{p^{2k}}
 \le\prod_{p\in\mathcal J}\frac{|\Lambda_p|}{p^{2k}}\le1,
\end{equation*}
since the estimate is uniform in their values.
Summing both cases over the~$2^{|\mathcal P|}$ choices of~$\mathcal I$ increases only the absolute
constant~$C$ in~$C^{|\mathcal P|}$.
This proves~\eqref{eq:prodpower}.

\subsection{The prime factors of a large denominator}

Return to a dyadic scale~$R$ and a nonconstant polynomial with rational
coefficients~$P(v)=v^{\mathsf T}A v+\ell\cdot v+c$ satisfying~\eqref{eq:height} and the common
denominator condition in Proposition~\ref{prop:classification}.
Fix such a denominator~$d_0$.
We will use the integral polynomial~$P_*$ and the exponent~$\alpha_0$ given by
\begin{equation}\label{eq:Pstar}
 P_*=d_0 P\in\Z[T_1,\ldots,T_4],\qquad \alpha_0=1/8.
\end{equation}
For~$q\in\mathcal Q_R'$ and~$F\in\ell^2(\Z_q^4)$ set
\begin{equation}\label{eq:mq}
 m_q(F)=\max_{\substack{e\mid q\\ e\ge R^{\alpha_0}}}\
       \max_{s\in\Z_e}\big\|F\ind_{\{P_*(y)\equiv s\bmod e\}}\big\|_2.
\end{equation}
An empty maximum is taken to be zero.
Since~$e\mid q$ and~$P_*$ is integral, the congruence is independent of the choice of
representatives.

\begin{prop}\label{prop:composite}
For all sufficiently large~$R$ and every~$P,d_0$ as above there is a
set~$\mathcal E_R(P)\subseteq\mathcal Q_R'$ satisfying
\begin{equation}\label{eq:badq}
 \sum_{q\in\mathcal E_R(P)}\frac1q\lesssim R^{-1/12}.
\end{equation}
For every~$q\in\mathcal Q_R'\setminus\mathcal E_R(P)$, let~$E\subseteq\Z_q^4$ and~$r:E\to\Z_q$
satisfy
\begin{equation}\label{eq:selectorcompat}
 d_0 r(x)=P_*(x)\quad\text{in }\Z_q\qquad (x\in E).
\end{equation}
Then for every~$F\in\ell^2(\Z_q^4)$,
\begin{equation}\label{eq:composite}
 \begin{aligned}
 &\left(\sum_{x\in E}|\mathcal V_q F(x,r(x))|^2\right)^{1/2}\\
 &\qquad\le R^{o(1)}\|F\|_2^{1-1/162}
  \left(R^{-\alpha_0}\|F\|_2+m_q(F)\right)^{1/162}.
 \end{aligned}
\end{equation}
\end{prop}

\begin{proof}
To apply~\eqref{eq:prodpower} we isolate a squarefree divisor~$d$ of~$q$, coprime to~$q/d$, on which
the congruence~\eqref{eq:selectorcompat} prescribes the squared radius modulo each prime.
We need~$d$ to be large and~$P$ to remain nonconstant at each prime dividing~$d$.

Choose a nonzero coefficient~$a$ of a nonconstant monomial of~$P_*$.
Set~$D=d_0 |a|\prod_{p\le p_0}p$, the product being over primes.
By~\eqref{eq:height},~$1\le D\le R^{O(1)}$.
For positive integers~$q$ put
\begin{equation*}
 v(q)=\prod_{p^j\parallel q}p^{\lfloor j/2\rfloor},
\end{equation*}
where~$p^j\parallel q$ means~$p^j\mid q$ but~$p^{j+1}\nmid q$, and the product runs over primes
dividing~$q$.
Thus~$v(q)^2$ is the largest square dividing~$q$.

Suppressing the fixed choices of~$d_0,a$ in the notation, let~$\mathcal E_R(P)$ consist of
the~$q\in\mathcal Q_R'$ with~$(q,D)>R^{1/8}$ or~$v(q)>R^{1/10}$.
In the first case we count multiples of divisors~$h\mid D$ with~$h>R^{1/8}$.
In the second we count multiples of~$v^2$ with~$v>R^{1/10}$.
We obtain
\begin{align*}
 \sum_{q\in\mathcal E_R(P)}\frac1q
 &\le \sum_{\substack{h\mid D\\h>R^{1/8}}}\frac1h\sum_{j\le2R/h}\frac1j
   +\sum_{v>R^{1/10}}\frac1{v^2}\sum_{j\le2R/v^2}\frac1j\\
 &\lesssim J_R\big(R^{-1/8}\tau(D)+R^{-1/10}\big)\lesssim R^{-1/12}.
\end{align*}
In the last step we used~$\tau(D)\le R^{o(1)}$, a consequence of~$D\le R^{O(1)}$.

For~$q$ outside the exceptional set, the product of the prime powers~$p^j\parallel q$ with~$j\ge2$
is at most~$v(q)^3\le R^{3/10}$, since~$j\le3\lfloor j/2\rfloor$ for these~$j$.
Among primes dividing~$q$ exactly once, the product of those which divide~$D$ is at
most~$(q,D)\le R^{1/8}$.
The rest have product
\begin{equation*}
 \prod_{\substack{p\parallel q\\p\nmid D}}p
 \ge qR^{-3/10-1/8}>R^{23/40}/J_R^2\ge R^{1/2}
\end{equation*}
for sufficiently large~$R$.
Each such~$p$ satisfies~$p>p_0$,~$p\nmid d_0$ and~$p\nmid a$.
Thus~$P_p=d_0^{-1}P_*\bmod p$ is well defined and nonconstant.
Take~$\mathcal P$ to be this entire set of primes.
Then
\begin{equation}\label{eq:goodproduct}
 d=\prod_{p\in\mathcal P}p\ge R^{1/2},\qquad
 \sqrt d\ge R^{1/4}\ge R^{\alpha_0}.
\end{equation}
Also~$(d,q/d)=1$ since each~$p\in\mathcal P$ divides~$q$ exactly once.

Write~$L=q/d$ and identify~$\Z_q^4$ with~$Y$ for~$Z=\Z_L^4$ by the Chinese
remainder theorem. For~$x\in E$ write~$x_d=(x\bmod p)_{p\in\mathcal P}$,
$x_L=x\bmod L$ and~$r_L(x)=r(x)\bmod L$.
At each~$p\in\mathcal P$, \eqref{eq:selectorcompat} forces~$r(x)\bmod p=P_p(x\bmod p)$.
Thus we may first apply~$V=(\bigotimes_{p\in\mathcal P}V_{p,P_p})\otimes I_Z$ to~$F$.
In this order the joint level sets in~\eqref{eq:massprod} measure the mass of~$F$ itself.
Apply~$\mathcal V_L$ in the remaining variable, keeping every output residue
modulo~$L$ until the last step. By~\eqref{eq:vcrt},
\begin{equation*}
 \mathcal V_q F(x,r(x))=\big[(I\otimes\mathcal V_L)VF\big](x_d,x_L,r_L(x))
 \qquad(x\in E),
\end{equation*}
where~$I$ acts on the coordinates indexed by~$\mathcal P$.
The pair~$(x_d,x_L)$ determines~$x$ uniquely, so restricting to these triples
only deletes terms from the squared norm. By~\eqref{eq:finiteVnorm},
\begin{equation*}
 \sum_{x\in E}|\mathcal V_q F(x,r(x))|^2
 \le \|(I\otimes\mathcal V_L)VF\|_2^2\le16\|VF\|_2^2.
\end{equation*}
In particular,~$r_L(x)$ may depend on all coordinates of~$x$, and~$d_0$ need
only be invertible modulo the primes dividing~$d$.

For any~$\mathcal I$ as in~\eqref{eq:massprod}, let~$e=\prod_{p\in\mathcal I}p\ge\sqrt d$.
The simultaneous equalities~$P_p(y_p)=s_p$ for~$p\in\mathcal I$ are equivalent to the single
congruence~$P_*(y)\equiv s\pmod e$, where~$s\bmod e$ is specified by~$s\equiv d_0s_p\pmod p$.
In particular~$M_d(F)\le m_q(F)$ by~\eqref{eq:goodproduct}.
For nonzero~$F$, Jensen's inequality as in~\eqref{eq:power} and the estimate~\eqref{eq:prodpower}
now give
\begin{equation*}
 \left(\frac{\|VF\|_2}{\|F\|_2}\right)^{162}
 \le\frac{\langle(V^*V)^k F,F\rangle}{\|F\|_2^2}
 \le C^{|\mathcal P|}\left(R^{-\alpha_0}+\frac{m_q(F)}{\|F\|_2}\right).
\end{equation*}
Here~$2k=162$ and~$d^{-1/2}\le R^{-1/4}$. For any fixed~$C\ge1$,
\begin{equation*}
 C^{|\mathcal P|}\le\tau(q)^{\log_2 C}\le R^{o(1)},
\end{equation*}
since~$2^{|\mathcal P|}\le\tau(q)$ and~$q\le2R$.
Taking the~$162$nd root and including the norm bound for~$\mathcal V_{q/d}$
gives~\eqref{eq:composite}.
Both sides vanish for~$F=0$.
\end{proof}

\subsection{From congruences to integer level sets}\label{sec:levelsets}

Let~$R\in\D$,~$R\ge4$,~$j\in\Z^4$,~$B=B_{R,j}$ and~$b=Rj$.
Recall that~$B^*=(B+[-3R,3R]^4)\cap\Z^4$.
Take~$E\subseteq B$ and a nonconstant polynomial with rational coefficients
\begin{equation*}
 P(v)=v^{\mathsf T}A v+\ell\cdot v+c
\end{equation*}
satisfying~\eqref{eq:height} and the common denominator condition in
Proposition~\ref{prop:classification}.
Write~$P_*=d_0 P$ as in~\eqref{eq:Pstar}.
Suppose that~$n_x=P(x-b)\in\mathcal N_R$ for~$x\in E$.

The congruence class attaining the maximum in~\eqref{eq:mq} can vary with~$q$.
We control its mass on average over~$q$ by considering pairs~$y,z\in B^*$.
When~$P_*(y-b)\ne P_*(z-b)$, every modulus for which these values agree divides a fixed nonzero
integer.
When they are equal, we use the mass on their common integer level set.

\needspace{9\baselineskip}
\begin{prop}\label{prop:intlevels}
Let~$R$ be sufficiently large and let~$F\in\ell^2(\Z^4)$ be supported in~$B^*$.
If~$M>0$ satisfies
\begin{equation}\label{eq:realmass}
 \|F\|_2\le M,\qquad
 \max_{s\in\Z}\sum_{\substack{y\in B^*\\P_*(y-b)=s}}|F(y)|^2\le R^{-1/8}M^2,
\end{equation}
then
\begin{equation}\label{eq:intlevels}
 \left(\sum_{x\in E}
 \left|\kappa_R\sum_{Q_R<q\le2R}\mathcal D_{R,q,n_x}F(x)\right|^2\right)^{1/2}
 \lesssim R^{-1/6000}M.
\end{equation}
The bound is uniform in~$E,P,F,M$ under these assumptions.
\end{prop}

In the application~$F$ will be the truncation~$G_{B,\alpha}^{\le}$, whereas~$M=M_B$ measures the
full~$\ell^2$ norm of~$G_B$.
This is why we allow~$M$ to exceed~$\|F\|_2$.

\begin{proof}
After replacing~$x,y$ by~$x-b,y-b$ and~$F$ by~$y\mapsto F(y+b)$, we may assume~$b=0$.
To prove~\eqref{eq:intlevels} we first average the fourth powers of the norms on congruence classes.
We then apply Proposition~\ref{prop:composite} on each block and sum the estimates over~$q$.
With~$\alpha_0=1/8$, put for~$q\in\mathcal Q_R'$
\begin{equation*}
 \mathfrak m_q=\max_{\substack{e\mid q\\e\ge R^{\alpha_0}}}
     \ \max_{s\in\Z_e}\left(\sum_{\substack{y\in B^*\\P_*(y)\equiv s\bmod e}}
                         |F(y)|^2\right)^{1/2},
\end{equation*}
taking the maximum to be zero if there is no such divisor. We shall prove
\begin{align}
 \sum_{q\in\mathcal Q_R'}\frac{\mathfrak m_q^4}{q}
 &\le R^{-\alpha_0+o(1)}M^4,\label{eq:mqfour}\\
 \|\mathcal D_{R,q,n_x}F(x)\|_{\ell^2(x\in E)}
 &\le R^{o(1)}\frac{R}{q^2}M
      \left(R^{-\alpha_0}+\mathfrak m_q/M\right)^{1/162}.\label{eq:mqtransfer}
\end{align}
Estimate~\eqref{eq:mqtransfer} holds for~$q\in\mathcal Q_R'\setminus\mathcal E_R(P)$,
where~$\mathcal E_R(P)$ is the exceptional set of Proposition~\ref{prop:composite}.
For~$q\in\mathcal E_R(P)$ we shall use~\eqref{eq:Done}.
Here~$\mathfrak m_q$ measures the mass of~$F$ on the lattice, whereas~\eqref{eq:mq} applies
to functions on~$\Z_q^4$.

To prove~\eqref{eq:mqfour}, for each~$q$ with~$\mathfrak m_q>0$ fix a divisor~$e$ and a residue~$s$
attaining the maximum.
Every pair~$y,z$ occurring in the expansion of~$\mathfrak m_q^4$ satisfies~$e\mid P_*(y)-P_*(z)$.
Dropping the choice of~$s$ and retaining only the existence of such an~$e$ gives
\begin{equation}\label{eq:mqpair}
 \sum_{q\in\mathcal Q_R'}\frac{\mathfrak m_q^4}{q}
 \le\sum_{y,z\in B^*}|F(y)|^2|F(z)|^2
 \sum_{\substack{q\in\mathcal Q_R'\\
       \exists e\mid q,\ e\ge R^{\alpha_0},\ e\mid P_*(y)-P_*(z)}}\frac1q.
\end{equation}
If~$P_*(y)=P_*(z)$, the inner sum is at most~$C(1+\log J_R)$.
Grouping these pairs by their common value, we have by~\eqref{eq:realmass}
\begin{equation*}
 \sum_{s\in\Z}\left(\sum_{y\in B^*:P_*(y)=s}|F(y)|^2\right)^2
 \le R^{-1/8}M^2\|F\|_2^2\le R^{-1/8}M^4.
\end{equation*}
If~$D=|P_*(y)-P_*(z)|>0$, then~$D$ is a positive integer of size at most~$R^{O(1)}$,
by~\eqref{eq:height},~$d_0\le H^C$ and~$|y|_\infty,|z|_\infty\le4R$.
For each possible divisor~$e$ of~$D$ count all multiples of~$e$ up to~$2R$.
This bounds the inner sum of~\eqref{eq:mqpair} by
\begin{equation*}
 \sum_{\substack{e\mid D\\ e\ge R^{\alpha_0}}}\frac1e\sum_{l\le2R/e}\frac1l
 \lesssim J_R R^{-\alpha_0}\tau(D)\le R^{-\alpha_0+o(1)}.
\end{equation*}
Summing the weights~$|F(y)|^2|F(z)|^2$ over all pairs gives~$\|F\|_2^4\le M^4$.
Since~$1+\log J_R=R^{o(1)}$ and~$\alpha_0=1/8$, the contributions from equal and unequal values
of~$P_*$ give~\eqref{eq:mqfour}.

To prove~\eqref{eq:mqtransfer}, fix~$q\in\mathcal Q_R'\setminus\mathcal E_R(P)$.
In Lemma~\ref{lem:transfer} take a block~$I\subseteq B^*$, a phase~$\theta:I\to\C$
with~$|\theta|=1$, and a block~$E'\subseteq E$.
The projection modulo~$q$ is injective on~$I$ and preserves~$P_*(y)\bmod e$ for every~$e\mid q$.
For any such~$e\ge R^{\alpha_0}$ and~$s\in\Z_e$, the phase disappears on
taking absolute values, so
\begin{equation*}
 \big\|F_{I,\theta}\ind_{\{P_*\equiv s\bmod e\}}\big\|_2^2
 =\sum_{\substack{y\in I\\P_*(y)\equiv s\bmod e}}|F(y)|^2
 \le\mathfrak m_q^2.
\end{equation*}
Also~$\|F_{I,\theta}\|_2=\|F\ind_I\|_2$. Hence
\begin{equation*}
 \|F_{I,\theta}\|_2\le M,\qquad m_q(F_{I,\theta})\le \mathfrak m_q,
\end{equation*}
where~$m_q(F_{I,\theta})$ is defined by~\eqref{eq:mq}.
On~$E'$ the identity~$d_0 n_x=P_*(x)$ implies~\eqref{eq:selectorcompat} for the
map~$\bar x\mapsto\bar n_x$, well defined by injectivity on that block.
By~\eqref{eq:composite}, we may take in~\eqref{eq:finiteinput}
\begin{equation*}
 K=R^{o(1)} M^{1-1/162}\big(R^{-\alpha_0}M+\mathfrak m_q\big)^{1/162}
 =R^{o(1)} M\left(R^{-\alpha_0}+\mathfrak m_q/M\right)^{1/162}.
\end{equation*}
This bound holds for all blocks and phases. Since~$q>Q_R=R/J_R^2$, we can apply
\eqref{eq:transfer} and use
\begin{equation*}
 \frac1q\left(\frac Rq\right)^3
 =\frac R{q^2}\left(\frac Rq\right)^2\le J_R^4\frac R{q^2},\qquad J_R^4=R^{o(1)},
\end{equation*}
to get~\eqref{eq:mqtransfer}.

It remains to sum in~$q$.
For~$q\in\mathcal E_R(P)$, \eqref{eq:Done} and~\eqref{eq:badq} give
\begin{equation*}
 \sum_{q\in\mathcal E_R(P)}
 \|\mathcal D_{R,q,n_x}F(x)\|_{\ell^2(x\in E)}
 \lesssim R^{-1/12} M.
\end{equation*}
In~\eqref{eq:mqtransfer} use~$R/q\le J_R^2$ and~$(a+b)^{1/162}\le a^{1/162}+b^{1/162}$ for
nonnegative~$a,b$.
The only sum requiring a further estimate is bounded by H\"older's inequality with measure~$1/q$
on~$\mathcal Q_R'$,
\begin{align*}
 \sum_{q\in\mathcal Q_R'}\frac1q \left(\frac{\mathfrak m_q}{M}\right)^{1/162}
 &\le \left(\sum_{q\in\mathcal Q_R'}\frac1q\right)^{1-1/648}
       \left(\sum_{q\in\mathcal Q_R'}\frac{\mathfrak m_q^4}{q M^4}\right)^{1/648}\\
 &\le R^{-\alpha_0/648+o(1)},
\end{align*}
using~\eqref{eq:mqfour} and~$\sum_{q\in\mathcal Q_R'}1/q\lesssim1+\log J_R$.
The exponent~$648$ is~$4\cdot162$ because we have a fourth moment and need the power~$1/162$.
Summing the right side of~\eqref{eq:mqtransfer} thus costs at most
\begin{equation*}
 R^{o(1)}\big(R^{-\alpha_0/162}+R^{-\alpha_0/648}\big)M
 \le C R^{-1/6000}M,
\end{equation*}
since~$\alpha_0/648=1/5184>1/6000$.
The triangle inequality in~$\ell^2(E)$ and the boundedness of~$\kappa_R$ now
give~\eqref{eq:intlevels}.
\end{proof}

\subsection{The constant polynomial case}\label{sec:constant}

For constant~$P$, a single level set carries all of~$\|f\|_2^2$.
The choice of squared radius is now independent of the centre, so we can estimate the Fourier
multiplier of~$T_{R,n}$ using a fourth moment bound for Kloosterman sums.

\begin{lemma}\label{lem:constant}
For all sufficiently large~$R\in\D$, every~$n\in\mathcal N_R$, every box~$B=B_{R,j}$ and every
function~$f:\Z^4\to\C$ supported in~$B^*$,
\begin{equation}\label{eq:constant}
 \|T_{R,n} f\|_{\ell^2(B)}\lesssim R^{-1/12}\|f\|_2.
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the finite group operator at a prime, then combine the estimates over the primes
dividing~$q$ exactly once.
Let~$p$ be an odd prime with~$p\nmid n$.
By~\eqref{eq:finiteV} and~\eqref{eq:oddG} the operator~$F\mapsto\mathcal V_p F(\cdot,n\bmod p)$ has
multiplier~$p^{-1}K_p(-n,-Q(\xi)/4)$ at frequency~$\xi\in\mathbb F_p^4$, where
\begin{equation*}
 K_p(s,t)=\sum_{a\in\mathbb F_p^\times} e_p(sa+t/a),\qquad s,t\in\mathbb F_p.
\end{equation*}
In the multiplier above,~$s=-n$ is nonzero since~$p\nmid n$.
To exploit this, apply orthogonality in~$s$ and~$t$ to obtain
\begin{align*}
 \sum_{s,t\in\mathbb F_p}|K_p(s,t)|^4
 &=p^2\#\big\{(a,b,c,d)\in(\mathbb F_p^\times)^4:
            a+b=c+d,\\
 &\hspace{53mm}a^{-1}+b^{-1}=c^{-1}+d^{-1}\big\}\\
 &\le3p^4.
\end{align*}
Indeed, when~$a+b=0$, a choice of~$a,c$ determines the other two entries.
When~$a+b\ne0$, the equality of reciprocal sums yields~$ab=cd$.
Given~$a,b$ this leaves at most two ordered pairs~$(c,d)$, as they have prescribed sum and product.
The number of quadruples is therefore at most~$3(p-1)^2$.

For every~$u\in\mathbb F_p^\times$ one has~$K_p(su,t/u)=K_p(s,t)$ by change of variable.
When~$s\ne0$ this gives~$p-1$ distinct parameter pairs with the same value, so
\begin{equation*}
 |K_p(s,t)|\le (3p^4/(p-1))^{1/4}\lesssim p^{3/4}.
\end{equation*}
Plancherel now gives an operator norm at most~$C p^{-1/4}$ for the fixed squared radius~$n\bmod p$.

Return to~$q\in\mathcal Q'_R$.
In the divisor count used for~\eqref{eq:badq} take~$D=2n$, with~$1\le D\le8R^2$.
As before let~$v(q)$ be the square root of the largest square dividing~$q$.
Denote by~$\mathcal E_R(n)$ the denominators in~$\mathcal Q'_R$ with~$(q,D)>R^{1/8}$
or~$v(q)>R^{1/10}$.
Counting multiples of large divisors of~$2n$ and multiples of large squares
as in~\eqref{eq:badq}, we obtain
\begin{equation*}
 \sum_{q\in\mathcal E_R(n)}\frac1q
 \lesssim J_R\big(R^{-1/8}\tau(2n)+R^{-1/10}\big)\lesssim R^{-1/12}.
\end{equation*}
For~$q\in\mathcal Q_R'\setminus\mathcal E_R(n)$, the product of the prime
powers~$p^j\parallel q$ with~$j\ge2$ is at most~$v(q)^3$. The primes dividing~$q$
exactly once that also divide~$2n$ have product at most~$(q,2n)$.
Thus, as in~\eqref{eq:goodproduct},
\begin{equation*}
 d(q):=\prod_{\substack{p\parallel q\\p\nmid 2n}}p
 \ge\frac{q}{v(q)^3(q,2n)}
 >\frac{R^{23/40}}{J_R^2}\ge R^{1/2}.
\end{equation*}
Fixing~$n\bmod q$ fixes the residue on each factor in~\eqref{eq:vcrt}.
For each~$p\mid d(q)$ we have~$p>2$ and~$p\nmid n$, so the norm on this
factor is at most~$C p^{-1/4}$. On the remaining factor~$q/d(q)$, restriction
to this residue has norm at most the full output bound~$4$ in~\eqref{eq:finiteVnorm}.
Applying these estimates in successive coordinates bounds the norm of
$F\mapsto\mathcal V_q F(\cdot,n\bmod q)$ by
\begin{equation*}
 4\prod_{p\mid d(q)}(C p^{-1/4})\le R^{-1/8+o(1)},
\end{equation*}
since the product of the constant factors is at most a fixed power of~$\tau(q)$.
For every block~$I$ and phase~$\theta$ in Lemma~\ref{lem:transfer}, we
have~$\|f_{I,\theta}\|_2=\|f\ind_I\|_2\le\|f\|_2$.
We may take~$K=R^{-1/8+o(1)}\|f\|_2$ there and obtain
\begin{equation*}
 \sum_{q\in\mathcal Q_R'\setminus\mathcal E_R(n)}
 \|\mathcal D_{R,q,n} f\|_{\ell^2(B)}
 \lesssim R^{-1/8+o(1)}\|f\|_2
        \sum_{q>Q_R}\frac{R^3}{q^4}
 \lesssim R^{-1/8+o(1)} J_R^6\|f\|_2.
\end{equation*}
For the exceptional denominators use~\eqref{eq:Done}, at a total cost of at
most~$C R^{-1/12}\|f\|_2$.
Since~$J_R^6=R^{o(1)}$ and~$\kappa_R\lesssim1$, the triangle inequality in~$\ell^2(B)$
and~\eqref{eq:Dsplit} give~\eqref{eq:constant}.
\end{proof}

\section{Lattice point counts and the polynomial estimate}\label{sec:geometry}

For nonconstant~$P$, the proof of Proposition~\ref{prop:polynorm} requires two
lattice point counts. After translation, these control~$|T_{R,n_x}G_{\le}(x)|$
and~$A_{n_x}G_>'(x)$, as outlined in~\S\ref{sec:polynomialchoices}
(see~\eqref{eq:twoinputs} below).
Let~$P(v)=v^{\mathsf T}Av+\ell\cdot v+c$ with~$A$ symmetric and rational, and let~$d_0$ be a common
denominator as in Proposition~\ref{prop:classification}.
For~$B=B_{R,j}$ with~$b=Rj$ we need to count the solutions of
\begin{align*}
 P(y-b)&=s/d_0 &&(y\in B^*,\ \text{fixed }s\in\Z),\\
 Q(x-y)-P(x-b)&=0 &&(x\in B,\ \text{fixed }y\in\Z^4).
\end{align*}
The first count controls the mass of~$G_{B,\alpha}^{\le}$ on each level set in
Proposition~\ref{prop:intlevels}.
The second bounds the number of chosen spheres through a point in the support of~$G_{B,\alpha}^>$.
The quadratic parts have matrices~$A$ and~$I-A$, respectively.
If~$A$ has at least two positive eigenvalues, the first count permits a high
truncation threshold. Otherwise~$I-A$ has at least three positive eigenvalues,
and the stronger bound for the second count allows us to lower the threshold.

When~$I-A$ has rank one or is indefinite of rank two, the exceptional points~$y$
in~\S\ref{sec:incidences} lie in an affine subspace of dimension at most two.
Each chosen sphere meets this subspace in at most two points or in a circle.
We begin by counting lattice points on such circles.

\subsection{Binary forms and circles}

\begin{lemma}\label{lem:circle}
For all positive integers~$D,N$,
\begin{equation}\label{eq:binary}
 \#\{(a,b)\in\Z^2:a^2+Db^2=N\}\lesssim\tau(N)^2.
\end{equation}
For every~$\theta>0$ there is a constant~$C_\theta$ such that for every~$R\ge2$, every
cube~$B_0\subseteq\R^4$ of side~$8R$ and every Euclidean circle~$\Sigma$ of positive radius in an
affine two-plane in~$\R^4$,
\begin{equation}\label{eq:circle}
 |\Sigma\cap B_0\cap\Z^4|\le C_\theta R^\theta.
\end{equation}
\end{lemma}

\begin{proof}
We first prove~\eqref{eq:binary} and then reduce~\eqref{eq:circle} to it by choosing two integer
vectors in the plane of the circle.
Write~$D=D_0s^2$ with~$D_0,s\in\N$ and~$D_0$ squarefree.
The injection~$(a,b)\mapsto(a,sb)$ reduces~\eqref{eq:binary} to squarefree~$D$.
Group the solutions by the positive gcd~$l=(a,b)$ and divide both coordinates by~$l$.
It suffices to count the primitive solutions of~$a^2+Db^2=n$ with~$n=N/l^2$.

For~$n=1$ there are at most four solutions.
Suppose~$n>1$.
If a prime divided both~$b$ and~$n$, it would also divide~$a$.
Thus~$b$ is invertible modulo~$n$ and each primitive solution gives a root
\begin{equation*}
 r\equiv a b^{-1}\pmod n,\qquad r^2\equiv-D\pmod n.
\end{equation*}
For an odd prime~$p\nmid D$ there are at most two roots modulo~$p$ and each is simple.
For~$j\ge1$ a lift of a root~$r$ modulo~$p^j$ has the form~$r+tp^j$.
Expanding the square, the condition for a lift modulo~$p^{j+1}$ is
\begin{equation*}
 \frac{r^2+D}{p^j}+2rt\equiv0\pmod p.
\end{equation*}
Here~$r$ is an integer representative of the root. Since~$2r\not\equiv0\pmod p$,
this determines~$t\bmod p$ uniquely.

For any prime~$p\mid D$ there is just the zero root modulo~$p$ and there are no roots modulo~$p^2$,
by squarefreeness.
For odd~$D$ there are at most four roots modulo~$2^j$.
Indeed, given one odd root~$r_0$, any other root satisfies~$2^j\mid(r-r_0)(r+r_0)$.
The two factors are even and their difference~$2r_0$ is not divisible by four.
Thus one factor is exactly divisible by~$2$, and for~$j\ge2$ the other is divisible
by~$2^{j-1}$. Each of the classes~$\pm r_0\bmod 2^{j-1}$ gives at most two
classes modulo~$2^j$. By the Chinese remainder theorem the root counts multiply.
Each odd prime power~$p^j\parallel n$ contributes at most~$2\le j+1$ choices,
so there are at most~$4\tau(n)$ roots modulo~$n$.

For two solutions~$(a,b),(a',b')$ giving the same root we have~$n\mid ab'-a'b$.
The vectors~$(a,\sqrt D b)$ and~$(a',\sqrt D b')$ have length~$\sqrt n$, which gives
\begin{equation*}
 \sqrt D\,|ab'-a'b|\le n.
\end{equation*}
If~$ab'-a'b$ is nonzero, its modulus is at least~$n$ by divisibility.
This forces~$D=1$ and equality in the area bound, so the two vectors are
perpendicular. If~$ab'-a'b=0$, they are parallel.
For fixed length and a fixed first vector this leaves at most four possibilities for the second.
Summing over~$l^2\mid N$ and using~$\tau(N/l^2)\le\tau(N)$ proves~\eqref{eq:binary}.

To prove~\eqref{eq:circle}, we may assume that~$\Sigma\cap B_0$ contains at least three distinct
integer points.
Translate one to the origin and denote two others by~$u,v\in\Z^4$.
These vectors are linearly independent and have length~$O(R)$.
Set~$A=Q(u)$,~$B=u\cdot v$,~$C=Q(v)$ and~$D=AC-B^2>0$.
The centre~$c$ in the plane spanned by~$u,v$ satisfies~$2c\cdot u=A$,~$2c\cdot v=C$.
Inverting the Gram matrix gives
\begin{equation*}
 2Dc=(AC-BC)u+(AC-AB)v.
\end{equation*}
For any integer point~$z$ on the translated circle, inverting the same Gram
matrix for its coordinates gives
\begin{equation*}
 Dz=\big(C(z\cdot u)-B(z\cdot v)\big)u+
     \big(A(z\cdot v)-B(z\cdot u)\big)v.
\end{equation*}
Since~$z\cdot u,z\cdot v\in\Z$, both~$Dz$ and~$2Dc$ lie in~$\Z u+\Z v$.
Consequently
\begin{equation*}
 2D(z-c)=a u+b v,\qquad a,b\in\Z.
\end{equation*}
Taking squared norms gives~$Aa^2+2Bab+Cb^2=Q(2Dc)$, since the circle passes
through zero and hence~$|z-c|=|c|$. Multiply by~$A$ and complete the square:
\begin{equation*}
 (Aa+Bb)^2+D b^2=A\,Q(2Dc).
\end{equation*}
Set~$N=A\,Q(2Dc)$.
Since~$A,B,C$ are integers of size~$O(R^2)$ and~$|u|,|v|=O(R)$, the formula for~$2Dc$
gives~$|2Dc|=O(R^5)$.
Thus~$N$ is a positive integer with~$N\lesssim R^{12}$.
Each pair~$(Aa+Bb,b)$ determines~$a,b$ and hence~$z$.
By~\eqref{eq:binary},
\[
 |\Sigma\cap B_0\cap\Z^4|\lesssim\tau(N)^2
 \lesssim_\theta N^{\theta/12}\lesssim_\theta R^\theta.
\]
This proves~\eqref{eq:circle} uniformly in the centre and radius of~$\Sigma$.
\end{proof}

\subsection{Quadratic forms with at least two positive eigenvalues}

For a rational number~$a=u/v$ in lowest terms with~$u\in\Z$ and~$v\in\N$, its height will
mean~$\max(|u|,v)$.
The sum, difference, product or quotient with nonzero divisor of two numbers of height at most~$H_1$
has height at most~$2H_1^2$, by clearing denominators.
A bounded number of these operations therefore preserves the conditions of height~$R^{o(1)}$ and of
height~$R^{O(1)}$, respectively.

\begin{lemma}\label{lem:positives}
Let~$R\ge2$ and let~$D$ be a rational symmetric~$4\times4$ matrix with entries of height~$R^{o(1)}$
and at least two positive eigenvalues, counted with multiplicity.
Let~$u\in\Q^4$ and~$a\in\Q$ have entries of height~$R^{O(1)}$.
Then
\begin{equation}\label{eq:positives}
 \#\{z\in\Z^4:|z|_\infty\le4R,\ z^{\mathsf T}D z+u\cdot z+a=0\}
 \le R^{2+o(1)}.
\end{equation}
The bound is uniform for families satisfying the indicated height bounds uniformly.
\end{lemma}

\begin{proof}
To prove~\eqref{eq:positives}, we diagonalise the quadratic part over~$\Q$.
After fixing two of the new coordinates, we shall apply~\eqref{eq:binary} to the two positive
squares that remain.
Write~$e_1,\dots,e_4$ for the standard basis of~$\Q^4$.
If a diagonal entry is nonzero, move it to the first position.
If all diagonal entries vanish but~$D_{ij}\ne0$, then the form takes the value~$2D_{ij}$
at~$e_i+e_j$.
Replace~$e_i$ by this sum, retaining the other basis vectors, and use the new vector first.
Once the first diagonal coefficient is~$c_1\ne0$, let~$b_j$ be the entry in position~$(1,j)$ in the
new matrix.
Subtract~$b_j/c_1$ times the first basis vector from basis vector~$j$ for each~$j>1$.
This eliminates all the mixed terms involving the first variable.
Continue on the remaining matrix until it is zero or no variables remain.

This produces an invertible rational matrix~$U$ with~$U^{\mathsf T} D U$ diagonal.
The number of operations is bounded absolutely.
The entries of~$U$ and, by the cofactor formula, of~$U^{-1}$ thus have height~$R^{o(1)}$.
The construction so far works for any rational symmetric~$D$.
An invertible real change of basis preserves the maximal dimension of a subspace on which the form
is positive definite, which equals the number of positive eigenvalues.
Under the hypothesis of the lemma we may therefore put two positive coefficients first.

Take a positive common denominator~$d\le R^{o(1)}$ for the entries of~$U^{-1}$ and set~$w=dU^{-1}z$.
This sends distinct integer solutions to distinct~$w\in\Z^4$ with~$|w|_\infty\le R^{1+o(1)}$.
Substitute~$z=Uw/d$.
After fixing~$w_3,w_4$ and multiplying through by a positive common denominator, the equation
becomes
\begin{equation*}
 a_1 w_1^2+a_2 w_2^2+b_1 w_1+b_2 w_2+c=0,
 \qquad a_1,a_2\in\N,\quad b_1,b_2,c\in\Z.
\end{equation*}
Each rational coefficient before clearing denominators is obtained by a bounded
number of operations on numbers of height~$R^{O(1)}$, including the fixed integers
$w_3,w_4$. Taking the product of their denominators therefore gives integer
coefficients of size~$R^{O(1)}$, uniformly in~$w_3,w_4$. Multiplying the equation
by~$4a_1a_2^2$ and completing the two squares gives
\begin{equation*}
 \big(a_2(2a_1w_1+b_1)\big)^2
  +a_1a_2(2a_2w_2+b_2)^2
 =a_2^2b_1^2+a_1a_2b_2^2-4a_1a_2^2 c.
\end{equation*}
The two integers~$a_2(2a_1w_1+b_1)$ and~$2a_2w_2+b_2$ determine~$w_1,w_2$.
A negative right side gives no solutions, and a zero right side gives at most one.
For a positive right side~$N$ we have at most~$C\tau(N)^2\le R^{o(1)}$ solutions
by~\eqref{eq:binary}.
There are at most~$R^{2+o(1)}$ choices for~$w_3,w_4$.
This proves~\eqref{eq:positives}.
\end{proof}

\subsection{The choice of truncation}\label{sec:high}

Recall that~$n_x=P(x-b)$ and that~$W_{B,n_x}F(x)$ is the positive part of~$B_{n_x}F(x)-D_BF(x)$,
with~$D_BF$ defined in~\eqref{eq:db}.
Lemma~\ref{lem:constant} gives the required estimate for constant~$P$.
For nonconstant~$P$ we must choose~$\alpha$ in~\eqref{eq:heightinput} so that~$G_{B,\alpha}^{\le}$
satisfies the level set bound~\eqref{eq:realmass}, while~$\|G_{B,\alpha}^>\|_1$ is small enough to
compensate for the number of spheres through each point.

Fix a sufficiently large~$R\in\D$,~$B=B_{R,j}$ with corner~$b=Rj$, and~$E\subseteq B$.
Suppose for now that the nonconstant polynomial
\begin{equation*}
 P(v)=v^{\mathsf T} A v+\ell\cdot v+c,\qquad A=A^{\mathsf T}\in\Q^{4\times4},\quad \ell\in\Q^4,\quad c\in\Q,
\end{equation*}
satisfies the bounds of Proposition~\ref{prop:classification} and gives~$n_x=P(x-b)\in\mathcal N_R$
on~$E$.
Fix a common denominator~$d_0\in\N$ for its coefficients and the entries of~$A$ as in that
proposition.
Let~$F\in\ell^2(\Z^4)$ be nonnegative with~$M_B=\|G_B\|_2>0$.
Replacing~$x,y$ by~$x-b,y-b$ and~$F$ by~$y\mapsto F(y+b)$, we may work
with~$b=0$,~$B=[0,R)^4\cap\Z^4$ and~$B^*\subseteq[-3R,4R]^4$.

When~$A$ has at least two positive eigenvalues, Lemma~\ref{lem:positives} bounds the size of each
level set in~$B^*$ by~$R^{2+o(1)}$.
This permits a higher truncation threshold.
Otherwise we lower the threshold and use the fact that~$I-A$ has at least three positive eigenvalues
to obtain a stronger count of centres.
Counting eigenvalues with multiplicity, take
\begin{equation}\label{eq:alphachoice}
 \alpha=\begin{cases}
 9/10,& A\text{ has at least two positive eigenvalues},\\
 1/4,& A\text{ has at most one positive eigenvalue}.
 \end{cases}
\end{equation}
Use~\eqref{eq:heightinput} and abbreviate
\begin{equation*}
 G_{\le}=G_{B,\alpha}^{\le},\qquad G_>=G_{B,\alpha}^>,\qquad S=I-A.
\end{equation*}
Here~$I$ is the identity matrix of size four.
For fixed~$y\in B^*$, the centres whose spheres contain~$y$ satisfy
\begin{equation*}
 Q(x-y)-P(x)=x^{\mathsf T}Sx-(2y+\ell)\cdot x+Q(y)-c=0.
\end{equation*}
The polynomial~$Q(x-y)-P(x)$ vanishes identically in~$x$ only if~$S=0$,~$2y+\ell=0$ and~$Q(y)=c$.
In particular there is at most one such~$y$.
If~$S=0$ and~$-\ell/2\in\Z^4$, we may omit the large value there whether or not the constant term
vanishes.
More precisely, define~$G_>':\Z^4\to[0,\infty)$ by
\begin{equation}\label{eq:onedeletion}
 G_>'(y)=
 \begin{cases}
 0,& S=0\ \text{and}\ 2y+\ell=0,\\
 G_>(y),&\text{otherwise}.
 \end{cases}
\end{equation}
For every~$x\in E$,
\begin{equation}\label{eq:bmajorized}
 B_{n_x} F(x)\le A_{n_x}G_{\le}(x)+A_{n_x}G_>'(x).
\end{equation}
Indeed~$x-S_{n_x}\subseteq B^*$. If the point~$y_0=-\ell/2$ is integral and~$S=0$, then
\begin{equation*}
 \ind_{\{Q(x-y_0)=n_x\}}G_>(y_0)
 \le\max_{y\in x-S_{n_x}}F(y).
\end{equation*}
Thus we may keep all the small values, even if~$y_0$ is among them.
In the absence of such a point we use~$B_{n_x}F\le A_{n_x}F$ from~\eqref{eq:removeany}.
This is the only place in the proof where we need the deletion of a summand.

We next isolate the large denominators acting on~$G_{\le}$.
By the support of the kernel in~\eqref{eq:Dkernel} and~$G_{\le}=G_B-G_>$,
\begin{equation*}
 L_{R,n_x}G_{\le}(x)=L_{R,n_x}F(x)-L_{R,n_x}G_>(x)\qquad(x\in E).
\end{equation*}
Thus~$|L_{R,n_x}G_{\le}(x)|\le D_BF(x)$ for either choice of~$\alpha$.
Combining~\eqref{eq:bmajorized} and~\eqref{eq:Dsplit} and taking the positive part in~\eqref{eq:wb},
we obtain
\begin{equation}\label{eq:twoinputs}
 W_{B,n_x}F(x)\le |T_{R,n_x}G_{\le}(x)|+A_{n_x}G_>'(x)\qquad(x\in E).
\end{equation}
We estimate~$T_{R,n_x}G_{\le}(x)$ directly in~$\ell^2(E)$.
For~$A_{n_x}G_>'(x)$ we first estimate the sum over~$E$ and then use the pointwise
bound~\eqref{eq:outsmall} to pass to the sum of squares.

\subsection{The small values on integer level sets}

We check~\eqref{eq:realmass} for~$G_{\le}$ with~$M=M_B$.
Certainly~$\|G_{\le}\|_2\le M_B$.
Write~$P_*=d_0P$.
If~$s\in\Z$ and~$P_*(y)=s$ somewhere in~$B^*$, then~$|s|\le R^{O(1)}$ by~\eqref{eq:height}.
If~$A$ has at least two positive eigenvalues, consider
\begin{equation*}
 y^{\mathsf T}A y+\ell\cdot y+c-s/d_0=0.
\end{equation*}
The entries of~$A$ have size at most~$H^C$ and common denominator~$d_0\le H^C$.
The same denominator clears~$\ell$ and~$c-s/d_0$, whose sizes are at most~$R^{O(1)}$
by~\eqref{eq:height} and the bound on~$|s|$.
Lemma~\ref{lem:positives} therefore gives at most~$R^{2+o(1)}$ solutions to this equation in~$B^*$.

When~$A$ has at most one positive eigenvalue, we use that~$P_*-s$ is a nonzero polynomial of degree
at most two.
The zero count at the start of the proof of Lemma~\ref{lem:ratmaps} gives at most~$C R^3$ solutions
in the same box.

Combine the respective counts with~\eqref{eq:alphachoice}.
The exponents are~$2-4+2(9/10)=-1/5$ and~$3-4+2(1/4)=-1/2$, so for large~$R$ we obtain
\begin{align*}
 \sum_{y\in B^*:P_*(y)=s}|G_{\le}(y)|^2
 &\le \#\{y\in B^*:P_*(y)=s\} M_B^2 R^{-4+2\alpha}\\
 &\le M_B^2\max\{R^{-1/5+o(1)},C R^{-1/2}\}
 \le R^{-1/8}M_B^2.
\end{align*}
Proposition~\ref{prop:intlevels} therefore gives
\begin{equation}\label{eq:polysmall}
 \left(\sum_{x\in E}|T_{R,n_x}G_{\le}(x)|^2\right)^{1/2}
 \lesssim R^{-1/6000}M_B.
\end{equation}

\subsection{The large values and the incidence count}\label{sec:incidences}

For the second term of~\eqref{eq:twoinputs} we prove the first moment bound
\begin{equation}\label{eq:polyhigh}
 \sum_{x\in E} A_{n_x}G_>'(x)\le R^{7/4+o(1)}M_B.
\end{equation}
For~$y\in B^*$ let
\begin{equation}\label{eq:iy}
 I_y=\#\{x\in E: x^{\mathsf T}Sx-(2y+\ell)\cdot x+Q(y)-c=0\}.
\end{equation}
This counts exactly the centres~$x\in E$ with~$y\in x-S_{n_x}$.
Interchange the sums in~$x$ and~$y$ and use~$r_4(n_x)\ge8R^2$ by~\eqref{eq:jacobi}.
Using~\eqref{eq:heightinput} to bound the norms of~$G_>^\prime$, we obtain
\begin{align}
 \sum_{x\in E} A_{n_x}G_>'(x)
 &\le\frac1{8R^2}\sum_{y\in B^*} I_y G_>'(y),\label{eq:highstart}\\
 \|G_>'\|_1&\le\|G_>\|_1\le R^{2-\alpha} M_B,
 \qquad \|G_>'\|_2\le M_B.\label{eq:highnorms}
\end{align}
Indeed, on the support of~$G_>$ we have~$G_>(y)\le R^{2-\alpha} M_B^{-1}G_B(y)^2$,
and~$\|G_B\|_2=M_B$.
We use~$\|G_>'\|_1$ where~$I_y$ is small.
On exceptional sets where many spheres meet, we combine~$\|G_>'\|_2$ with Cauchy--Schwarz.
To see the count we need, suppose~$I_y\le R^{\beta+o(1)}$ on a subset~$Y\subseteq B^*$.
Its contribution to~\eqref{eq:highstart} is at most
\begin{equation*}
 \frac1{8R^2}\sum_{y\in Y} I_yG_>'(y)
 \le R^{\beta-2+o(1)}\|G_>'\|_1
 \le R^{\beta-\alpha+o(1)}M_B.
\end{equation*}
Thus~$\beta=2$ suffices for either truncation. When~$\alpha=9/10$ we can also
use~$\beta=5/2$, since~$5/2-9/10=8/5<7/4$.
We distinguish three cases according to the eigenvalues of~$S$.

\emph{Two eigenvalues of the same sign.}
Suppose~$S$ or~$-S$ has at least two positive eigenvalues.
For a fixed~$y$ apply Lemma~\ref{lem:positives} to the equation in~\eqref{eq:iy}, changing its sign
if necessary.
The matrix entries have height~$R^{o(1)}$ by~\eqref{eq:height} and the common denominator bound.
Since~$|y|_\infty\le4R$, the remaining coefficients have height~$R^{O(1)}$ uniformly in~$y$.
Thus~$I_y\le R^{2+o(1)}$, and~\eqref{eq:highnorms} bounds the right side of~\eqref{eq:highstart} by
\begin{equation*}
 R^{o(1)} R^{2-\alpha}M_B\le R^{7/4+o(1)}M_B.
\end{equation*}
This covers every~$A$ with at most one positive eigenvalue.
In fact~$I-A$ then has at least three eigenvalues greater than or equal to one.
In both remaining cases~$\alpha=9/10$.

\emph{Rank one or indefinite rank two.}
Suppose~$S\ne0$ has at most one strictly positive and at most one strictly negative eigenvalue.
To improve on the bound~$I_y\lesssim R^3$, we look for a direction in~$\ker S$ in which the linear
term varies.
This direction exists precisely outside the set
\begin{equation*}
 \mathcal Y=\{y\in B^*:2y+\ell\in\operatorname{im}S\},
 \qquad \operatorname{im}S=\{S v:v\in\R^4\}.
\end{equation*}
Indeed, the symmetry of~$S$ gives~$\operatorname{im}S=(\ker S)^\perp$.
We split the sum in~\eqref{eq:highstart}:
\[
 \sum_{y\in B^*} I_y G_>'(y)
 =\sum_{y\in\mathcal Y}I_y G_>'(y)
  +\sum_{y\in B^*\setminus\mathcal Y}I_y G_>'(y).
\]

The exceptional points~$y\in\mathcal Y$ lie in the affine space~$-\ell/2+\operatorname{im}S$, of
dimension at most two.
For a fixed~$x\in E$, the intersection of its sphere with this affine space is a circle or has at
most two points.
Since~$B^*$ lies in a cube of side~$8R$, Lemma~\ref{lem:circle} and~\eqref{eq:circle} give
\begin{equation*}
 \sum_{y\in\mathcal Y}I_y
 =\sum_{x\in E}\#\{y\in\mathcal Y:Q(x-y)=n_x\}
 \le R^{o(1)} |E|\le R^{4+o(1)}.
\end{equation*}
On the other hand,~$S$ is symmetric and nonzero, so for each~$y$ the equation in~\eqref{eq:iy} is a
nonzero polynomial equation.
The polynomial zero count gives~$I_y\lesssim R^3$ and hence
\begin{equation*}
 \sum_{y\in\mathcal Y} I_y^2\le \big(\sup_{y\in B^*}I_y\big)
                                  \sum_{y\in\mathcal Y} I_y
                        \le R^{7+o(1)}.
\end{equation*}
Cauchy--Schwarz now gives
\begin{equation}\label{eq:planehigh}
 R^{-2}\sum_{y\in\mathcal Y}I_y G_>'(y)
 \le R^{-2}\Big(\sum_{y\in\mathcal Y} I_y^2\Big)^{1/2}M_B
 \le R^{3/2+o(1)}M_B.
\end{equation}

For~$y\in B^*\setminus\mathcal Y$ we claim
\begin{equation}\label{eq:mixedcount}
 I_y\le R^{5/2+o(1)}.
\end{equation}
Use the rational diagonalisation at the start of the proof of Lemma~\ref{lem:positives} to
choose~$U$ such that~$U^{\mathsf T} S U$ is diagonal.
The entries of~$U,U^{-1}$ have height~$R^{o(1)}$.
Write~$u_i$ for the~$i$th column of~$U$. If the~$i$th diagonal entry is zero,
then~$U^{\mathsf T}Su_i=0$ by diagonality, so~$Su_i=0$ by invertibility.
There are~$\dim\ker S$ such columns, and they are independent. They therefore
form a basis of~$\ker S$.
Since~$2y+\ell\notin\operatorname{im}S$, at least one such column has nonzero dot product
with~$2y+\ell$.
Permuting the columns, arrange that the first coordinate has a nonzero quadratic coefficient and the
second corresponds to a vector in~$\ker S$ with nonzero dot product with~$2y+\ell$.

Let~$d\le R^{o(1)}$ be a common denominator of the entries of~$U^{-1}$.
As before,~$w=dU^{-1}x$ ranges injectively over integer vectors with~$|w|_\infty\le R^{1+o(1)}$.
Fix~$w_3,w_4$ and substitute~$x=Uw/d$ in~\eqref{eq:iy}. The terms involving
$w_1$ or~$w_2$ are exactly
\begin{equation*}
 \frac{u_1^{\mathsf T} S u_1}{d^2}w_1^2
 -\frac{(2y+\ell)\cdot u_1}{d}w_1
 -\frac{(2y+\ell)\cdot u_2}{d}w_2,
\end{equation*}
since~$Su_2=0$ and all mixed quadratic terms vanish.
Clear the denominators by multiplying by their product~$L\in\N$, including
the denominator of the constant term. We obtain
\begin{equation*}
 a_1 w_1^2+b_1w_1+b_2 t+c_1=0,\qquad t=w_2,\qquad a_1 b_2\ne0,
\end{equation*}
where
\begin{equation*}
 a_1=\frac{L}{d^2}u_1^{\mathsf T}Su_1\ne0,\qquad
 b_2=-\frac{L}{d}(2y+\ell)\cdot u_2\ne0.
\end{equation*}
The bounds~$|y|_\infty\le4R$, $|w|_\infty\le R^{1+o(1)}$ and the height bounds
on~$U,S,\ell,c$ give height~$R^{O(1)}$ for each rational coefficient before
clearing denominators. Thus~$L$ and the integers~$a_1,b_1,b_2,c_1$ have size
at most~$R^{O(1)}$ uniformly in~$y,w_3,w_4$.
With~$z=2a_1 w_1+b_1$, completing the square gives
\begin{equation*}
 z^2=a t+c_2,\qquad a=-4a_1 b_2\ne0,\qquad c_2=b_1^2-4a_1 c_1.
\end{equation*}
Let~$N$ be the number of distinct pairs~$(z,t)\in\Z^2$ obtained for the fixed~$w_3,w_4$.
We estimate~$N^2$ by grouping two solutions according to~$h=t-t'$.
If~$h=0$, for any given first solution there are at most two choices for the second.
Otherwise
\begin{equation*}
 (z-z')(z+z')=a h.
\end{equation*}
Each signed factor pair of~$ah$ gives at most one pair~$z,z'$, which in turn determines~$t,t'$
since~$a\ne0$.
For each nonzero~$h$ there are at most~$2\tau(|ah|)$ choices for the signed
divisor~$z-z'$ of~$ah$; then~$z+z'$ is fixed. Since~$t=w_2$, there are
at most~$R^{1+o(1)}$ possible differences~$h$, and~$|ah|\le R^{O(1)}$
uniformly for each of them. Thus
\begin{equation*}
 N^2\le2N+\sum_{0<|h|\le R^{1+o(1)}}2\tau(|a h|)
 \le2N+R^{1+o(1)}.
\end{equation*}
Completing the square gives~$(N-1)^2\le1+R^{1+o(1)}$, hence~$N\le R^{1/2+o(1)}$.
Each~$z$ determines~$w_1$ since~$a_1\ne0$, and~$t=w_2$.
Summing over the at most~$R^{2+o(1)}$ choices of~$w_3,w_4$ gives
$I_y\le R^{2+o(1)}R^{1/2+o(1)}=R^{5/2+o(1)}$, proving~\eqref{eq:mixedcount}.
Combining it with~\eqref{eq:highnorms} and~$\alpha=9/10$ gives
\begin{equation}\label{eq:largeprimitive}
 R^{-2}\sum_{y\notin\mathcal Y,\,y\in B^*} I_y G_>'(y)
 \le R^{1/2+o(1)}R^{2-9/10}M_B=R^{8/5+o(1)}M_B.
\end{equation}
Together with~\eqref{eq:planehigh} this proves~\eqref{eq:polyhigh} in the present case.

\emph{The case~$S=0$.}
Now~$A=I$, and the equation in~\eqref{eq:iy} is
\begin{equation*}
 (2y+\ell)\cdot x=Q(y)-c.
\end{equation*}
By~\eqref{eq:onedeletion} we need only consider points~$y$ with~$2y+\ell\ne0$.
Divide the integer vector~$d_0(2y+\ell)$ by the gcd of the absolute values of its entries to get a
primitive vector~$w_y$.
By~\eqref{eq:height},
\begin{equation*}
 1\le|w_y|\le R^{1+o(1)}.
\end{equation*}
If there is any integer solution the equation becomes~$w_y\cdot x=c_y$ with~$c_y\in\Z$.
Write~$w=w_y$ and permute coordinates so that~$m=|w_4|=|w|_\infty$.
Since~$(w_1,w_2,w_3,m)=1$, the map
\begin{equation*}
 \Z_m^3\to\Z_m,\qquad (a_1,a_2,a_3)\mapsto w_1a_1+w_2a_2+w_3a_3
\end{equation*}
is surjective and each value has~$m^2$ preimages.
Thus there are~$m^2$ possible residue triples for~$(x_1,x_2,x_3)$ modulo~$m$.
Each coordinate within the box has at most~$1+R/m$ choices for a specified residue, and the actual
integer triple determines~$x_4$.
Hence
\begin{equation}\label{eq:normalcount}
 I_y\le m^2(1+R/m)^3
 =\frac{R^3}{m}(1+m/R)^3\le\frac{R^{3+o(1)}}{|w_y|}.
\end{equation}
The last step uses~$m\le R^{1+o(1)}$ and~$|w_y|\le2m$.

For~$|w_y|>R^{1/2}$ we obtain~$I_y\le R^{5/2+o(1)}$ by~\eqref{eq:normalcount}.
As in~\eqref{eq:largeprimitive}, the~$\ell^1$ bound in~\eqref{eq:highnorms} gives a total of at
most~$R^{8/5+o(1)}M_B$ in~\eqref{eq:highstart} from these points.

For~$|w_y|\le R^{1/2}$ we use~$\|G_>'\|_2\le M_B$.
There are~$O(W^4)$ possible vectors with~$W\le|w_y|<2W$ for~$W\in\D$,~$W\le R^{1/2}$.
Fixing~$w_y=w$ confines~$y$ to the line~$-\ell/2+\R w$.
Since~$w$ is primitive, B\'ezout's identity gives~$a\in\Z^4$ with~$a\cdot w=1$.
If two integer points on the line satisfy~$y-y'=tw$ for~$t\in\R$, then
$t=a\cdot(y-y')\in\Z$. Distinct points are thus separated by at least~$|w|\ge W$.
The diameter of~$B^*$ is~$O(R)$, so the line contains at most~$1+CR/W\lesssim R/W$
points of~$B^*$. Using~\eqref{eq:normalcount} for each of them gives
\begin{align*}
 \sum_{\substack{y\in B^*,\ 2y+\ell\ne0\\ |w_y|\le R^{1/2}}} I_y^2
 &\lesssim
 \sum_{\substack{W\in\D\\W\le R^{1/2}}} W^4\frac RW
                       \left(\frac{R^{3+o(1)}}W\right)^2\\
 &\le R^{7+o(1)}\sum_{\substack{W\in\D\\W\le R^{1/2}}}W
 \le R^{15/2+o(1)}.
\end{align*}
By Cauchy--Schwarz, the short normals thus contribute to~\eqref{eq:highstart} at most
\begin{equation*}
 R^{-2}R^{15/4+o(1)}M_B=R^{7/4+o(1)}M_B.
\end{equation*}
This proves~\eqref{eq:polyhigh} in the last case.

\subsection{Proof of Proposition~\ref{prop:polynorm}}

If~$E$ is empty or~$M_B=0$,~\eqref{eq:polyL2} is immediate.
When~$P$ is constant, let~$n\in\mathcal N_R$ be the common squared radius.
By~\eqref{eq:db},~\eqref{eq:wb} and~$B_nF\le A_nF$ we have
\begin{equation*}
 W_{B,n}F(x)\le |T_{R,n}F(x)|=|T_{R,n}G_B(x)|\qquad(x\in E).
\end{equation*}
Lemma~\ref{lem:constant} gives~$\sum_{x\in E}W_{B,n}F(x)^2\lesssim R^{-1/6} M_B^2$.

For nonconstant~$P$, make the translation and the choice~\eqref{eq:alphachoice} above.
By~\eqref{eq:twoinputs},
\begin{equation*}
 \sum_{x\in E}|W_{B,n_x}F(x)|^2
 \le 2\sum_{x\in E}|T_{R,n_x}G_{\le}(x)|^2+
      2\sum_{x\in E}|A_{n_x}G_>'(x)|^2.
\end{equation*}
By~\eqref{eq:polysmall} the sum of~$|T_{R,n_x}G_{\le}(x)|^2$ over~$E$ is at
most~$C R^{-1/3000}M_B^2$.
For the other sum, we now use the hypothesis~\eqref{eq:outsmall}.
Since~$0\le G_>'\le F$, the first moment estimate~\eqref{eq:polyhigh} gives
\begin{align*}
 \sum_{x\in E}|A_{n_x}G_>'(x)|^2
 &\le \left(\max_{x\in E} A_{n_x} F(x)\right)\sum_{x\in E}A_{n_x}G_>'(x)\\
 &\le R^{-2+1/10}M_B\cdot R^{7/4+o(1)}M_B
 =R^{-3/20+o(1)}M_B^2.
\end{align*}
Since~$3/20>1/3000$, adding the two sums proves~\eqref{eq:polyL2} for nonconstant~$P$ as well.\qed

Propositions~\ref{prop:low},~\ref{prop:classification} and~\ref{prop:polynorm} are now proved.
The argument of Section~\ref{sec:assembly} therefore gives~\eqref{eq:main}, and restoring the single
summand as in~\eqref{eq:splitatom} gives the weak type estimate~\eqref{eq:W}.

\section{Weights depending on the power of two}\label{sec:valuation}

We now allow every positive integral squared radius~$n$ and weight the average according to the
power of two dividing~$n$.
At the endpoint, the weak type constant for these averages is comparable to the~$\ell^2$ norm of the
sequence of weights.

For~$n\in\N$ write~$\nu_2(n)=\max\{j\in\Z_{\ge0}:2^j\mid n\}$.
For a sequence~$w=(w_j)_{j\ge0}$ of nonnegative real numbers and a function~$f:\Z^4\to\C$,
define~$M_w f,\mathcal B_w f:\Z^4\to[0,\infty]$ by
\begin{equation*}
 M_w f(x)=\sup_{n\in\N}w_{\nu_2(n)}|A_n f(x)|,\qquad
 \mathcal B_w f(x)=\sup_{n\in\N}w_{\nu_2(n)}B_n |f|(x).
\end{equation*}
For a countable set~$X$, a function~$g:X\to\C$ or~$g:X\to[0,\infty]$, and a real
number~$1\le p<\infty$, put
\begin{equation*}
 \|g\|_{p,\infty}=\sup_{\lambda>0}\lambda\,\#\{x\in X:|g(x)|>\lambda\}^{1/p}.
\end{equation*}
We write~$\|T\|_{p\to p,\infty}=\sup_{\|f\|_p=1}\|Tf\|_{p,\infty}$, and likewise for the strong type
constant~$\|T\|_{p\to p}$.
These constants may be infinite.

\begin{theorem}\label{thm:weights}
For every nonnegative sequence~$w$ as above,
\begin{equation}\label{eq:weights}
 \|M_w\|_{2\to2,\infty}\asymp\|\mathcal B_w\|_{2\to2}\asymp\|w\|_2.
\end{equation}
For each real~$2<p<\infty$,
\begin{align}
 \|M_w\|_{p\to p}&\asymp_p\|\mathcal B_w\|_{p\to p}\asymp_p\|w\|_p,\label{eq:weightstrong}\\
 \|M_w\|_{p\to p,\infty}&\asymp_p\|w\|_{p,\infty}.\label{eq:weightweak}
\end{align}
\end{theorem}

Taking~$w=\ind_J$ for a nonempty finite set~$J\subseteq\Z_{\ge0}$, we see that the weak~$(2,2)$
constant for all squared radii with~$\nu_2(n)\in J$ is comparable to~$|J|^{1/2}$.
Only the number of allowed valuations enters this comparison.
The lower bound uses the freedom to choose the odd part of~$n$ separately for every valuation.

\begin{proof}
We prove the upper bounds by reducing each valuation to~$0$ or~$1$.
For the lower bounds we test~$M_w$ on a point mass and~$\mathcal B_w$ on the indicator of a finite
subset of a hyperplane.

It suffices to consider finitely supported weights.
For~$K\in\Z_{\ge0}$ put~$w^{(K)}=w\ind_{\{0,\ldots,K\}}$.
For every~$f:\Z^4\to\C$ we have pointwise
\[
 M_{w^{(K)}}f\uparrow M_w f,\qquad
 \mathcal B_{w^{(K)}}f\uparrow\mathcal B_w f
 \qquad(K\to\infty).
\]
The sums of the~$p$th powers and the cardinalities of the strict level sets at each height increase
to the respective limits.
The same holds for the weights.
Since the supremum over~$K$ commutes with the suprema over~$\|f\|_p=1$ and~$\lambda>0$, the bounds
for~$w^{(K)}$ with constants independent of~$K$ give the result for~$w$, including infinite norms.
Henceforth assume that~$w$ has finite support.

\emph{Reduction to a single valuation.}
For~$j\in\Z_{\ge0}$ write~$M^{(j)},\mathcal B^{(j)}$ for the two operators with~$w=\ind_{\{j\}}$.
For~$j=0,1$, Theorem~\ref{thm:main} and Corollary~\ref{cor:weak} give
\begin{equation}\label{eq:valone}
 \|M^{(j)}\|_{2\to2,\infty}+\|\mathcal B^{(j)}\|_{2\to2}\lesssim1,
 \qquad \|M^{(j)}\|_{p\to p}\lesssim_p1\qquad(2<p<\infty).
\end{equation}
For higher valuations consider the integral linear injection
\begin{equation*}
 U:\Z^4\to\Z^4,\qquad U(a,b,c,d)=(a+b,a-b,c+d,c-d).
\end{equation*}
Since~$Q(Uy)=2Q(y)$, we have~$U S_m\subseteq S_{2m}$ for every~$m\in\N$.
If~$m$ is even, the number of odd coordinates of any point in~$S_{2m}$ is zero or four.
Indeed, the square of an integer is congruent modulo four to zero or one according to its parity.
The two coordinates in each pair thus have the same parity, so their half-sum and half-difference
are integers.
This shows~$S_{2m}=U S_m$ for even~$m$.
For any positive odd integer~$a$ and any~$j\ge1$, iteration and~\eqref{eq:jacobi} give
\begin{equation}\label{eq:valreduce}
 S_{2^j a}=U^{j-1} S_{2a},\qquad
 r_4(2^j a)=r_4(2a)=24\sum_{d\mid a}d.
\end{equation}

Fix~$j\ge1$.
In each coset of~$U^{j-1}\Z^4$ take a representative~$b$ and define~$f_b:\Z^4\to\C$
by~$f_b(z)=f(b+U^{j-1}z)$ for~$z\in\Z^4$.
At~$x=b+U^{j-1}z$ we have
\begin{equation*}
 M^{(j)} f(x)=M^{(1)} f_b(z),\qquad
 \mathcal B^{(j)}f(x)=\mathcal B^{(1)}f_b(z).
\end{equation*}
Indeed~\eqref{eq:valreduce} puts the points of the two spheres in bijection.
It preserves the sum of the values of~$f$, as well as the sum and the maximum of the values
of~$|f|$.
To prove the weak type estimate, add the cardinalities of the level sets at a common height over the
cosets.
For example,
\begin{equation*}
 \#\{M^{(j)} f>\lambda\}
 =\sum_b\#\{M^{(1)}f_b>\lambda\}
 \lesssim\lambda^{-2}\sum_b\|f_b\|_2^2
 =\lambda^{-2}\|f\|_2^2.
\end{equation*}
For~$\mathcal B^{(j)}$ on~$\ell^2$ and~$M^{(j)}$ on~$\ell^p$ with~$p>2$, sum over the cosets
using~$\sum_b\|f_b\|_r^r=\|f\|_r^r$ with~$r=2$ and~$r=p$, respectively.
This proves~\eqref{eq:valone} uniformly in~$j$.

Taking the union of the level sets for~$M_w$ and bounding the square of the supremum
for~$\mathcal B_w$ by the sum of the squares gives, for~$f\in\ell^2$ and~$\lambda>0$,
\begin{align*}
 \#\{M_w f>\lambda\}
 &\le\sum_{j:w_j>0}\#\{M^{(j)}f>\lambda/w_j\}
 \lesssim\lambda^{-2}\sum_j w_j^2\|f\|_2^2,\\
 \|\mathcal B_w f\|_2^2
 &\le\sum_j w_j^2\|\mathcal B^{(j)} f\|_2^2
 \lesssim\sum_j w_j^2\|f\|_2^2.
\end{align*}
Likewise, for~$2<p<\infty$ and~$f\in\ell^p$, both~$M_w f$ and~$\mathcal B_w f$ are bounded pointwise
by~$M_w(|f|)$.
In particular,
\begin{equation*}
 \|\mathcal B_w f\|_p^p\le\|M_w(|f|)\|_p^p
 \le \sum_j w_j^p\|M^{(j)}(|f|)\|_p^p
 \lesssim_p \|w\|_p^p\|f\|_p^p.
\end{equation*}
These are the upper bounds in~\eqref{eq:weights} and~\eqref{eq:weightstrong}.

To prove the upper bound in~\eqref{eq:weightweak}, fix~$2<p<\infty$, $f\in\ell^p(\Z^4)$
and~$\lambda>0$.
For every~$j$ with~$w_j>0$, the function~$f\ind_{\{|f|\le\lambda/(2w_j)\}}$ contributes at
most~$\lambda/2$ to~$w_j M^{(j)} f$.
The set where~$|f|>\lambda/(2w_j)$ is finite since~$f\in\ell^p$.
We can therefore use the weak~$(2,2)$ estimate in~\eqref{eq:valone} at height
$\lambda/(2w_j)$ for the restriction of~$f$ to this set. Taking the union and
interchanging the sums gives
\begin{align*}
 \#\{M_w f>\lambda\}
 &\lesssim\lambda^{-2}\sum_{j:w_j>0} w_j^2
            \sum_{y:\,|f(y)|>\lambda/(2w_j)}|f(y)|^2\\
 &=\lambda^{-2}\sum_{y:|f(y)|>0}|f(y)|^2
                \sum_{j:w_j>\lambda/(2|f(y)|)}w_j^2.
\end{align*}
For~$t>0$, split~$w_j>t$ into the ranges~$2^kt<w_j\le 2^{k+1}t$,~$k\ge0$. Then
\begin{equation*}
 \sum_{j:w_j>t}w_j^2
 \le4t^2\sum_{k\ge0}2^{2k}\#\{j:w_j>2^k t\}
 \lesssim_p t^{2-p}\|w\|_{p,\infty}^p.
\end{equation*}
Indeed, after applying the definition of~$\|w\|_{p,\infty}$ the series has ratio~$2^{2-p}<1$.
Substitution with~$t=\lambda/(2|f(y)|)$
gives~$\#\{M_w f>\lambda\}\lesssim_p\lambda^{-p}\|w\|_{p,\infty}^p\|f\|_p^p$.

\emph{Lower bounds for~$M_w$.}
At every point of~$S_{2^j}$ we have~$M_w\delta_0\ge w_j/24$, since~$r_4(1)=8$ and~$r_4(2^j)=24$
for~$j\ge1$.
These spheres are pairwise disjoint.
Thus~$\|M_w\delta_0\|_{p,\infty}\ge\|w\|_{p,\infty}/24$, proving the lower bound
in~\eqref{eq:weightweak}.

For~$p=2$ we vary the odd part of the squared radius to find at least a constant
times~$(w_j/\lambda)^2$ points in~$\{M_w\delta_0>\lambda\}$ for each positive~$w_j$, at a common
height~$\lambda$.
Put~$\sigma(a)=\sum_{d\mid a}d$ for~$a\in\N$.
For every real~$N\ge4$,
\begin{equation*}
 \sum_{a\le2N}\sigma(a)=\sum_{d\le2N}d\lfloor2N/d\rfloor\le4N^2.
\end{equation*}
The interval~$[N,2N)$ contains at least~$N/2-1\ge N/4$ odd integers.
Of these, at most~$4N^2/(32N)=N/8$ can have~$\sigma(a)>32N$.
For every remaining odd integer we have~$N\le a\le\sigma(a)\le32N$.
Hence~\eqref{eq:jacobi} and~\eqref{eq:valreduce} give, for at least~$N/8$ odd integers~$a$ in this
interval,
\begin{equation*}
 8N\le r_4(2^j a)\le 24\cdot32N\qquad(j\ge0).
\end{equation*}

If~$w$ is nonzero, choose~$\lambda>0$ small enough that~$N_j=w_j/(1536\lambda)\ge4$ for all positive
weights.
This is where we use finite support.
For each~$j$ with~$w_j>0$ apply the count with~$N=N_j$.
On every resulting sphere~$S_{2^j a}$ we have~$M_w\delta_0\ge w_j/(768N_j)=2\lambda$.
There are at least~$N_j/8$ such spheres of size at least~$8N_j$, and different pairs~$(j,a)$ give
disjoint spheres.
Hence
\begin{equation*}
 \#\{M_w\delta_0>\lambda\}\ge\sum_{j:w_j>0}N_j^2
 =\frac{\|w\|_2^2}{1536^2\lambda^2}.
\end{equation*}
This proves the required lower bound for~$M_w$ in~\eqref{eq:weights}.

\emph{Lower bounds for~$\mathcal B_w$.}
Since~$\mathcal B_w\delta_0=0$, we choose~$f$ supported on a coordinate hyperplane and consider
centres in parallel hyperplanes.
Put~$h_0=0$ and~$h_j=2^{\lfloor(j-1)/2\rfloor}$ for~$j\ge1$.
At least six points of~$S_{2^j}$ have fourth coordinate~$h_j$.
For~$j=0$ use the signed coordinate unit vectors in the first three coordinates.
For~$j=2k+1$ with~$k\ge0$ use~$2^k$ times the six points of~$S_2$ with last coordinate one.
For~$j=2k+2$ use the eight points~$2^k(\pm1,\pm1,\pm1,1)$.

Choose an integer~$L\ge1$ larger than every~$2^{j/2}$ for which~$w_j>0$.
Let~$f$ be the indicator of~$([-2L,2L]^3\cap\Z^3)\times\{0\}$.
Whenever~$w_j>0$ and~$x=(x',h_j)$ with~$x'\in[-L,L]^3\cap\Z^3$, at least six summands in the average
at squared radius~$2^j$ have value one before normalisation.
Indeed subtracting any of the indicated points sends the last coordinate to zero and changes each of
the others by at most~$L$.
Thus~$\mathcal B_w f(x)\ge5w_j/24$.
For~$j\ge1$ the only repeated heights are~$h_{2k+1}=h_{2k+2}=2^k$, $k\ge0$.
For each height~$h$ attained by some~$h_j$ with~$w_j>0$, we thus have, for
$2\le p<\infty$,
\begin{equation*}
 \max_{j:\,h_j=h}w_j^p\ge\tfrac12\sum_{j:\,h_j=h}w_j^p.
\end{equation*}
At each of the~$(2L+1)^3$ centres in the indicated portion of this hyperplane,
we may use the largest weight at height~$h$. Summing over the distinct heights gives
\begin{equation*}
 \|\mathcal B_w f\|_p^p\ge
 \frac12(2L+1)^3(5/24)^p\sum_j w_j^p
 \gtrsim_p\|f\|_p^p\|w\|_p^p.
\end{equation*}
Here~$\|f\|_p^p=(4L+1)^3$.
This proves both strong type lower bounds for~$\mathcal B_w$.
Since~$M_w f\ge\mathcal B_w f$ for~$f\ge0$, it also gives the lower bound for~$M_w$
in~\eqref{eq:weightstrong}.
The reduction to finite support at the start of the proof completes the argument.
\end{proof}

\bigskip

\subsection*{Acknowledgement}
During the preparation of the manuscript, the authors used ChatGPT for assistance. 
The authors take responsibility for the mathematical arguments and the final content of the paper.

\needspace{27\baselineskip}
\begingroup
\raggedright
\bibliographystyle{abbrv}
\bibliography{references}
\endgroup

\end{document}